\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem}
\usepackage[T1]{fontenc}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[backend=biber,style=alphabetic,sorting=nyt,maxnames=99,
  giveninits=true,doi=true,url=false,isbn=false,eprint=true]{biblatex}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{assumption}[theorem]{Assumption}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Lip}{\operatorname{Lip}}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}

\hypersetup{pdftitle={Self-normalized moderate deviations for stochastic gradient Langevin averages with variance correction},pdfauthor={Zhenyu Sun},
  pdfsubject={Conditional variance and moderate deviations for stochastic gradient Langevin time averages},
  pdfkeywords={stochastic gradient Langevin dynamics, moderate deviations, Poisson equation, variance correction}}
\title{Self-normalized moderate deviations for stochastic gradient Langevin averages with variance correction}
\author{Zhenyu Sun}
\date{November 26, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove a two-sided relative Gaussian tail approximation for bias-corrected time averages of stochastic gradient Langevin dynamics. The target is the invariant mean of the modified diffusion. From independent stochastic-gradient samples, values of the observable, and known model bounds, we estimate the first weak-bias term and the conditional variance per unit time of a Poisson increment. The variance estimate is nonnegative and includes the full first-order correction.

Suppose that the drift is smooth and strongly dissipative and that the gradient noise is state-independent, of the form $B+\tau G$, where $B$ is bounded and centered and $G$ is an independent standard Gaussian vector. As $\eta\downarrow0$, $T=m\eta\to\infty$, and $r\to\infty$, the approximation holds uniformly for $0\le x\le r$ if
\[
 r^4\log(T+e)/T\to0,\qquad r\eta^2\sqrt T\to0.
\]
It suffices to estimate the variance to relative error $o(r^{-2})$ and the corrected average to additive error $o((r\sqrt T)^{-1})$, with combined failure probability $o(1-\Phi(r))$. An explicit observation schedule permits $r=o(\eta^{-2/3}[\log(1/\eta)]^{-1/6})$.

The proof controls the original predictable quadratic variation under exponential tilting through a discrete Poisson equation. A residual bound for the diffusion Poisson equation gives a finite construction from gradient samples. This bound also applies to weakly dissipative drifts and state-dependent innovations with known local fourth-moment bounds. For fixed dimension and model bounds, the oracle sample count is polynomial in the trajectory radius, inverse tolerances, and the logarithms of the inverse failure probabilities, up to a factor $m$. For additive isotropic Gaussian innovations and evaluable coefficients, paired Euler paths also give polynomial auxiliary operation counts.
\end{abstract}


\tableofcontents

\section{Introduction}

A relative Gaussian tail approximation is sensitive to an error in the variance used to normalize an empirical average. If the variance estimate has relative error $\beta$, the normalized threshold $x$ changes by $O(x\beta)$. By the normal tail ratio, this gives a relative error of order $x^2\beta$ for large $x$ with $x^2\beta=o(1)$. To use the approximation up to a growing radius $r$, we also bound the probability of numerical failure relative to $\overline\Phi(r)=1-\Phi(r)$.

Dai, Fan and Lu \cite{DFL} proved self-normalized Cram\'er-type moderate deviations (CMD) for stochastic gradient Langevin dynamics (SGLD) using the Poisson equation of an approximating diffusion. They proposed estimating the Poisson gradient by Monte Carlo and identified the effect of that computation on the tail error as an open question \cite[Remark 3]{DFL}. For the Euler--Maruyama scheme, Lu, Tan and Xu \cite{LTX2022} proved a central limit theorem and a self-normalized moderate-deviation estimate. Fan, Hu and Xu \cite{FHX2024} obtained refinements for normalized and self-normalized averages.

In related work \cite{SunPoisson}, the author used evaluations of the drift and a covariance factor to compute a leading Poisson-gradient normalizer. That result allows weak dissipativity and state-dependent noise and requires $r^2\eta\to0$. Here we consider a strongly dissipative drift and additive gradient noise $B+\tau G$, where $B$ is bounded and centered and $G$ is an independent standard Gaussian vector. In this class we can estimate the first correction to the conditional variance using independent samples of $b(x)+Z$ at chosen states. The corresponding term in the sufficient tail-error conditions becomes $r^2\eta^2\to0$. The construction uses the Poisson regularity estimates and full-increment change of measure that also enter \cite{SunPoisson}. Both papers center at $\theta_\eta$, the invariant mean of the diffusion with covariance $\delta I+\eta\Sigma$.

The main result, Theorem~\ref{thm:main}, gives a two-sided relative Gaussian tail estimate for the centered, bias-corrected empirical mean divided by a computed standard error. The variance estimate retains the full first correction to the one-step variance of a Poisson increment, including the covariance of the gradient noise. On the event used for inference, the difference between the empirical average of this variance density and the original predictable quadratic variation per unit time is $O(\eta^2)$. A discrete Poisson equation for the exponentially tilted transition controls that original quadratic variation under the tilted law. The random-boundary comparison in Section~\ref{sec:boundary} uses the martingale normal approximation of Fan, Grama and Liu \cite[Theorem 3.1]{FGL2013}.

The computation uses a local residual for the whole-space diffusion Poisson equation. With known regularity, dissipativity, and local fourth-moment bounds, the residual controls the gradient at every state used for the variance and bias corrections. This part of the analysis allows a state-dependent covariance and weak dissipativity. Appendix~\ref{sec:analytic} gives the contraction and derivative estimates, using reflection coupling \cite{Eberle} and a semigroup derivative formula of Elworthy--Li type \cite{ElworthyLi}. For additive isotropic Gaussian innovations with evaluable coefficients, Section~\ref{sec:hermite} uses Hermite orthogonality \cite{Hairer} and paired Euler paths to estimate the variance and bias with polynomial auxiliary work.

Sections~\ref{sec:variance}--\ref{sec:trajectory} give the one-step expansions and the trajectory tail bound. Sections~\ref{sec:oracle} and~\ref{sec:oracle_positive_energy} construct the numerical estimators. Section~\ref{sec:discussion} illustrates where the trajectory and numerical assumptions differ.

\section{Model and main results}
\label{sec:model}

Fix $d,\ell\in\mathbb N$, $\delta>0$ and $x_0\in\R^d$.
For a step size $\eta>0$, consider
\begin{equation}
 X_{k+1}=X_k+\eta b(X_k)+\eta Z(X_k,\zeta_{k+1})
                   +\sqrt{\eta\delta}\,\xi_{k+1},
 \qquad X_0=x_0,\qquad T=m\eta.
 \label{eq:model}
\end{equation}
The variables $\xi_k$ are independent standard Gaussian vectors.
The innovation variables $\zeta_k$ are independent and identically
distributed and independent of the Gaussian sequence. No
pathwise differentiability of $x\mapsto Z(x,\zeta)$ is required.

\begin{assumption}[Smooth dissipative model]\label{ass:model}
The functions $b:\R^d\to\R^d$ and
$\sigma_0:\R^d\to\R^{d\times\ell}$ belong to $C^6$.
Known finite envelopes satisfy
\[
 |b(0)|\le B_0,\quad\|D^jb\|_\infty\le B_j,\qquad
 \|\sigma_0(0)\|_{\rm HS}\le S_0,\quad
 \|D^j\sigma_0\|_\infty\le S_j\quad(1\le j\le6).
\]
For known $K_1>0$ and $K_2\ge0$,
\[
 \langle b(x)-b(y),x-y\rangle
       \le-K_1|x-y|^2+K_2\qquad(x,y\in\R^d).
\]
The innovation is centered, has finite covariance, and
\[
 \Sigma(x)=\E[Z(x,\zeta)Z(x,\zeta)^\top]
                 =\sigma_0(x)\sigma_0(x)^\top.
\]
The nonconstant observable $h\in C^5(\R^d)$ has known
bounds $\|D^jh\|_\infty\le H_j$, $1\le j\le5$.
The values of $b,\sigma_0,h$ may grow linearly.
\end{assumption}

We use $\log_+u=\max(0,\log u)$. Vector norms are Euclidean. Derivative norms are multilinear
operator norms, with Hilbert--Schmidt output for matrix-valued
functions. An explicitly indicated full derivative
Hilbert--Schmidt norm sums over all ordered indices.
Constants denoted by $C,c$ may change from line to line and depend
on the fixed model bounds, dimension, temperature and initial
point. Lower bounds on the limiting energy and constants in
relative estimates may also depend on the particular observable
through its positive limiting energy. All these constants are
independent of $m$, $\eta$ and the deviation radius. The numerical constructions use upper step bounds
specified by the model envelopes. Statements involving nondegeneracy
hold for all sufficiently small steps for the fixed model.

Write $P_\eta$ for the one-step kernel of \eqref{eq:model}.
The modified diffusion has generator and semigroup
\begin{equation}
 L_\eta=b\cdot\nabla+\tfrac12(\delta I+\eta\Sigma):D^2,
 \qquad \mathcal P_t^\eta=e^{tL_\eta}.
 \label{eq:generator}
\end{equation}
Its invariant law is denoted by $\pi_\eta$, and
$\theta_\eta=\pi_\eta h$. The canonical anchored solution is
\begin{equation}
 f_\eta(x)=-\int_0^\infty
   [\mathcal P_t^\eta h(x)-\mathcal P_t^\eta h(0)]\,dt,
 \qquad L_\eta f_\eta=h-\theta_\eta,\quad f_\eta(0)=0.
 \label{eq:poisson}
\end{equation}
Lemmas~\ref{lem:contraction}--\ref{lem:energy_positive}
prove existence and uniqueness in the anchored globally Lipschitz
class, and give effective constants $C_c,\rho,G_1,\ldots,G_6,M_*$
such that, uniformly for $0\le\eta\le\eta_0$,
\begin{align}
 \Lip(\mathcal P_t^\eta H)&\le C_c e^{-\rho t}\Lip(H),&
 \|D^jf_\eta\|_\infty&\le G_j\quad(1\le j\le6),\notag\\
 \pi_\eta|x|^2&\le M_*,&
 \pi_\eta|\nabla f_\eta|^2&\longrightarrow\mu_0>0.
 \label{eq:analytic_inputs}
\end{align}
The constants $G_j$ and $M_*$ are known upper bounds; a positive
lower bound on $\mu_0$ is not a numerical input. The notation
$\pi_\eta$ always refers to the diffusion. Discrete invariant laws
will be written $\rho_{\eta,\lambda}$.

For a function $v$, let $\bar v_m=m^{-1}\sum_{k<m}v(X_k)$.
The first frozen weak-bias operator is
\begin{equation}
 \mathcal A_2F=\tfrac12D^2F[b,b]
     +\tfrac\delta2\sum_iD^3F[b,e_i,e_i]
     +\tfrac{\delta^2}8\sum_{i,j}D^4F[e_i,e_i,e_j,e_j].
 \label{eq:A2}
\end{equation}
The term $\eta\Sigma$ is already included in $L_\eta$.
Put $g=\nabla f_\eta$, $H=D^2f_\eta$, and
$\ell_\eta=Hb+(\delta/2)\nabla\Delta f_\eta$. The nonnegative variance density used for normalization is
\begin{equation}
 e_\eta^+=\delta|g+\eta\ell_\eta|^2
               +\eta g^\top\Sigma g
               +\frac{\eta\delta^2}{2}\|H\|_{\rm HS}^2.
 \label{eq:positive_energy}
\end{equation}
It includes the full first conditional-variance correction and may vanish at individual states. Theorem~\ref{thm:trajectory} bounds its trajectory average away from zero with the probability needed for the tail estimate.
The sign convention in \eqref{eq:poisson} makes the corrected
empirical center $\bar h_m+\eta\overline{\mathcal A_2f_\eta}_m$.

\begin{assumption}[Trajectory class for the enlarged window]
\label{ass:cmd}
Assumption~\ref{ass:model} holds, and for a known $\kappa>0$,
\[
 \langle b(x)-b(y),x-y\rangle\le-\kappa|x-y|^2.
\]
The innovation law is state-independent and has the representation
\begin{equation}
 Z=B+\tau G',\qquad \E B=0,\quad |B|\le M,
 \quad G'\sim N(0,I_d),\quad B\ \hbox{independent of }G',
 \label{eq:mixture_class}
\end{equation}
where $M<\infty$ and $\tau\ge0$ are known. The distribution of
$B$ and the values of $b$ may be unknown to the algorithm.
\end{assumption}

The bounded component may be asymmetric or discrete. If $\tau>0$,
the innovation has unbounded support. Its covariance is constant,
$\Sigma=\Cov(B)+\tau^2I_d$, and a constant covariance factor
satisfies the preceding structural assumptions. The directional
sub-Gaussian proxy is $M^2+\tau^2$. The innovation may be zero;
the thermal noise with $\delta>0$ still gives a positive transition
density.

\subsection{Sampling access and the computed statistic}

At any requested state, an oracle returns an independent sample
\[
 O(x)=b(x)+Z(x,\zeta).
\]
Queries can be made after the main trajectory has been observed.
Conditional on the main path and the auxiliary queries and replies
so far, the next reply has the oracle law at its requested state. Evaluations of $h$ to a requested certified
accuracy, ideal Gaussian draws, and the structural upper envelopes
are available. Arithmetic and exact oracle draws are the basic
operations; no bit-complexity assertion is made. Section~\ref{sec:oracle}
also treats non-Gaussian oracle laws with known local fourth-moment
envelopes under Assumption~\ref{ass:model} alone.

\begin{theorem}[Self-normalized moderate deviations from gradient samples]
\label{thm:main}
Under Assumption~\ref{ass:cmd}, let
$\eta\downarrow0$, $T=m\eta\to\infty$ and $r\to\infty$.
Suppose
\begin{equation}
 \frac{r^4\log(T+e)}{T}\to0,\qquad
 \frac{\eta r^3}{\sqrt T}\to0,\qquad
 r^2\eta^2\to0,\qquad r\eta^2\sqrt T\to0.
 \label{eq:main_regime}
\end{equation}
Given $0<\beta<1/2$, $0<e_a<1$, and positive failure
budgets $p_E,p_a$ with $p_E+p_a<1$, the algorithms in
Sections~\ref{sec:oracle}--\ref{sec:oracle_positive_energy}
return a strictly positive number $\widehat E_m$, correction
values $\widehat a_k$, and an acceptance flag. All their
sampling and search loops are finite on every finite input
trajectory. They use no value of $f_\eta$, $\theta_\eta$, a
covariance factor, or an invariant variance.

Let $\widehat{\bar h}_m$ be computed with deterministic error
at most $\eta e_a$ and put
\begin{equation}
 \widehat H_m=\widehat{\bar h}_m+
                         \frac\eta m\sum_{k<m}\widehat a_k,
 \qquad
 \widehat W_{m,\eta}
       =\frac{\sqrt T(\widehat H_m-\theta_\eta)}
                         {\sqrt{\widehat E_m}}.
 \label{eq:computed_statistic}
\end{equation}
If in addition
\begin{equation}
 r^2\beta\to0,\qquad r\eta\sqrt T\,e_a\to0,\qquad
 \frac{p_E+p_a}{\overline\Phi(r)}\to0,
 \label{eq:numerical_regime}
\end{equation}
then, for both choices of sign,
\begin{equation}
 \sup_{0\le x\le r}
 \left|\frac{\Prob(\pm\widehat W_{m,\eta}>x)}
                    {\overline\Phi(x)}-1\right|\longrightarrow0.
 \label{eq:main_CMD}
\end{equation}
The same limit holds for non-strict inequalities.
The probability that the algorithm reports failure is
$o(\overline\Phi(r))$. For fixed dimension and structural
bounds, the number of auxiliary oracle samples is bounded by
$m$ times a fixed polynomial in
$1+R,\beta^{-1},e_a^{-1},1+\log(1/(p_Ep_a))$, where
$R=\max(1,\max_{k<m}|X_k|)$. The deterministic search over candidate functions has a finite bound.
\end{theorem}

Section~\ref{sec:computed_proof} proves the theorem. The conditional
numerical guarantee holds for every finite state array, so no
independence between the computed denominator and the main
statistic is used. Returning a positive fallback value when a
certificate is unsuccessful makes the statistic defined on every
transcript; the flag probability is included in the theorem.

\begin{corollary}[Admissible radii and observation times]
\label{cor:schedule}
Under $\eta\to0$, $T\to\infty$, $r\to\infty$, the first and
fourth conditions of \eqref{eq:main_regime}, namely
\begin{equation}
 \frac{r^4\log(T+e)}T\to0,
 \qquad r\eta^2\sqrt T\to0,
 \label{eq:binding_regime}
\end{equation}
imply its other two conditions. A sequence of radii $r=r_\eta\to\infty$
admits an observation schedule satisfying \eqref{eq:binding_regime}
if and only if
\begin{equation}
 r=o(\eta^{-2/3}[\log(1/\eta)]^{-1/6}).
 \label{eq:attainable_radius}
\end{equation}
In that case, with $\mathsf L=\log(1/\eta)$, the schedule
\begin{equation}
 T\asymp\eta^{-8/3}\mathsf L^{1/3},\qquad
 m\asymp\eta^{-11/3}\mathsf L^{1/3}
 \label{eq:explicit_schedule}
\end{equation}
works after integer rounding of $m$. The choices $\beta=\eta^2$,
$e_a=\eta$, and $p_E+p_a=e^{-2r^2}$ meet the numerical conditions
of Theorem~\ref{thm:main}.
\end{corollary}
\begin{proof}
The first binding condition gives $r/\sqrt T\to0$ and
$r^2/\sqrt T\to0$. Consequently
\[
 \eta^2r^2=(r\eta^2\sqrt T)(r/\sqrt T)\to0,
 \qquad \eta r^3/\sqrt T=(\eta r)(r^2/\sqrt T)\to0.
\]
For necessity of \eqref{eq:attainable_radius}, multiplying the
first quantity in \eqref{eq:binding_regime} by the square of
the second yields $\eta^4r^6\log(T+e)\to0$.
Eventually $T\ge r^4$. If $r\le\eta^{-1/3}$, then
$\eta^4r^6\mathsf L\le\eta^2\mathsf L\to0$.
If $r>\eta^{-1/3}$, then
\[
 \eta^4r^6\mathsf L
   \le3\eta^4r^6\log r
   \le\tfrac34\eta^4r^6\log(T+e)\to0.
\]
The two cases prove \eqref{eq:attainable_radius}. Conversely, substitution of
\eqref{eq:explicit_schedule} makes the two binding errors of orders
$O((r\eta^{2/3}\mathsf L^{1/6})^4)$ and
$O(r\eta^{2/3}\mathsf L^{1/6})$, proving sufficiency.
For the stated numerical tolerances the first two errors in
\eqref{eq:numerical_regime} reduce to $r^2\eta^2$ and $r\eta^2\sqrt T$, respectively. Mills' bounds give
$e^{-2r^2}/\overline\Phi(r)\le C(1+r)e^{-3r^2/2}\to0$.
\end{proof}

The equivalence in Corollary~\ref{cor:schedule} characterizes the radii
permitted by the two sufficient error bounds in \eqref{eq:binding_regime}.
A particular model may admit a larger range.

The reported pair $(\widehat H_m,\widehat E_m)$ also gives
confidence intervals for the unknown target:
\[
 I_m(z)=\left[\widehat H_m-z\sqrt{\widehat E_m/T},\,
              \widehat H_m+z\sqrt{\widehat E_m/T}\right].
\]
For $0\le z\le r$, the noncoverage probability is
$2\overline\Phi(z)(1+o(1))$, uniformly in $z$. This follows
by adding the two strict tails in \eqref{eq:main_CMD}; the
interval algorithm never evaluates $\theta_\eta$.

\section{Positive variance completion and weighted remainder bounds}
\label{sec:variance}

We retain the recursion
\[
 X'=x+\eta b(x)+\eta Z(x,\zeta)+\sqrt{\eta\delta}\,\xi,
 \qquad q_x=1+|x|^2,
\]
where \(\xi\) is standard Gaussian, independent of the centered
innovation, \(|b(x)|\le Cq_x^{1/2}\), and
\[
 \E e^{t\cdot Z(x,\zeta)}\le e^{K^2q_x|t|^2/2},\qquad
 \Sigma(x)=\E Z(x,\zeta)Z(x,\zeta)^\top.
\]
Constants may depend on fixed dimension, positive \(\delta\),
the displayed envelopes and the derivative bounds of the test
function, but are independent of \(x\) and \(\eta\).
The results apply uniformly to any family of test functions with
the stated common derivative bounds, including the canonical
Poisson solutions in \eqref{eq:poisson}.

\subsection{A weighted variance expansion beyond compact sets}

\begin{proposition}[Uniform first variance correction]
\label{prop:frontier_variance_weighted}
Suppose \(F\in C^5(\mathbb R^d)\) and its derivatives of
orders one through five are globally bounded. Put
\(g=\nabla F\), \(H=D^2F\), and
\[
 v_1^F=g^\top\Sigma g+2\delta H[b,g]
       +\frac{\delta^2}{2}\|H\|_{\mathrm{HS}}^2
       +\delta^2\sum_iD^3F[g,e_i,e_i].
\]
For every fixed \(c_0<\infty\), there are fixed
\(\eta_0,C>0\) such that
\begin{equation}
 \left|\operatorname{Var}_x F(X')
          -\eta\delta|g(x)|^2-\eta^2v_1^F(x)\right|
       \le C\eta^3q_x^{3/2},
 \qquad 0<\eta\le\eta_0,\quad \eta q_x\le c_0.
 \label{eq:frontier_var_remainder}
\end{equation}
The estimate also applies to a cutoff family with common derivative
bounds. The conditional variance includes all possible next states,
and its coefficients are evaluated at the pre-step point $x$.
\end{proposition}

\begin{proof}
Expand first at the drifted point. Write
\[
 y=x+\eta b(x),\qquad
 W=\sqrt\eta\,U+\eta Z(x,\zeta),\qquad
 U=\sqrt\delta\,\xi.
\]
The centered vector \(W\) has directional sub-Gaussian proxy
\(a_x=\eta\delta+\eta^2K^2q_x\le C\eta\).
In particular \(\E|W|^p\le C_p\eta^{p/2}\) for every
fixed \(p\). Taylor expansion to degree four gives
\[
 F(y+W)-F(y)=L+Q+C_3+C_4+R_5,
\]
where
\begin{align*}
 L&=g_y\cdot W,\qquad Q=\tfrac12H_y[W,W],\\
 C_3&=\tfrac16D^3F(y)[W,W,W],\qquad
 C_4=\tfrac1{24}D^4F(y)[W,W,W,W],\\
 \|R_5\|_2&\le C\eta^{5/2}.
\end{align*}
The last estimate uses the fifth derivative bound and the
tenth moment of \(W\). Every covariance involving \(R_5\)
is therefore \(O(\eta^3)\), and every polynomial product
of degree at least six is also \(O(\eta^3)\).

The relevant moment identities are
\begin{align*}
 \E W^{\otimes2}&=\eta\delta I+\eta^2\Sigma,\qquad
 \E W^{\otimes3}=\eta^3\E Z^{\otimes3},\\
 \E W^{\otimes4}&=\eta^2\E U^{\otimes4}
      +\eta^3\operatorname{Sym}(\E U^{\otimes2}
                                      \otimes\Sigma)
      +\eta^4\E Z^{\otimes4},\\
 \E W^{\otimes5}&=\eta^4\operatorname{Sym}
                  (\E U^{\otimes2}\otimes\E Z^{\otimes3})
                  +\eta^5\E Z^{\otimes5}.
\end{align*}
Here each symmetrization sums the distinct placements. The
potential term with four Gaussian factors and one innovation
vanishes because the innovation is centered. Hence
\[
 \|\E W^{\otimes3}\|\le C\eta^3q_x^{3/2},\qquad
 \|\E W^{\otimes5}\|\le C\eta^4q_x^{3/2},
\]
where the local condition absorbs the extra factor \(\eta q_x\)
in the pure fifth innovation moment.

The linear variance is exact:
\[
 \operatorname{Var}L
 =\eta\delta|g_y|^2+\eta^2g_y^\top\Sigma g_y.
\]
Moreover
\(2\operatorname{Cov}(L,Q)=O(\eta^3q_x^{3/2})\).
The fourth-moment formula and Gaussian pairings give
\begin{align*}
 \operatorname{Var}Q
 &=\frac{\eta^2\delta^2}{2}\|H_y\|_{\mathrm{HS}}^2
                               +O(\eta^3q_x),\\
 2\operatorname{Cov}(L,C_3)
 &=\eta^2\delta^2\sum_iD^3F(y)[g_y,e_i,e_i]
                               +O(\eta^3q_x).
\end{align*}
The two degree-five covariances are bounded by
\(C\eta^4q_x^{3/2}\). For
\(\operatorname{Cov}(Q,C_3)\), the product of the means
has this same order. Thus, with
\[
 A(y)=\tfrac12\|H_y\|_{\mathrm{HS}}^2
                  +\sum_iD^3F(y)[g_y,e_i,e_i],
\]
we obtain
\[
 \operatorname{Var}_xF(X')
 =\eta\delta|g_y|^2+\eta^2g_y^\top\Sigma g_y
                    +\eta^2\delta^2 A(y)
                    +O(\eta^3q_x^{3/2}).
\]
Return to \(x\). The bounded derivatives imply
\begin{align*}
 |g_y|^2&=|g_x|^2+2\eta H_x[b(x),g_x]
                                      +O(\eta^2|b(x)|^2),\\
 |g_y^\top\Sigma g_y-g_x^\top\Sigma g_x|
                  &\le C\eta|b(x)|\|\Sigma(x)\|
                    \le C\eta q_x^{3/2},\\
 |A(y)-A(x)|&\le C\eta|b(x)|.
\end{align*}
Substitution proves the assertion.
\end{proof}

The exponent \(3/2\) cannot be decreased for the general
bounded-derivative test-function class in this proposition.
For example, let \(d=1\), \(F(x)=\sin x\),
\(b(x)=-x\), and \(Z=x\zeta\) with \(\zeta\) standard
Gaussian. Then \(X'\) is Gaussian with mean
\((1-\eta)x\) and variance \(\eta\delta+\eta^2x^2\).
The coefficient of \(\eta^3\) in the corrected variance
contains
\[
 -2x^3 F'(x)F''(x)+O(1+x^2).
\]
Along \(x=\pi/4+2\pi n\) this is \(x^3+O(x^2)\).
For each such fixed state one may first send \(\eta\) to
zero, so that the local condition is satisfied. A uniform
\(C\eta^3q_x^a\) remainder with \(a<3/2\) would contradict
these coefficients. This example establishes sharpness over the stated class of test
functions. Sharpness for Poisson solutions of a fixed observable
would require a separate argument.

\subsection{A pointwise nonnegative variance completion}

\begin{proposition}[Positive completed energy]
\label{prop:frontier_positive_energy}
Set
\[
 t_F=\nabla\Delta F,\qquad
 \ell_F=H b+\frac\delta2 t_F,
\]
and define
\begin{equation}
 e_\eta^{+,F}
 =\delta|g+\eta\ell_F|^2
       +\eta|\sigma_0^\top g|^2
       +\frac{\eta\delta^2}{2}\|H\|_{\mathrm{HS}}^2.
 \label{eq:frontier_positive_energy}
\end{equation}
Then \(e_\eta^{+,F}\ge0\) pointwise and
\begin{equation}
 e_\eta^{+,F}
 =\delta|g|^2+\eta v_1^F+\eta^2\delta|\ell_F|^2,
 \qquad |\ell_F(x)|^2\le Cq_x.
 \label{eq:frontier_completion_identity}
\end{equation}
Under the assumptions of
Proposition~\ref{prop:frontier_variance_weighted},
\begin{equation}
 \left|\eta^{-1}\operatorname{Var}_xF(X')
                       -e_\eta^{+,F}(x)\right|
       \le C\eta^2q_x^{3/2}.
 \label{eq:frontier_positive_remainder}
\end{equation}
\end{proposition}
\begin{proof}
Expand the first square in
\eqref{eq:frontier_positive_energy}. The identity
\[
 2\delta\langle g,\ell_F\rangle
       =2\delta H[b,g]
          +\delta^2\sum_iD^3F[g,e_i,e_i]
\]
produces exactly the two signed terms of \(v_1^F\).
The remaining terms are squares. Linear growth of \(b\)
and the global derivative bounds give the estimate for
\(\ell_F\); combine it with
\eqref{eq:frontier_var_remainder}.
\end{proof}

For an Ornstein--Uhlenbeck model with constant innovation variance
\(\sigma^2\) and \(F(x)=x\), the completion is exactly
\(\delta+\eta\sigma^2\).
For nonlinear \(F\), both the Hessian and the third derivative
can contribute at first order.

\subsection{Global expansions under a uniform noise bound}

\begin{proposition}[Global bounds under a uniform innovation proxy]
\label{prop:frontier_uniform_proxy}
Suppose that the innovation has the uniform bound
\[
 \E e^{t\cdot Z(x,\zeta)}\le e^{K_0^2|t|^2/2}
       \quad\hbox{for every }x,t.
\]
With the same derivative assumptions as above,
\begin{equation}
 \left|\operatorname{Var}_xF(X')
          -\eta\delta|g|^2-\eta^2v_1^F\right|
       +\eta|\eta^{-1}\operatorname{Var}_xF(X')-e_\eta^{+,F}|
       \le C\eta^3(1+|b(x)|^2)
 \label{eq:frontier_global_variance}
\end{equation}
for every \(x\), without a condition on \(\eta q_x\).
If \(F\) also has a globally bounded sixth derivative, then
\begin{equation}
 |P_\eta F-F-\eta L_\eta F-\eta^2\mathcal A_2F|
       \le C\eta^3(1+|b(x)|^3)
 \label{eq:frontier_global_weak}
\end{equation}
for every \(x\). The global square-exponential bound for the
centered increment of any globally Lipschitz \(F\) also holds,
with scale \(\eta\) and constants independent of the state.
\end{proposition}

\begin{proof}
Now \(W\) has proxy \(\eta\delta+\eta^2K_0^2\le C\eta\)
for all \(x\), all innovation moments are bounded uniformly,
and \(\|\Sigma(x)\|\le K_0^2\).
The variance expansion at \(y=x+\eta b(x)\) used above has
an \(O(\eta^3)\) remainder. Returning to \(x\) adds at
most \(C\eta^3(|b|^2+|b|)\), proving
\eqref{eq:frontier_global_variance}, including the square
completion term.

For the weak formula, the centered-noise expansion at \(y\)
gives
\[
 \E F(y+W)-F(y)
 =\frac{\eta\delta}{2}\Delta F(y)
    +\frac{\eta^2}{2}\Sigma(x):D^2F(y)
    +\frac{\eta^2\delta^2}{8}\Delta^2F(y)+O(\eta^3).
\]
All odd Gaussian moments vanish; the third innovation moment
is of order \(\eta^3\), and the fifth-degree terms and
sixth-order remainder have at most that size. Expand
\(F(y)-F(x)\) to deterministic order two and
\(\Delta F(y)\) to order one. The remainders are bounded by
\(C\eta^3|b|^3\) and \(C\eta^3|b|^2\), respectively.
Moving each of the two order-\(\eta^2\) terms back to
\(x\) costs \(C\eta^3|b|\). This is exactly
\eqref{eq:frontier_global_weak}. Finally, the centered
increment is dominated, before centering, by the Lipschitz
constant times \(|W|\), proving the exponential assertion.
\end{proof}

The uniform proxy is stronger than bounded covariance. For
example, put \(a(x)=\sqrt{1+x^2}\) and let \(Z(x)\) take
\(+a(x)\) and \(-a(x)\) with probabilities
\(1/(2a(x)^2)\) each, and zero otherwise. Then
\[
 \E Z(x)=0,\qquad \E Z(x)^2=1,
 \qquad \E Z(x)^4=a(x)^2.
\]
Its covariance factor can be the smooth constant one, and it
satisfies the state-dependent proxy used at the start of this section.
Nevertheless its fourth moments are unbounded, and its
square-exponential bound at the innovation scale is not uniform
in the state. Thus a bounded covariance hypothesis alone cannot
justify Proposition~\ref{prop:frontier_uniform_proxy}.

\section{Contraction and exact clocks for the tilted chain}
\label{sec:clock}

Throughout this section Assumption~\ref{ass:cmd} holds.
Write $L=B_1$, $\Psi_\eta(x)=x+\eta b(x)$ and
$\vartheta_\eta=\delta+\eta\tau^2$. Combining the thermal noise with the Gaussian component of the
innovation gives the one-step law
\[
 Y=\Psi_\eta(x)+W,\qquad
 W=\eta B+\sqrt{\eta\vartheta_\eta}\,G,
 \qquad B\ \hbox{independent of }G.
\]
Take $F=f_\eta$ or $F=-f_\eta$ and define
\begin{equation}
 c_\eta(x)=\eta^{-1}\Var_xF(X_1),\qquad
 V_m=\eta\sum_{k<m}c_\eta(X_k),\qquad
 Q_{\eta,\lambda}(x,dy)
    =\frac{e^{\lambda F(y)}P_\eta(x,dy)}
                      {P_\eta e^{\lambda F}(x)}.
 \label{eq:actual_tilt}
\end{equation}
Both signs give the same variance. Since $L_\eta f_\eta=h-\theta_\eta$
and $h$ is nonconstant, $f_\eta$ is nonconstant. The continuity of
$f_\eta$ and the positive transition density on $\R^d$ then give
$c_\eta(x)>0$ at every $x$.

\subsection{Uniform estimates for the actual tilted kernel}

\begin{lemma}[Contraction and concentration of the tilted kernel]
\label{lem:tilted_kernel}
There are constants $\lambda_0,\eta_0,c,C>0$ such that for
$0<\eta\le\eta_0$ and $|\lambda|\le\lambda_0$,
\begin{align}
 W_1(Q_{\eta,\lambda}(x,\cdot),Q_{\eta,\lambda}(x',\cdot))
   &\le q_\eta|x-x'|,\qquad q_\eta\le1-c\eta,
                                      \label{eq:tilted_contraction}\\
 \E_x^\lambda e^{z(H(X_1)-\E_x^\lambda H(X_1))}
   &\le\exp\{C\eta z^2\Lip(H)^2/2\}
                       \quad(z\in\R).\label{eq:tilted_one_step}
\end{align}
The second assertion holds for every Lipschitz $H$.
The kernel has a unique invariant probability $\rho_{\eta,\lambda}$,
and its chain from $x_0$ satisfies
\begin{align}
 \sup_m\E^\lambda|X_m|^2&\le C(1+|x_0|^2),&
 \Prob^\lambda\{|X_m|>C(1+|x_0|)+u\}&\le2e^{-cu^2},
                                           \label{eq:tilted_state}\\
 W_1(\rho_{\eta,\lambda},\rho_{\eta,\lambda'})
       &\le C|\lambda-\lambda'|.&&\label{eq:tilted_parameter}
\end{align}
The invariant second moments are uniformly bounded.
\end{lemma}

\begin{proof}
The centered noise has density
\[
 k_\eta(w)=\E\varphi_{\eta\vartheta_\eta I}(w-\eta B),
 \qquad U_\eta=-\log k_\eta,
\]
where $\varphi_A$ is the centered Gaussian density with covariance
$A$. Differentiating under the bounded mixing law gives
\begin{equation}
 D^2U_\eta(w)
 =\frac{I}{\eta\vartheta_\eta}
      -\frac{\Cov(B\mid w)}{\vartheta_\eta^2}
 \succeq k_\eta^* I,
 \qquad k_\eta^*=(\eta\vartheta_\eta)^{-1}
                              -M^2/\vartheta_\eta^2.
 \label{eq:mixture_curvature}
\end{equation}
Here $\Cov(B\mid w)$ is computed under the conditional law of $B$
given $W=w$.
Since $|B|\le M$, reducing $\eta_0$ so that
$\eta M^2/\vartheta_\eta\le1/2$ gives
$k_\eta^*\ge(2\eta\vartheta_\eta)^{-1}$.
The Hessian is also bounded above by
$(\eta\vartheta_\eta)^{-1}I$.

For a given location $a$, use the noise coordinate $w=y-a$.
Its tilted potential is $U_\eta(w)-\lambda F(a+w)$, with
curvature at least $k_\eta^*-|\lambda|G_2$.
The auxiliary Langevin diffusion with this potential and
noise coefficient $\sqrt2 I$ is globally Lipschitz and
strongly dissipative. Its invariant density is proportional to
$e^{-U_\eta(w)+\lambda F(a+w)}$: strong convexity gives integrability,
and substitution into the adjoint generator gives stationarity.
Couple synchronously the diffusions for
locations $a,a'$. Splitting the drift difference into its
state difference and parameter difference gives
\[
 \frac d{ds}|w_s-w_s'|
 \le-(k_\eta^*-|\lambda|G_2)|w_s-w_s'|
                        +|\lambda|G_2|a-a'|.
\]
Pass to the invariant laws and translate back to $y$ to obtain
\begin{equation}
 W_1(y_a,y_{a'})
 \le\frac{k_\eta^*}{k_\eta^*-|\lambda|G_2}|a-a'|
 \le(1+C\eta|\lambda|)|a-a'|.
 \label{eq:tilted_location}
\end{equation}
At $\lambda=0$ the two kernels are translates. The deterministic
step satisfies
\[
 |\Psi_\eta(x)-\Psi_\eta(x')|^2
 \le(1-2\kappa\eta+L^2\eta^2)|x-x'|^2.
\]
For $\eta\le\kappa/L^2$, its Lipschitz constant is at most
$1-\kappa\eta/2$. Choose $\lambda_0$ sufficiently small
in \eqref{eq:tilted_location}. This proves
\eqref{eq:tilted_contraction}.

To prove one-step concentration, consider a strongly convex potential
of curvature $k$. Its diffusion
semigroup $S_s$ satisfies
$\Lip(S_sH)\le e^{-ks}\Lip(H)$ by synchronous coupling.
Starting from a fixed point, the Doob martingale for $H(Y_u)$
has quadratic variation at most
\[
 2\int_0^u\Lip(S_{u-s}H)^2ds\le\Lip(H)^2/k.
\]
The exponential martingale inequality therefore bounds its
centered moment generating function by
$\exp(z^2\Lip(H)^2/(2k))$. Pass to the invariant law using
convergence of means and Fatou's lemma. Smooth approximation
extends the assertion to Lipschitz $H$. In our case
$k=k_\eta^*-|\lambda|G_2\ge c/\eta$, proving
\eqref{eq:tilted_one_step}.

Integration by parts in the Gaussian component of the joint
tilted law of $B,G$ gives
\[
 \E^\lambda(Y-a)
   =\eta\E^\lambda B
       +\lambda\eta\vartheta_\eta\E^\lambda\nabla F(Y).
\]
Its norm is bounded by $C\eta$, uniformly in $a$.
Applying \eqref{eq:tilted_one_step} to the coordinates gives
$\operatorname{tr}\Cov^\lambda(Y)\le C\eta$.
The strong drift inequality at the origin and Young's inequality
now imply
\[
 \E_x^\lambda|X_1|^2\le(1-c\eta)|x|^2+C\eta.
\]
Iteration proves the moment bounds. Contraction on the complete $W_1$ space gives an invariant law.
Weak convergence from $x_0$ and lower semicontinuity give its second
moment bound. From every deterministic initial state the iterates
converge to this law. Integrating a bounded Lipschitz test function
against any invariant initial law and using dominated convergence
proves uniqueness among all invariant probabilities.

For the state concentration, the Doob differences for $H(X_m)$
have conditional sub-Gaussian proxies
$C\eta q_\eta^{2(m-j)}\Lip(H)^2$.
Their sum is at most $C\eta/(1-q_\eta^2)\Lip(H)^2\le C'\Lip(H)^2$.
Thus $H(X_m)$ is uniformly sub-Gaussian about its mean.
Use $H(x)=|x|$ and the second-moment bound to obtain
\eqref{eq:tilted_state}.
Finally, at a fixed location $a$, synchronous coupling of the
auxiliary diffusions with tilts $\lambda,\lambda'$ yields
\[
 W_1(y_{a,\lambda},y_{a,\lambda'})
       \le\frac{G_1|\lambda-\lambda'|}{k_\eta^*-\lambda_0G_2}
       \le C\eta|\lambda-\lambda'|.
\]
Use invariance and divide by $1-q_\eta\ge c\eta$ to prove
\eqref{eq:tilted_parameter}.
\end{proof}

\begin{lemma}[A bounded Lipschitz variance observable]
\label{lem:clock_variance}
Uniformly in sufficiently small $\eta$,
$0<c_\eta\le C$ and $\Lip(c_\eta)\le C$.
The deterministic means $\nu_{\eta,\lambda}=\rho_{\eta,\lambda}c_\eta$
are uniformly Lipschitz in $\lambda$ and, after decreasing fixed
$\eta_0,\lambda_0$ if necessary, satisfy
$0<\nu_*\le\nu_{\eta,\lambda}\le\nu^*<\infty$.
\end{lemma}
\begin{proof}
The noise $W$ is state-independent and has second moment at most
$C\eta$. An independent copy and the Lipschitz bound on $F$
give $\Var F(\Psi_\eta(x)+W)\le C\eta$.
Differentiation under the expectation gives, for $|v|=1$,
\[
 Dc_\eta(x)[v]=\frac2\eta\Cov\bigl(F(Y),DF(Y)[D\Psi_\eta(x)v]\bigr).
\]
Applying Cauchy--Schwarz to this covariance, with the independent-copy
bound for each factor, proves the uniform Lipschitz estimate.
Lemma~\ref{lem:tilted_kernel} now gives the claimed continuity
of $\nu_{\eta,\lambda}$.

We identify its zero-tilt limit. Couple the discrete chain on a
fixed physical-time interval with the limiting diffusion
$d\mathsf X_t=b(\mathsf X_t)dt+\sqrt\delta\,dB_t$ using the
same thermal increments. The additional increments
$\eta(B+\tau G')$ form a centered martingale with accumulated
second moment $O(\eta)$ on that interval. The Euler interpolation
identity and the Lipschitz drift, followed by the discrete
Gronwall inequality, give root mean square error $C_t\sqrt\eta$
for initial distributions with uniformly bounded second moment.
Indeed, the limiting diffusion has
$\E|\mathsf X_s-\mathsf X_{\lfloor s/\eta\rfloor\eta}|^2\le C_t\eta$;
integrating this local error in the drift and adding the extra
martingale proves the stated estimate.

Start with $\rho_{\eta,0}$ and use an integer number of steps
approximating a fixed $t_*>0$. Invariance of the discrete law
and $e^{-\kappa t}$ contraction of the limiting diffusion imply
\[
 W_1(\rho_{\eta,0},\pi_0)
 \le C_{t_*}\sqrt\eta+
       e^{-\kappa t_*/2}W_1(\rho_{\eta,0},\pi_0)
\]
for small $\eta$. Hence this distance tends to zero.
Lemma~\ref{lem:energy_positive} gives local convergence of
$\nabla f_\eta$ to $\nabla f_0$. Expanding around $\Psi_\eta(x)$
with the uniform Hessian bound shows, uniformly on compact sets,
$c_\eta(x)\to\delta|\nabla f_0(x)|^2$.
The uniform global bound and tightness therefore imply
\[
 \nu_{\eta,0}\longrightarrow
          \delta\pi_0|\nabla f_0|^2=\delta\mu_0>0.
\]
Uniform Lipschitz continuity in $\lambda$ completes the proof.
The lower bound on $\nu_{\eta,\lambda}$ depends on the fixed
observable through $\mu_0$. The upper derivative envelopes alone
do not bound $\mu_0$ away from zero.
\end{proof}

\subsection{An exact discrete Poisson equation}

\begin{proposition}[All-confidence concentration of the original clock]
\label{prop:exact_clock}
For $|\lambda|\le\lambda_0$ there is an anchored globally
Lipschitz function $u_{\eta,\lambda}$ satisfying
\[
 (Q_{\eta,\lambda}-I)u_{\eta,\lambda}
     =\eta(c_\eta-\nu_{\eta,\lambda}),\qquad
 u_{\eta,\lambda}(0)=0,\qquad\Lip(u_{\eta,\lambda})\le C.
\]
For $T=m\eta\ge1$ and every $t\ge1$,
\begin{equation}
 \Prob^\lambda\left\{
 \left|\frac{V_m}{T\nu_{\eta,\lambda}}-1\right|
                           >C\sqrt{t/T}\right\}\le4e^{-t}.
 \label{eq:exact_clock}
\end{equation}
Here $V_m$ uses the original kernel's conditional variance,
evaluated along the actual tilted path.
\end{proposition}
\begin{proof}
Define the anchored resolvent
\[
 u_{\eta,\lambda}(x)=-\eta\sum_{n=0}^\infty
  \{Q_{\eta,\lambda}^nc_\eta(x)-Q_{\eta,\lambda}^nc_\eta(0)\}.
\]
Contraction gives absolute convergence and
$\Lip(u)\le\eta\Lip(c_\eta)/(1-q_\eta)\le C$. For the partial sum
$u_N$ through $n=N$, anchoring cancels in the difference and
$(Q_{\eta,\lambda}-I)u_N
=\eta(c_\eta-Q_{\eta,\lambda}^{N+1}c_\eta)$.
The uniform linear bound on $u_N$ permits passage under the
one-step expectation. Taking $N\to\infty$ gives the equation. Consequently
\[
 V_m-T\nu_{\eta,\lambda}
  =u(X_m)-u(x_0)
    -\sum_{k<m}\{u(X_{k+1})-Q_{\eta,\lambda}u(X_k)\}.
\]
The last sum has sub-Gaussian proxy $CT$ by
\eqref{eq:tilted_one_step}. Equation~\eqref{eq:tilted_state}
and the uniform Lipschitz bound give
\[
 \Prob^\lambda\{|u(X_m)-u(x_0)|>C(1+\sqrt t)\}\le2e^{-t}.
\]
A union bound, $T,t\ge1$, and the lower bound on
$\nu_{\eta,\lambda}$ yield \eqref{eq:exact_clock}.
\end{proof}

\subsection{Cumulants of the full Poisson increment}

\begin{lemma}[Uniform third-cumulant cancellation]
\label{lem:cumulants}
Let $d_{k+1}=F(X_{k+1})-P_\eta F(X_k)$ and
$\psi_k(\lambda)=\log\E(e^{\lambda d_{k+1}}\mid\mathcal F_k)$.
There are constants $c,C>0$ such that
\begin{equation}
 \E(e^{c d_{k+1}^2/\eta}\mid\mathcal F_k)\le C,
 \qquad \sup_{|\lambda|\le\lambda_0}|\psi_k'''(\lambda)|\le C\eta^2.
 \label{eq:full_cumulants}
\end{equation}
The product exponential martingale for these increments has
transition kernel $Q_{\eta,\lambda}$ in \eqref{eq:actual_tilt}.
\end{lemma}
\begin{proof}
Fix a state and abbreviate $a=\Psi_\eta(x)$. The Lipschitz bound
on $F$ and the global sub-Gaussian proxy of $W$ prove the first
assertion, including centering. For the second write
\[
 F(a+W)-F(a)=A+R,\qquad A=\nabla F(a)\cdot W,
 \qquad |R|\le G_2|W|^2/2.
\]
Under the linear tilt proportional to $e^{\lambda A}$, the
Gaussian part is translated and remains independent of the
bounded part. Thus $A$ has third centered moment $O(\eta^3)$,
centered $L^j$ norm $O(\sqrt\eta)$, and $R$ has $L^j$ norm
$O(\eta)$, for every fixed $j$. These estimates are uniform in
$a$ and $|\lambda|\le\lambda_0$. Small $\eta_0$ also gives the
same moment bounds weighted by $e^{2|\lambda R|}$, since the
Gaussian variance is $O(\eta)$ and $B$ is bounded.

The density from the linear tilt to the full tilt is
$D=e^{\lambda R}/\E_{\rm lin}e^{\lambda R}$.
The inequality $|e^z-1|\le|z|e^{|z|}$ controls the numerator.
The denominator is at least $\exp(\lambda\E_{\rm lin}R)\ge e^{-C\eta}$
by Jensen's inequality. Hence $\|D-1\|_{L^2(\mathrm{lin})}\le C\eta$.
Cauchy--Schwarz shows that the mean of $A$ changes by
$O(\eta^{3/2})$ and its third centered moment by
$O(\eta^{5/2})$. Under the full tilt, the largest term in the
centered cubic expansion of $A+R$ is bounded by
\[
 |\E[(A-\E A)^2(R-\E R)]|\le C\eta^2;
\]
the other mixed terms are smaller. The third derivative of a
logarithmic moment generating function is precisely this tilted
third centered moment. Conditional subtraction of
$P_\eta F(x)$ leaves third cumulants unchanged, proving
\eqref{eq:full_cumulants}.
Finally, the conditional tilt factor equals
$e^{\lambda F(y)}/P_\eta e^{\lambda F}(x)$, which proves the
kernel assertion.
\end{proof}

\section{A self-normalized martingale comparison}
\label{sec:boundary}

The change of measure involves two predictable quadratic variations.
The original martingale supplies the random boundary. The centered
martingale under the tilt supplies the normal approximation.
We estimate their difference using conditional third cumulants.
Write $\overline\Phi=1-\Phi$, and let $d_K$ denote Kolmogorov distance.

\subsection{A bracket repair lemma}

\begin{lemma}[Repair of a bracket known with high probability]
\label{lem:bracket_repair}
Let $(e_j,\mathcal H_j)_{j=1}^n$ be martingale differences on an
arbitrary probability space.  Suppose that $|e_j|\le\varepsilon$
almost surely, where $0<\varepsilon\le1/2$, and that
\[
 \Prob\left(\left|\sum_{j=1}^n
          \E(e_j^2\mid\mathcal H_{j-1})-1\right|>D\right)\le p,
 \qquad 0<D\le1/4.
\]
Then
\begin{equation}
 d_K\left(\sum_{j=1}^n e_j,N(0,1)\right)
 \le C\{\varepsilon|\log\varepsilon|+\sqrt D\}+p.
 \label{eq:bracket_repair}
\end{equation}
\end{lemma}

\begin{proof}
Put $v_j=\E(e_j^2\mid\mathcal H_{j-1})$.  Retain the increments
until adding the next $v_j$ would make their accumulated predictable
variance exceed $1+D$; suppress that increment and all remaining
original increments.  This is a predictable operation.  The
resulting bracket $V_*$ is at most $1+D$.  Extend the probability
space by $K=\lceil\varepsilon^{-2}\rceil$ independent Rademacher
variables and append the increments
\[
 \left((1-D-V_*)_+/K\right)^{1/2}\zeta_i,
 \qquad 1\le i\le K.
\]
Their amplitudes are at most $\varepsilon$.  The final bracket is
$\max\{V_*,1-D\}\in[1-D,1+D]$ on every path.  On the event that
the original bracket lies in this interval no original increment
is suppressed and every appended increment is zero.  The two
terminal sums consequently agree with probability at least $1-p$.

Every increment $a_j$ of the repaired sequence satisfies
\[
 |\E(a_j^\ell\mid\mathcal H_{j-1})|
 \le\E(|a_j|^\ell\mid\mathcal H_{j-1})
 \le\varepsilon^{\ell-2}
       \E(a_j^2\mid\mathcal H_{j-1}),\qquad \ell\ge3.
\]
The martingale normal-approximation theorem of
Fan--Grama--Liu \cite[Theorem 3.1, equation (24)]{FGL2013}
therefore applies with their Bernstein parameter $\varepsilon$
and their bracket parameter $\delta=\sqrt D\le1/2$.  It gives
$C(\varepsilon|\log\varepsilon|+\sqrt D)$ for the repaired sum.
The coupling just constructed contributes at most $p$ to
Kolmogorov distance.  The argument is unchanged when the underlying
probability is an exponentially tilted measure.
\end{proof}

\subsection{Finite comparison at a random boundary}

Let $(d_{k+1},\mathcal F_{k+1})_{k=0}^{m-1}$ be real martingale
differences under $\Prob$, let $T=m\eta$, and define
\begin{align}
 S&=\sum_{k=0}^{m-1}d_{k+1},&
 v_k&=\E(d_{k+1}^2\mid\mathcal F_k),&
 V&=\sum_{k=0}^{m-1}v_k, \notag\\
 \psi_k(\lambda)&=\log\E(e^{\lambda d_{k+1}}\mid\mathcal F_k),&
 \Psi(\lambda)&=\sum_{k=0}^{m-1}\psi_k(\lambda),&
 \frac{d\mathbb Q_\lambda}{d\Prob}\bigg|_{\mathcal F_m}
 &=e^{\lambda S-\Psi(\lambda)}.
 \label{eq:abstract_martingale_tilt}
\end{align}
The last expression is the terminal value of a positive
mean-one product martingale whenever the conditional moment
generating functions below are finite.

\begin{proposition}[Finite random-boundary comparison]
\label{prop:boundary_transfer}
Fix $c_0,C_0,\lambda_0,\nu_*,\nu^*>0$.
Suppose $0<\eta\le1$, $T=m\eta\ge2$, and, almost surely,
\begin{equation}
 \E\left(e^{c_0d_{k+1}^2/\eta}\mid\mathcal F_k\right)\le C_0,
 \qquad
 \sup_{|\lambda|\le\lambda_0}|\psi_k'''(\lambda)|
       \le C_0\eta^2.
 \label{eq:boundary_global_cumulants}
\end{equation}
Assume that a deterministic continuous function
$\lambda\mapsto\nu_\lambda\in[\nu_*,\nu^*]$ on
$[-\lambda_0,\lambda_0]$ satisfies, for every $t\ge1$,
\begin{equation}
 \mathbb Q_\lambda\left(
  \left|\frac{V}{T\nu_\lambda}-1\right|
       >C_0\sqrt{t/T}\right)\le C_0e^{-t}.
 \label{eq:boundary_original_clock}
\end{equation}
Suppose also that $V>0$ almost surely.
For each fixed $J\ge2$, there are constants $C_J,C,c>0$,
depending only on $J$ and the displayed input constants, such
that the following conclusion holds.  Set
\begin{align}
 D&=C_J\left\{\sqrt{\frac{\log(T+e)}T}
                       +\frac{\eta r}{\sqrt T}\right\},&
 \varepsilon&=C_J\sqrt{\frac{\eta\log(m+e)}T}, \notag\\
 B_r&=\frac{\eta r^3}{\sqrt T},&
 E_r&=(1+r)\sqrt D+(1+r)^2D
       +(1+r)\varepsilon|\log\varepsilon|+B_r.
 \label{eq:boundary_error_parameters}
\end{align}
If $r\ge1$,
\begin{equation}
 \frac r{\sqrt{T\nu_*}}\le\lambda_0,\qquad
 D\le\frac14,\qquad \varepsilon\le e^{-1},\qquad r^2\le cT,
 \label{eq:boundary_finite_conditions}
\end{equation}
then
\begin{equation}
 \sup_{0\le x\le r}
 \left|\frac{\Prob(S>x\sqrt V)}{\overline\Phi(x)}-1\right|
 \le C E_re^{CE_r}
       +C_J(1+r)(T+e)^{-J}e^{CE_r}.
 \label{eq:boundary_finite}
\end{equation}
The same bound holds with $>$ replaced by $\ge$, and for the
two corresponding lower tails.
\end{proposition}

\begin{proof}
All constants below are uniform in the permitted parameters.
The square-exponential bound gives $v_k\le C\eta$, hence
$V\le CT$ on every path.  At the origin,
$\psi_k(0)=\psi_k'(0)=0$ and $\psi_k''(0)=v_k$.
Integrating the third-derivative estimate gives
\begin{align}
 |\Psi(\lambda)-\lambda^2V/2|&\le C\eta T|\lambda|^3,\notag\\
 \left|\sum_k\psi_k'(\lambda)-\lambda V\right|
    &\le C\eta T\lambda^2,\qquad
 \left|\sum_k\psi_k''(\lambda)-V\right|
    \le C\eta T|\lambda|.
 \label{eq:boundary_cumulant_integrals}
\end{align}

\paragraph{Choice of the tilt and its centered martingale.}
Fix $x\in[0,r]$.  By continuity and the lower bound on
$\nu_\lambda$, there is a solution
\[
 0\le\lambda\le\frac{x}{\sqrt{T\nu_*}},\qquad
 \lambda\sqrt{T\nu_\lambda}=x.
\]
Choose any such $\lambda$ and put
$\sigma=\sqrt{T\nu_\lambda}$,
$t_\lambda=V/\sigma^2$, and
\[
 U_\lambda=\frac{S-\sum_k\psi_k'(\lambda)}\sigma.
\]
Under $\mathbb Q_\lambda$ the centered increments have
conditional means zero and variances $\psi_k''(\lambda)$.
Thus the bracket of $U_\lambda$ is
$\sigma^{-2}\sum_k\psi_k''(\lambda)$, whereas
$t_\lambda=\sigma^{-2}\sum_k\psi_k''(0)$ is the original
bracket evaluated on the same path.  By
\eqref{eq:boundary_cumulant_integrals} their difference is at most
$C\eta x/\sqrt T$.

\paragraph{A Kolmogorov estimate under the tilt.}
Conditional Jensen gives $\psi_k(\lambda)\ge0$.
Young's inequality in the conditional change of measure implies,
for fixed $c_1,C_1>0$,
\[
 \E^{\mathbb Q_\lambda}\left[
  \exp\left\{c_1|d_{k+1}-\psi_k'(\lambda)|^2/\eta\right\}
       \mid\mathcal F_k\right]\le C_1.
\]
Indeed, $|\lambda d|\le c_0d^2/(4\eta)+C\eta\lambda_0^2$;
the conditional tilted first moment is $O(\sqrt\eta)$, and
centering only changes the constants.
Denote these centered tilted increments by $a_{k+1}$ and let
\[
 L_J=A_J\sqrt{\eta\log(m+e)},\qquad
 \widetilde a_{k+1}
  =a_{k+1}\mathbf1_{\{|a_{k+1}|\le L_J\}}
   -\E^{\mathbb Q_\lambda}
       (a_{k+1}\mathbf1_{\{|a_{k+1}|\le L_J\}}
            \mid\mathcal F_k).
\]
Taking the fixed constant $A_J$ sufficiently large gives, for
$j=0,1,2$ and any prescribed fixed power $K$,
\[
 \E^{\mathbb Q_\lambda}\left[
  |a_{k+1}|^j\mathbf1_{\{|a_{k+1}|>L_J\}}
       \mid\mathcal F_k\right]
 \le C_J\eta^{j/2}(m+e)^{-K}.
\]
The probability of deleting an increment is therefore at most
$C_Jm(m+e)^{-K}$.  On its complement, the difference between the
two normalized sums is at most
$C_J\sqrt m(m+e)^{-K}$.  The normalized bracket difference is
at most $C_J(m+e)^{-K}$: use the $j=2$ bound and the square of
the conditional deleted first moment, sum over $m$, and divide
by $\sigma^2\ge T\nu_*$.
Since $m\ge T$, these three errors are bounded by
$C_J(T+e)^{-J-2}$ after increasing $A_J$.

Apply \eqref{eq:boundary_original_clock} at a sufficiently
large fixed multiple of $\log(T+e)$, and use
\eqref{eq:boundary_cumulant_integrals}.  The normalized clipped
increments are bounded by $\varepsilon$ in
\eqref{eq:boundary_error_parameters}, and their bracket differs
from one by at most $D$, except with probability
$C_J(T+e)^{-J}$.  Lemma~\ref{lem:bracket_repair}, under
$\mathbb Q_\lambda$, followed by the bounded normal density to
absorb the small recentering shift, proves
\begin{equation}
 d_K(U_\lambda,N(0,1))
 \le C_J\{\sqrt D+\varepsilon|\log\varepsilon|
                         +(T+e)^{-J}\}.
 \label{eq:boundary_KS}
\end{equation}
The deletion probability enters as an absolute error under the
tilted measure, which accounts for the $\log(m+e)$ in $L_J$.

\paragraph{The random boundary and the likelihood weight.}
Put $Z_\lambda=(S-x\sqrt V)/\sigma$ and
$R_\psi=\Psi(\lambda)-\lambda^2V/2$.  Completion of the square
gives the exact identity
\begin{align}
 \Prob(S>x\sqrt V)
 &=e^{-x^2/2}\E^{\mathbb Q_\lambda}
    [e^{-xZ_\lambda}\mathbf1_{\{Z_\lambda>0\}}W_\lambda],
      \notag\\
 W_\lambda
 &=\exp\left\{R_\psi+\frac{x^2}2
                          (\sqrt{t_\lambda}-1)^2\right\}.
 \label{eq:boundary_identity}
\end{align}
In particular, the clock-square term is positive.  Also
\begin{equation}
 Z_\lambda
  =U_\lambda+x(t_\lambda-\sqrt{t_\lambda})
       +\frac{\sum_k\psi_k'(\lambda)-\lambda V}\sigma.
 \label{eq:boundary_displacement}
\end{equation}
Let $h_J=C_J\sqrt{\log(T+e)/T}$, with the constant chosen
below, and let $H=\{|t_\lambda-1|\le h_J\}$.  Constants in
$D$ may be chosen so that $h_J\le D$.  Then
$\mathbb Q_\lambda(H^c)\le C_J(T+e)^{-J}$ and on $H$,
\[
 |Z_\lambda-U_\lambda|
 \le C\{xD+\eta x^2/\sqrt T\}.
\]
It follows from \eqref{eq:boundary_KS} that the Kolmogorov
error of $Z_\lambda$ is at most
\[
 \kappa_x=C_J\{\sqrt D+\varepsilon|\log\varepsilon|
            +xD+\eta x^2/\sqrt T+(T+e)^{-J}\}.
\]
The function $z\mapsto e^{-xz}\mathbf1_{\{z>0\}}$ has total
variation at most two.  Stieltjes integration by parts gives
\begin{equation}
 \left|\E^{\mathbb Q_\lambda}
      [e^{-xZ_\lambda}\mathbf1_{\{Z_\lambda>0\}}]-I(x)\right|
 \le2\kappa_x,\qquad
 I(x)=e^{x^2/2}\overline\Phi(x)\asymp(1+x)^{-1}.
 \label{eq:boundary_unweighted}
\end{equation}
This includes $x=0$.

\paragraph{Integrating the positive clock-square term.}
For $U=|t_\lambda-1|$, the all-confidence estimate
\eqref{eq:boundary_original_clock} implies
\[
 \mathbb Q_\lambda(U>v)\le C e^{-c_1Tv^2},\qquad v\ge0.
\]
For $v$ below a constant times $T^{-1/2}$ this follows by
enlarging $C$; above that threshold substitute a constant
multiple of $Tv^2$ for the confidence parameter.  For
$0\le\gamma\le c_1T/2$, tail integration yields
\begin{align*}
 \E^{\mathbb Q_\lambda}
   [e^{\gamma U^2}\mathbf1_{\{U>h_J\}}]
 &\le C e^{-(c_1T-\gamma)h_J^2}
       +2C\gamma\int_{h_J}^{\infty}
                    v e^{-(c_1T-\gamma)v^2}\,dv\\
 &\le C e^{-c_1Th_J^2/2}.
\end{align*}
Choose $c$ in \eqref{eq:boundary_finite_conditions} small
enough that $\gamma=x^2/2$ is permitted.  Increasing the fixed
constant in $h_J$ gives
\begin{equation}
 \E^{\mathbb Q_\lambda}
  [e^{x^2U^2/2}\mathbf1_{H^c}]
       \le C_J(T+e)^{-J},\qquad 0\le x\le r.
 \label{eq:boundary_weighted_tail}
\end{equation}
This estimate controls the positive weight on the exceptional
event itself; replacing it by a supremum would create an
unnecessary factor $e^{Cr^2}$.

By \eqref{eq:boundary_cumulant_integrals}, $|R_\psi|\le CB_r$.
On $H$, therefore,
$|\log W_\lambda|\le w=C(B_r+r^2D^2)$.
On $H^c$, use $|\sqrt{t_\lambda}-1|\le U$ and
\eqref{eq:boundary_weighted_tail}.  Since
$0\le e^{-xZ_\lambda}\mathbf1_{\{Z_\lambda>0\}}\le1$,
the difference of the weighted and unweighted expectations in
\eqref{eq:boundary_identity} and \eqref{eq:boundary_unweighted}
is at most
\[
 (e^w-1)(I(x)+2\kappa_x)
       +C_Je^{CB_r}(T+e)^{-J}.
\]
Divide by $I(x)\ge c/(1+x)$.  The quantities
$w$ and $(1+x)\kappa_x$ are bounded by $CE_r$ and
$CE_r+C_J(1+r)(T+e)^{-J}$, respectively.  Here
$r^2D^2\le r^2D$ and
$(1+x)\eta x^2/\sqrt T\le2B_r$ because $r\ge1$.
This proves \eqref{eq:boundary_finite}.

For a non-strict tail, replace $\mathbf1_{\{z>0\}}$ throughout
by $\mathbf1_{\{z\ge0\}}$.  Its total variation is the same;
Stieltjes integration, using one-sided distribution functions,
gives the same bound because the normal law has no atoms.
The assumption $V>0$ identifies these events with the respective
tails of $S/\sqrt V$.  Applying the argument to $-d_{k+1}$
uses the hypotheses for negative tilts and proves the lower
tail assertions.
\end{proof}

\begin{theorem}[CMD with the exact tilted clock]
\label{thm:martingale_CMD}
Suppose that the hypotheses of Proposition~\ref{prop:boundary_transfer}
hold uniformly along a family with
$\eta\downarrow0$, $T=m\eta\to\infty$, and $r\to\infty$.
If
\begin{equation}
 \frac{r^4\log(T+e)}T\longrightarrow0,
 \qquad \frac{\eta r^3}{\sqrt T}\longrightarrow0,
 \label{eq:martingale_CMD_conditions}
\end{equation}
then
\begin{equation}
 \sup_{0\le x\le r}
  \left|\frac{\Prob(S/\sqrt V>x)}{\overline\Phi(x)}-1\right|
       \longrightarrow0.
 \label{eq:martingale_CMD}
\end{equation}
The same conclusion holds for all four strict and non-strict
upper and lower tails.
\end{theorem}

\begin{proof}
The first condition implies $r=o(T^{1/4})$ and
$r^2\sqrt{\log(T+e)/T}\to0$.  In the notation of
\eqref{eq:boundary_error_parameters},
\[
 r^2D\le C_J\left\{r^2\sqrt{\frac{\log(T+e)}T}
                         +\frac{\eta r^3}{\sqrt T}\right\}\to0,
 \qquad r\sqrt D=\sqrt{r^2D}\to0.
\]
Since $T=m\eta$ and $\eta\le1$, we have $m\ge T$ and
$\varepsilon=C_J\sqrt{\log(m+e)/m}$. The function
$u\mapsto u^{-1/2}\log^{3/2}(u+e)$ decreases for large $u$.
Thus, for all sufficiently large $T$,
\[
 (1+r)\varepsilon|\log\varepsilon|
 \le C_J(1+r)\frac{\log^{3/2}(T+e)}{\sqrt T}\longrightarrow0,
\]
where the limit follows from $r=o(T^{1/4})$. These estimates
also imply the finite restrictions in \eqref{eq:boundary_finite_conditions}.
Consequently $E_r\to0$.  For any fixed $J\ge2$, the second
term in \eqref{eq:boundary_finite} also vanishes.
\end{proof}

\begin{remark}[What determines the window]
\label{rem:boundary_window}
The third-cumulant error is $\eta r^3/\sqrt T$.
The condition $r^4\log T/T\to0$ comes from the
$\sqrt D$ loss in the martingale Kolmogorov estimate and the
first-order displacement of the random boundary. An additional
error of order $\eta$ in \eqref{eq:boundary_original_clock}
would require $r^2\eta\to0$ in this comparison.
\end{remark}

\subsection{Simultaneous perturbations of numerator and denominator}

\begin{lemma}[Dependent perturbation transfer]
\label{lem:transfer}
Let $W=U/\sqrt V$ and $\widehat W=(U+\Delta)/\sqrt{\widehat V}$,
where $V>0$ and $\widehat V>0$ almost surely.
Suppose all four strict and non-strict upper and lower tails
of $W$ have relative normal approximation error at most
$\epsilon_0$ on $[0,r+1]$.  On an event $G$ with
$\Prob(G^c)\le p$, suppose
\[
 \left|\frac{\widehat V}V-1\right|\le\beta<\frac12,
 \qquad |\Delta|\le a\sqrt V.
\]
There is an absolute $c>0$ such that, if
\[
 A=(1+r)a+(1+r)^2\beta\le c,
\]
then
\begin{equation}
 \sup_{0\le x\le r}
 \left|\frac{\Prob(\widehat W>x)}{\overline\Phi(x)}-1\right|
 \le C(\epsilon_0+A)e^{CA}
       +\frac p{\overline\Phi(r)}.
 \label{eq:dependent_transfer}
\end{equation}
The same conclusion holds for the other three tail conventions.
No independence is required between any of these quantities.
\end{lemma}

\begin{proof}
For $x\ge0$, pointwise inclusions on $G$ give
\begin{align*}
 \Prob(W>x\sqrt{1+\beta}+a)-p
 &\le\Prob(\widehat W>x)\\
 &\le\Prob(W>x\sqrt{1-\beta}-a)+p.
\end{align*}
Both new thresholds differ from $x$ by at most $C(x\beta+a)$
and lie in $[-1,r+1]$ when $A\le c$.  The normal hazard
function satisfies
$\varphi(z)/\overline\Phi(z)\le C(1+z_+)$, so integration
over this shift gives
\[
 \left|\log\frac{\overline\Phi(x+v)}{\overline\Phi(x)}\right|
 \le C\{(1+x)|v|+v^2\}\le CA.
\]
If a threshold $z$ is negative, then $x\le Ca$, and
$\overline\Phi(x)$ is bounded away from zero.  Use
$\Prob(W>z)=1-\Prob(-W\ge-z)$ and the assumed lower-tail
approximation to obtain the same $C\epsilon_0$ error after
division by $\overline\Phi(x)$.  Positive thresholds use the
upper-tail approximation directly.  The inclusions and the
normal-tail ratio estimate now prove
\eqref{eq:dependent_transfer}.  Replacing the strict inequalities
and, if necessary, applying the argument to $-W$ proves the
remaining cases.
\end{proof}

\section{Localization and polynomial occupation on the original chain}
\label{sec:occupation}

A state-independent upper bound on the noise proxy lets us choose
the step-size restriction uniformly in the localization radius.
We will take that radius to grow with the range of deviations.

\begin{lemma}[Uniform-proxy localization and occupation]
\label{lem:occupation}
Consider an adapted chain in $\R^d$ of the form
\[
 X_{k+1}=X_k+\eta b(X_k)+\xi_{k+1},\qquad X_0=x_0,
\]
where $x_0$ is deterministic.  Suppose, with fixed positive
constants $\kappa,A,L,N$, that
\begin{equation}
 x\cdot b(x)\le-\kappa|x|^2+A,
 \qquad |b(x)|\le L(1+|x|),
 \label{eq:occupation_drift}
\end{equation}
and that the conditional noise is centered and satisfies
\begin{equation}
 \E(e^{u\cdot\xi_{k+1}}\mid\mathcal F_k)
       \le\exp\{N\eta|u|^2/2\},\qquad u\in\R^d.
 \label{eq:occupation_uniform_noise}
\end{equation}
There are $\eta_0,\theta,c,C>0$, depending only on the
displayed constants and $d$, such that the following holds for
$0<\eta\le\eta_0$, $m\ge1$, $T=m\eta$, and
$R\ge1+|x_0|$.  Put
\[
 q(x)=1+|x|^2,\qquad
 \tau_R=\inf\{k\ge0:|X_k|>R\},\qquad I_k=\mathbf1_{\{k<\tau_R\}}.
\]
Then
\begin{equation}
 \Prob(\tau_R\le m)
 \le\{e^{\theta|x_0|^2}+CT\}e^{-\theta R^2}.
 \label{eq:occupation_exit}
\end{equation}
Moreover, for every $t\ge0$,
\begin{align}
 \Prob\left(\eta\sum_{k=0}^{m-1}I_kq(X_k)
                >C\{T+t+q(x_0)\}\right)&\le e^{-t},
 \label{eq:occupation_quadratic}\\
 \Prob\left(\eta\sum_{k=0}^{m-1}I_kq(X_k)^2
                >C\{T+R^2t+q(x_0)^2\}\right)&\le e^{-t}.
 \label{eq:occupation_quartic}
\end{align}
The constants and $\eta_0$ are independent of $R,m,t$.
\end{lemma}

\begin{proof}
Write $y=x+\eta b(x)$ and suppress conditional subscripts
when the starting state is $x$.  The drift assumptions give,
after reducing $\eta_0$,
\begin{equation}
 |y|^2\le(1-\kappa\eta)|x|^2+C\eta,
 \qquad q(y)\le Cq(x).
 \label{eq:occupation_deterministic_step}
\end{equation}
We first record consequences of the uniform noise proxy.
Introducing an independent standard Gaussian vector and
integrating its moment generating function gives, for
$2aN\eta<1$,
\begin{equation}
 \E e^{a|y+\xi|^2}
 \le(1-2aN\eta)^{-d/2}
       \exp\left\{\frac{a|y|^2}{1-2aN\eta}\right\}.
 \label{eq:occupation_gaussian_identity}
\end{equation}
Indeed, $e^{a|z|^2}=\E_Ge^{\sqrt{2a}\,G\cdot z}$, and
\eqref{eq:occupation_uniform_noise} may be applied conditionally
for each value of $G$.  In particular,
\[
 \E e^{|\xi|^2/(4N\eta)}\le2^{d/2}.
\]
For each fixed $a\ge0$ and integer $j\ge1$, it follows that
\begin{equation}
 \E[|\xi|^{2j}e^{a|\xi|^2}]\le C_{a,j}\eta^j
 \label{eq:occupation_noise_moments}
\end{equation}
once $\eta_0$ is sufficiently small for that fixed $a$.

\paragraph{Quadratic Lyapunov function and exit.}
Choose a fixed sufficiently small $\theta>0$ in
\eqref{eq:occupation_gaussian_identity}.  Combining it with
\eqref{eq:occupation_deterministic_step} yields the global bound
\begin{equation}
 \E_x e^{\theta|X_1|^2}
 \le e^{\theta|x|^2}\exp\{\eta(C-c|x|^2)\}.
 \label{eq:occupation_quadratic_drift}
\end{equation}
The right-hand side is at most $e^{\theta|x|^2}+C\eta$:
outside a fixed ball the extra factor is at most one, and
inside that ball the exponential function is bounded uniformly.
Apply this additive drift inequality to $X_{k\wedge\tau_R}$,
including its value at the exit step, to obtain
\[
 \E e^{\theta|X_{m\wedge\tau_R}|^2}
       \le e^{\theta|x_0|^2}+CT.
\]
On $\{\tau_R\le m\}$ its exponent is greater than
$\theta R^2$, proving \eqref{eq:occupation_exit}.

Multiplying \eqref{eq:occupation_quadratic_drift} over the
stopped steps shows that
\[
 \exp\left\{\theta|X_{j\wedge\tau_R}|^2-\theta|x_0|^2
       +c\eta\sum_{k<j}I_k|X_k|^2-C\eta\sum_{k<j}I_k\right\}
\]
is a nonnegative supermartingale of initial value one.
Its terminal squared norm is nonnegative.  Markov's inequality,
and $\eta\sum_{k<m}I_k\le T$, therefore give
\eqref{eq:occupation_quadratic}.

\paragraph{A convex quartic function with quadratic growth at infinity.}
Choose a fixed smooth increasing convex function
$\phi:[0,\infty)\to[0,\infty)$ such that
$\phi(z)=z^2$ for $z\le9$, $\phi$ is affine for $z\ge16$,
and $\phi',\phi''$ are bounded.  For example, specify a
nonnegative smooth second derivative equal to two on $[0,9]$
and zero on $[16,\infty)$, and integrate twice from zero.
Define
\[
 \psi_R(x)=R^2\phi\big(q(x)/R^2\big).
\]
This function is nonnegative and convex.  On $|x|\le2R$ it
equals $q(x)^2/R^2$, and globally it satisfies
\begin{equation}
 0\preceq D^2\psi_R(x),\qquad
 \|D^2\psi_R(x)\|\le C,\qquad
 \|D^2\psi_R(x)\|\le Cq(x)/R^2.
 \label{eq:occupation_truncated_hessian}
\end{equation}
These bounds follow by differentiating $R^2\phi(q/R^2)$;
the second derivative of $\phi$ vanishes above 16, and
$\phi'(z)\le C\min\{z,1\}$.

For $|x|\le R$ and small fixed $\eta_0$, the segment from
$x$ to $y=x+\eta b(x)$ lies in $\{|z|\le2R\}$.
Using \eqref{eq:occupation_drift} and Taylor's formula gives
\begin{equation}
 \psi_R(y)-\psi_R(x)
       \le\frac\eta{R^2}\{C-cq(x)^2\}.
 \label{eq:occupation_quartic_deterministic}
\end{equation}
The first-order term is
$4\eta q(x)x\cdot b(x)/R^2$ and is bounded by
$\eta R^{-2}\{C-c_1q(x)^2\}$.
The second-order term is at most
$C\eta^2q(x)^2/R^2$ by linear growth of $b$ and
\eqref{eq:occupation_truncated_hessian}; a fixed reduction
of $\eta_0$ absorbs it.

Write
\[
 \psi_R(y+\xi)-\psi_R(y)=\ell+Q,
 \qquad \ell=\nabla\psi_R(y)\cdot\xi.
\]
Convexity and the two Hessian bounds imply
\begin{equation}
 0\le Q\le C|\xi|^2,
 \qquad
 Q\le\frac C{R^2}\{q(y)|\xi|^2+|\xi|^4\}.
 \label{eq:occupation_noise_remainder}
\end{equation}
Also $|\nabla\psi_R(y)|^2\le Cq(x)^3/R^4$.
For a small fixed $\alpha>0$, conditional Cauchy--Schwarz
and \eqref{eq:occupation_uniform_noise} give
\[
 \log\E e^{\alpha(\ell+Q)}
 \le C\alpha^2\eta\frac{q(x)^3}{R^4}
                         +\frac12\log\E e^{2\alpha Q}.
\]
The inequality $e^v-1\le ve^v$ for $v\ge0$,
\eqref{eq:occupation_noise_remainder}, and
\eqref{eq:occupation_noise_moments} show that
\[
 \log\E e^{2\alpha Q}
 \le C\alpha\eta\frac{q(y)+\eta}{R^2}
 \le C\alpha\eta\frac{q(x)}{R^2}.
\]
On $|x|\le R$, $q(x)/R^2\le2$.  Thus the preceding
linear-noise term is at most
$C\alpha^2\eta q(x)^2/R^2$.
Choose $\alpha$ small enough to absorb it in the negative
term of $\alpha$ times
\eqref{eq:occupation_quartic_deterministic}; then absorb
$C\alpha q(x)$ in that negative quadratic polynomial.
We obtain
\begin{equation}
 \E_x e^{\alpha\psi_R(X_1)}
 \le e^{\alpha\psi_R(x)}
       \exp\left\{\frac\eta{R^2}(C-cq(x)^2)\right\},
 \qquad |x|\le R.
 \label{eq:occupation_quartic_drift}
\end{equation}
Every parameter used here is fixed independently of $R$.
The globally quadratic growth of $\psi_R$ is what permits
the exit overshoot in this exponential estimate.

As in the quadratic argument,
\[
 \exp\left\{\alpha\psi_R(X_{j\wedge\tau_R})
       -\alpha\psi_R(x_0)
       +\frac{c\eta}{R^2}\sum_{k<j}I_kq(X_k)^2
       -\frac{C\eta}{R^2}\sum_{k<j}I_k\right\}
\]
is a nonnegative supermartingale.  Drop its nonnegative
terminal Lyapunov value and use
$R^2\psi_R(x_0)=q(x_0)^2$.  Markov's inequality then gives
\eqref{eq:occupation_quartic}.  The same step-size restriction therefore works at every $R\ge1+|x_0|$.
\end{proof}

\begin{corollary}[A simultaneous occupation bound]
\label{cor:occupation_good_event}
Under the hypotheses of Lemma~\ref{lem:occupation}, fix $d$,
$x_0$, and $J\ge1$.  For $T\ge1$ and $r\ge1$ set
\[
 s=d+(r+1)^2+\log(T+e),\qquad R^2=C_Js.
\]
The constant $C_J$ can be chosen so that an event $G_J$
satisfies
\begin{align}
 \Prob(G_J^c)&\le C_J(T+e)^{-J}e^{-J(r+1)^2},
 \label{eq:occupation_good_probability}\\
 \max_{0\le k\le m}|X_k|&\le R,\qquad
 H_2:=\eta\sum_{k=0}^{m-1}q(X_k)\le C_J(T+s),
 \notag\\
 H_4:=\eta\sum_{k=0}^{m-1}q(X_k)^2&\le C_J(T+s^2)
 \quad\hbox{on }G_J.
 \label{eq:occupation_good_bounds}
\end{align}
If $s^2/T\to0$, then, eventually on $G_J$,
\begin{equation}
 H_2+H_4+H_3\le C_JT,
 \qquad H_3:=\eta\sum_{k=0}^{m-1}q(X_k)^{3/2}.
 \label{eq:occupation_cubic}
\end{equation}
Under the same condition $s^2/T\to0$, if $F$ is uniformly Lipschitz and
$|j_\eta(x)|\le C\eta^2q(x)^{3/2}$, then on $G_J$,
\begin{equation}
 |F(X_m)-F(x_0)|
       +\left|\eta\sum_{k=0}^{m-1}j_\eta(X_k)\right|
       \le C_J(R+\eta^2T).
 \label{eq:occupation_numerator_remainder}
\end{equation}
\end{corollary}

\begin{proof}
Use Lemma~\ref{lem:occupation} with $t=A_Js$ in both
occupation estimates and enlarge $C_J$ in $R^2=C_Js$.
Its exit bound is then at most
$C_J(T+e)^{-J}e^{-J(r+1)^2}$, as are the two occupation
failure probabilities.  On the event of no exit, stopped and
unstopped sums coincide.  This proves
\eqref{eq:occupation_good_probability}--\eqref{eq:occupation_good_bounds}.
When $s^2/T\to0$, the first two sums are bounded by $C_JT$,
and Cauchy--Schwarz gives $H_3\le\sqrt{H_2H_4}$.
Finally the endpoint difference is at most
$\Lip(F)(R+|x_0|)$ and the accumulated remainder is at most
$C\eta^2H_3$, proving \eqref{eq:occupation_numerator_remainder}.
\end{proof}

\begin{remark}[Relation to the CMD window]
\label{rem:occupation_window}
For fixed $d$, the condition $r^4\log(T+e)/T\to0$ implies
$s^2/T\to0$ and $rR/\sqrt T\to0$.
The original chain uses this occupation event to bound its weak and
variance remainders. Under the tilted law,
Proposition~\ref{prop:exact_clock} instead gives
\eqref{eq:boundary_original_clock} for the predictable quadratic
variation.
\end{remark}

\section{The trajectory statistic with bias and variance corrections}
\label{sec:trajectory}

We first approximate the tails of the martingale normalized by its
predictable quadratic variation. The one-step expansions then replace
the martingale and its variance by quantities averaged along the
observed trajectory.

\begin{corollary}[Full-increment martingale CMD]
\label{cor:sgld_martingale}
Under Assumption~\ref{ass:cmd}, take $F=f_\eta$ or $F=-f_\eta$,
\[
 S_m=\sum_{k<m}\{F(X_{k+1})-P_\eta F(X_k)\},\qquad
 V_m=\sum_{k<m}\Var_{X_k}F(X_{k+1}).
\]
If $\eta\to0$, $T=m\eta\to\infty$, $r\to\infty$, and
\[
 r^4\log(T+e)/T\to0,\qquad\eta r^3/\sqrt T\to0,
\]
then $S_m/\sqrt{V_m}$ satisfies all four strict and non-strict
relative normal-tail approximations uniformly on $[0,r]$.
Moreover, the finite bound of
Proposition~\ref{prop:boundary_transfer} applies with model-dependent
constants.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:cumulants} proves the square-exponential and
third-cumulant bounds and identifies the actual tilted measure.
Lemma~\ref{lem:clock_variance} proves positivity and continuity
of the deterministic clock centers, and
Proposition~\ref{prop:exact_clock} gives the all-confidence
estimate for the original variance under that measure.
Theorem~\ref{thm:martingale_CMD} applies.
\end{proof}

\begin{theorem}[Corrected trajectory with positive energy]
\label{thm:trajectory}
Under Assumption~\ref{ass:cmd} and the joint conditions
\eqref{eq:main_regime}, define
\begin{equation}
 E_m^+=\bar e_m^+,\qquad
 W_m^+=\frac{\sqrt T\{\bar h_m+
           \eta\overline{\mathcal A_2f_\eta}_m-\theta_\eta\}}
                         {\sqrt{E_m^+}}.
 \label{eq:ideal_statistic}
\end{equation}
The quotient may be assigned any fixed value when $E_m^+=0$.
Then $W_m^+$ has all four strict and non-strict relative
normal-tail approximations uniformly on $[0,r]$.

More precisely, for every fixed $J\ge2$, set
$s=d+(r+1)^2+\log(T+e)$ and $R^2=C_Js$.
Eventually there is an event $\mathcal G_J$ such that
\begin{align}
 \Prob(\mathcal G_J^c)&\le
       C_J(T+e)^{-J}e^{-J(r+1)^2},\label{eq:trajectory_good_probability}\\
 V_m/T&\ge c_*,\qquad E_m^+\ge c_*/2,
                                                     \notag\\
 |T E_m^+-V_m|&\le C_J\eta^2T,\label{eq:trajectory_energy_error}\\
 T\{\bar h_m+\eta\overline{\mathcal A_2f_\eta}_m-\theta_\eta\}
     &=S_m+Q_m,\qquad
 |Q_m|\le C_J(R+\eta^2T) \quad\hbox{on }\mathcal G_J,
 \label{eq:trajectory_decomposition}
\end{align}
where $S_m$ is the full-increment martingale for $F=-f_\eta$,
and $c_*>0$ depends only on the fixed model.
\end{theorem}

\begin{proof}
The total one-step centered noise has the uniform directional
proxy $\eta\delta+\eta^2(M^2+\tau^2)\le N\eta$.
Strong dissipativity implies the radial drift condition of
Lemma~\ref{lem:occupation}, after Young's inequality at the
origin. Corollary~\ref{cor:occupation_good_event} therefore gives
an event with the stated failure probability on which
\[
 \max_{k\le m}|X_k|\le R,\qquad
 H_2+H_3+H_4\le C_JT.
\]
Indeed, \eqref{eq:main_regime} implies $s^2/T\to0$.
Use \eqref{eq:exact_clock} at zero tilt with confidence
$A_Js$. The resulting additional failure probability has the
same scale, and its tolerance $C\sqrt{s/T}$ tends to zero.
Since $\nu_{\eta,0}\ge\nu_*$, this gives $V_m/T\ge c_*$
for a fixed $c_*>0$.

Proposition~\ref{prop:frontier_uniform_proxy}, with $F=f_\eta$,
gives on every state
\begin{align*}
 |c_\eta(x)-e_\eta^+(x)|&\le C\eta^2(1+|x|^2),\\
 |P_\eta f_\eta-f_\eta-\eta(h-\theta_\eta)
                 -\eta^2\mathcal A_2f_\eta|
                          &\le C\eta^3(1+|x|^3).
\end{align*}
Sum the first bound using $H_2\le C_JT$ to prove
\eqref{eq:trajectory_energy_error}, and hence the lower
bound on $E_m^+$ for sufficiently small $\eta$.
To check the sign and scale in the numerator, put
\[
 R_\eta=P_\eta f_\eta-f_\eta-\eta(h-\theta_\eta)
                              -\eta^2\mathcal A_2f_\eta.
\]
The full martingale for $-f_\eta$ gives the exact identity
\[
 T\{\bar h_m+\eta\overline{\mathcal A_2f_\eta}_m-\theta_\eta\}
   =S_m+f_\eta(X_m)-f_\eta(x_0)-\sum_{k<m}R_\eta(X_k).
\]
The endpoint is bounded by $C_JR$, and the last sum by
$C\eta^2H_3\le C_J\eta^2T$. This proves
\eqref{eq:trajectory_decomposition}.

On $\mathcal G_J$, the normalized numerator perturbation is
at most $a=C_J(R/\sqrt T+\eta^2\sqrt T)$ and the relative
variance perturbation at most $\beta_0=C_J\eta^2$.
For the transfer, replace $E_m^+$ by $1$ on its zero set, so that
the denominator is strictly positive everywhere. This replacement
changes any fixed zero-energy convention only on $\mathcal G_J^c$.
Apply Lemma~\ref{lem:transfer} to Corollary~\ref{cor:sgld_martingale}
with radius $r+1$. Its asymptotic conditions hold at this radius
as well. The transfer costs vanish because
\[
 rR/\sqrt T\to0,\qquad r\eta^2\sqrt T\to0,
 \qquad r^2\eta^2\to0.
\]
Mills' bounds and \eqref{eq:trajectory_good_probability} show
that the exceptional probability divided by
$\overline\Phi(r)$ tends to zero. 
\end{proof}

The predictable variance and the remaining weak bias impose the two conditions in
\eqref{eq:binding_regime}. Balancing them gives the observation time in
\eqref{eq:explicit_schedule}. Replacing $V_m/T$ by $E_m^+$ costs a further
$O(r^2\eta^2)$ in the relative tail estimate.

\section{Certified Poisson gradients from a sampling interface}
\label{sec:oracle}

Under Assumption~\ref{ass:model}, a query at \(x\) returns an independent
sample \(O(x)=b(x)+Z(x)\). The algorithm can evaluate \(h\) and the fixed
smooth functions below to prescribed absolute accuracy. It uses the
given coefficient envelopes and dissipativity constants. A certified
evaluation \(|\widetilde h_0-h(0)|\le1\) supplies the upper bound
\(|\widetilde h_0|+1\) wherever a budget involves \(|h(0)|\).

We condition on the finite array of input states and on earlier data.
Each certificate uses fresh auxiliary samples. Sample counts are in the
arithmetic model of Section~\ref{sec:model}, with exact oracle draws and
arithmetic on the observations. The magnitude of a raw draw can be
unbounded. Before deterministic residual tests, we project coefficient
estimates onto known bounded sets. The accuracy guarantees require
effective upper enclosures for upper bounds and strictly positive
effective lower enclosures for positive lower bounds.

\subsection{Local coefficient certificates with fourth moments}

For every \(D\ge1\), assume known finite numbers \(V_D,W_D\) such that
\begin{equation}
 \begin{split}
 \sup_{x\in B_D}\max_i\Var(O_i(x))&\le V_D,\\
 \sup_{x\in B_D}\max_{i,j}\E\{U_i(x)^2U_j(x)^2\}&\le W_D,
 \qquad U(x)=\frac{O^{(1)}(x)-O^{(2)}(x)}{\sqrt2}.
 \end{split}
 \label{eq:oracle_VW_envelopes}
\end{equation}
The two calls defining \(U\) are independent. For assertions of
polynomial oracle complexity, we additionally require known constants
\(C_V,C_W,a_V,a_W\) with
\(V_D\le C_V(1+D)^{a_V}\) and
\(W_D\le C_W(1+D)^{a_W}\). Finite effective envelopes without this
growth restriction suffice for the termination and confidence results.

\begin{theorem}[Local drift and covariance certificate]
\label{thm:oracle_local_coefficients}
Fix \(D\ge1\), tolerances \(e_b,e_\Sigma>0\), and \(0<p<1\). Put
\[
 b_D=B_0+B_1D,\quad S_D=S_0+S_1D,\quad
 L_{\Sigma,D}=2S_DS_1,
 \quad
 a\le\min\left\{1,\frac{e_b}{2(1+B_1)},
                       \frac{e_\Sigma}{2(1+L_{\Sigma,D})}\right\}.
\]
Choose an \(a\)-net \((x_i)_{i\le N}\) of \(B_D\), with
\(N\le\{1+\lceil2D\sqrt d/a\rceil\}^d\). Let \(B\) be the smallest
positive odd integer for which
\(2^{-B}\le p/[N(d+d^2)]\), and set
\begin{equation}
 n_b=\left\lceil\max\{1,64dV_D/e_b^2\}\right\rceil,
 \qquad
 n_\Sigma=\left\lceil\max\{1,64d^2W_D/e_\Sigma^2\}\right\rceil.
 \label{eq:oracle_mom_groups}
\end{equation}
At each node, take the coordinatewise medians of \(B\) independent
group means, using \(n_b\) observations per drift group and
\(n_\Sigma\) independent pairs per covariance group. The covariance
observations are \(UU^\top\). Clip the drift coordinates to
\([-b_D,b_D]\) and the covariance entries to \([-S_D^2,S_D^2]\).
Project the resulting drift estimate onto the Euclidean ball of radius
\(b_D\), and project the symmetrized covariance estimate onto
\[
 \mathcal C_D=\{M=M^\top:M\succeq0,\ \|M\|_{\rm HS}\le S_D^2\}.
\]
Their nearest-node extensions, denoted by \(\widehat b,\widehat\Sigma\),
satisfy, with probability at least \(1-p\),
\begin{equation}
 \sup_{B_D}|\widehat b-b|\le e_b,\qquad
 \sup_{B_D}\|\widehat\Sigma-\Sigma\|_{\rm HS}\le e_\Sigma.
 \label{eq:oracle_local_coefficients}
\end{equation}
On every transcript, \(|\widehat b|\le b_D\),
\(\widehat\Sigma\succeq0\), and
\(\|\widehat\Sigma\|_{\rm HS}\le S_D^2\).
The number of oracle calls is at most \(NB(n_b+2n_\Sigma)\).
\end{theorem}
\begin{proof}
A rectangular grid of spacing at most \(a/\sqrt d\) in
\([-D,D]^d\), projected onto \(B_D\), gives the stated net.
For a coordinate of a drift group mean, Chebyshev's inequality at
tolerance \(e_b/(2\sqrt d)\) gives failure probability at most
\(4dV_D/(n_be_b^2)\le1/16\).
Independence of the paired observations cancels the unknown mean
exactly: \(\E U_iU_j=\Sigma_{ij}\). Moreover,
\(\Var(U_iU_j)\le W_D\). A covariance group mean therefore fails
at tolerance \(e_\Sigma/(2d)\) with probability at most \(1/16\).
If a median fails, at least \(B/2\) of its independent groups fail;
a union bound over subsets bounds this probability by
\(2^B(1/16)^{B/2}=2^{-B}\). Union over all nodes and scalar
coordinates gives simultaneous node errors at most \(e_b/2\) and
\(e_\Sigma/2\) in the displayed vector and matrix norms.

The true coefficients belong to their projection sets, since
\(\|\Sigma(x)\|_{\rm HS}\le\|\sigma_0(x)\|_{\rm HS}^2\le S_D^2\).
Coordinate clipping, symmetrization and orthogonal projection each
preserve the node error bounds. Indeed, each operation projects onto
a closed convex set containing the corresponding true coefficient. On \(B_D\), the Lipschitz constants of \(b\) and \(\Sigma\)
are at most \(B_1\) and \(2S_DS_1\), respectively. Nearest-node
extension adds at most the remaining halves of the tolerances.
The all-transcript caps and the sample count follow from the construction.
For completeness, the projection of a symmetric matrix \(M\) onto
\(\mathcal C_D\) is
\(M_+\min\{1,S_D^2/\|M_+\|_{\rm HS}\}\), with value zero when
\(M_+=0\), where \(M_+\) denotes the positive part.
Clipping bounds the inputs to this projection on every transcript.
On this bounded set one can approximate the matrix positive part
uniformly by polynomial approximation to \(s\mapsto\max(s,0)\)
on the known spectral interval. The subsequent radial projection
is nonexpansive. Whenever rounded projections are used in a residual
test, their prescribed errors are included in \(e_{\rm num}\)
in \eqref{eq:oracle_local_residual}.
\end{proof}

Two moment assumptions give explicit bounds in
\eqref{eq:oracle_VW_envelopes}. A centered coordinate fourth-moment envelope
\(\sup_{B_D,i}\E|O_i-b_i|^4\le F_D\) permits
\(V_D=F_D^{1/2}\), \(W_D=2F_D\): independence and centering give
\(\E U_i^4=\tfrac12\E Z_i^4+\tfrac32(\E Z_i^2)^2\le2F_D\),
and Cauchy--Schwarz gives the mixed bound. A directional sub-Gaussian
proxy \(k_D^2\) permits \(V_D=k_D^2\), \(W_D=16k_D^4\), by integrating
the tail bound for the equally sub-Gaussian difference \(U\).
In Assumption~\ref{ass:cmd}, one can take \(k_D^2=M^2+\tau^2\),
independent of \(D\), and
\(S_0=\sqrt{M^2+d\tau^2}\), \(S_j=0\) for \(j\ge1\).
The sampling interface need not expose the bounded and Gaussian
components separately, or a covariance square root.

\subsection{A global certificate from a local residual}

The local numerical certificate needs a quantitative control on the
modified diffusion outside the region where coefficients are sampled.
The following moment is a property of that Brownian diffusion. It does
not impose a sixth-moment assumption on the sampling innovation.

\begin{lemma}[An explicit uniform diffusion sixth moment]
\label{lem:oracle_sixth_moment}
Set
\[
 k_* =K_1/2,\qquad A_*=K_2+B_0^2/(2K_1),\qquad
 s^2=2(S_0^2+S_1^2).
\]
Decrease the fixed upper step bound \(\eta_0\), if necessary, so that
\(\eta_0s^2\le k_*/5\). Define
\[
 \begin{gathered}
 D_0=2k_*+2A_*+\delta d,\qquad D_3=3(D_0+4\delta),\qquad
 \lambda_6=3k_*/2,\\
 C_6=4D_3^3/(9k_*^2),\qquad
 M_6(R)=(1+R^2)^3+C_6/\lambda_6.
 \end{gathered}
\]
For the diffusion with generator \(L_\eta\),
\begin{equation}
 \sup_{0<\eta\le\eta_0}\sup_{t\ge0}\sup_{|x|\le R}
       \E_x(1+|X_t|^2)^3\le M_6(R).
 \label{eq:oracle_sixth_moment}
\end{equation}
The step restriction involving \(s\) is vacuous when \(s=0\).
\end{lemma}
\begin{proof}
Weak dissipativity with \(y=0\), followed by Young's inequality,
gives \(x\cdot b(x)\le-k_*|x|^2+A_*\), while
\(\|\sigma_0(x)\|_{\rm HS}^2\le s^2(1+|x|^2)\).
Write \(q=1+|x|^2\) and \(A_\eta=\delta I+\eta\Sigma\). Then
\[
 L_\eta q^p=pq^{p-1}(2x\cdot b+\operatorname{tr}A_\eta)
          +2p(p-1)q^{p-2}x^\top A_\eta x.
\]
The trace is at most \(\delta d+\eta s^2q\), and
\(x^\top A_\eta x\le\delta q+\eta s^2q^2\). At \(p=3\),
\[
 L_\eta q^3\le(-6k_*+15\eta s^2)q^3+D_3q^2
             \le-3k_*q^3+D_3q^2
             \le-\lambda_6q^3+C_6.
\]
Indeed, for \(q\ge 2D_3/(3k_*)\) the quadratic term is at most
\((3k_*/2)q^3\), and below this threshold it is at most \(C_6\).
Stopped It\^o's formula and localization, justified by the global
Lipschitz coefficients and their linear growth, followed by Gronwall's
inequality give \(\E_xq(X_t)^3\le q(x)^3+C_6/\lambda_6\).
\end{proof}

For a candidate \(F\in C^3(\R^d)\), suppose known global bounds
\begin{equation}
 \|\nabla F\|_\infty\le\Gamma_1,\qquad
 \|D^2F\|_{{\rm HS},\infty}\le\Gamma_2,\qquad
 \sup_{x,|v|=1}\|D^3F(x)[v]\|_{\rm HS}\le\Gamma_3.
 \label{eq:oracle_candidate_caps}
\end{equation}
For a scalar \(c\), write \(R_F=L_\eta F-h-c\). Known envelopes for
its growth and local Lipschitz constant are
\begin{align}
 M_F={}&(B_0+B_1)\Gamma_1
       +\tfrac12(\delta\sqrt d+\eta_0s^2)\Gamma_2
       +|h(0)|+H_1+|c|,\nonumber\\
 \Lambda_{F,D}={}&B_1\Gamma_1+(B_0+B_1D)\Gamma_2
       +\tfrac{\delta\sqrt d}{2}\Gamma_3
       +\eta(S_0+S_1D)S_1\Gamma_2
       +\tfrac\eta2(S_0+S_1D)^2\Gamma_3+H_1.
 \label{eq:oracle_residual_constants}
\end{align}
In particular, \(|R_F(x)|\le M_F(1+|x|^2)\) and
\(\Lip(R_F|_{B_D})\le\Lambda_{F,D}\).

\begin{theorem}[Residual-to-gradient certificate]
\label{thm:oracle_residual_bridge}
Let \(D\ge R\ge1\), \(S>0\), and suppose
\(\sup_{B_D}|R_F|\le e\). Define
\[
 a_2=2B_1+\eta_0S_1^2,\qquad
 K_S=2\delta^{-1/2}\sqrt S\exp(a_2S/2).
\]
With the explicit contraction constants \(C_c,\rho\) of
Lemma~\ref{lem:contraction},
\begin{equation}
 \sup_{B_R}|\nabla F-\nabla f_\eta|
 \le C_ce^{-\rho S}(\Gamma_1+H_1/\rho)
       +K_S\left\{e+
             \frac{M_F\sqrt{M_6(R)}}{\sqrt{1+D^2}}\right\}.
 \label{eq:oracle_gradient_posterior}
\end{equation}
On the coefficient-success event of
Theorem~\ref{thm:oracle_local_coefficients}, a valid residual bound is
\begin{equation}
 \begin{split}
 e={}&\max_i\left|\widehat b(x_i)\cdot\nabla F(x_i)
       +\tfrac12(\delta I+\eta\widehat\Sigma(x_i)):D^2F(x_i)
       -h(x_i)-c\right|\\
    &+\Gamma_1e_b+\tfrac\eta2\Gamma_2e_\Sigma
       +\Lambda_{F,D}a+e_{\rm num},
 \end{split}
 \label{eq:oracle_local_residual}
\end{equation}
where the displayed maximum is computed with total certified
deterministic error at most \(e_{\rm num}\).
\end{theorem}
\begin{proof}
Write \(P_t=\mathcal P_t^\eta\) within this proof.
Realize the modified diffusion as
\(dX_t=b(X_t)dt+\sqrt\delta\,dB_t+\sqrt\eta\,\sigma_0(X_t)dW_t\).
For a unit vector \(v\), its first variation \(J_tv\) satisfies
\(\E|J_tv|^2\le e^{a_2t}\). The additive Brownian part gives the
gradient representation
\begin{equation}
 DP_tR_F(x)[v]=\E_x\{R_F(X_t)\mathcal W_t\},\qquad
 \mathcal W_t=\frac1{t\sqrt\delta}\int_0^t\langle J_uv,dB_u\rangle,
 \quad \E\mathcal W_t^2\le\frac{e^{a_2t}}{\delta t}.
 \label{eq:oracle_BEL}
\end{equation}
Here is the control argument for the identity. Add to the Brownian
path an adapted infinitesimal control
\(J_uv/(t\sqrt\delta)\,du\). The induced first variation of the
solution at time \(u\le t\) is \((u/t)J_uv\), as follows directly by
substitution in its linear variation equation. At time \(t\) this
equals the variation caused by the initial direction \(v\).
Brownian integration by parts gives the stochastic integral in
\eqref{eq:oracle_BEL}; It\^o isometry gives its stated bound.
The calculation first applies to bounded controls and compactly
supported smooth test functions. Localization of the control, followed
by approximation of \(R_F\), is justified by Cauchy--Schwarz and the
first-variation bound. More explicitly, for a cutoff \(\chi_N=1\) on
\(B_N\), with values in \([0,1]\),
\[
 \sup_{|x|\le R}\E_x|R_F(X_t)(1-\chi_N(X_t))|^2
       \le \frac{M_F^2M_6(R)}{1+N^2}.
\]
Thus the truncated semigroup values and their BEL derivatives converge
locally uniformly, identifying the limit derivative in
\eqref{eq:oracle_BEL} without a growth assumption on \(DR_F\).

Outside \(B_D\),
\(|R_F(y)|^2\le M_F^2(1+|y|^2)^3/(1+D^2)\). Consequently, for
\(|x|\le R\),
\[
 \{\E_x|R_F(X_t)|^2\}^{1/2}
 \le e+M_F\sqrt{M_6(R)}/\sqrt{1+D^2}.
\]
Integrating \eqref{eq:oracle_BEL} from \(0\) to \(S\), and using
\(\int_0^S t^{-1/2}e^{a_2t/2}dt\le2\sqrt S e^{a_2S/2}\), gives
the second term of \eqref{eq:oracle_gradient_posterior}.
The semigroup identities for \(F\) and the centered Poisson solution
give, with constants disappearing after differentiation,
\[
 \nabla F-\nabla f_\eta
   =\nabla P_SF-\int_0^S\nabla P_tR_F\,dt
                          +\int_S^\infty\nabla P_th\,dt.
\]
Lemma~\ref{lem:contraction} bounds the two remaining terms by
\(C_ce^{-\rho S}(\Gamma_1+H_1/\rho)\). This proves the posterior bound.
Finally, coefficient errors contribute
\(\Gamma_1e_b+\eta\Gamma_2e_\Sigma/2\), interpolation contributes
\(\Lambda_{F,D}a\), and the certified arithmetic enclosure contributes
\(e_{\rm num}\), proving \eqref{eq:oracle_local_residual}.
\end{proof}

For a target \(\epsilon\), sufficient choices for the three terms of
\eqref{eq:oracle_gradient_posterior} are
\begin{equation}
 \begin{split}
 S&=\max\left\{1,\rho^{-1}\log_+
                  \frac{3C_c(\Gamma_1+H_1/\rho)}\epsilon\right\},\\
 D&\ge\max\left\{R,1,
           \frac{3K_SM_F\sqrt{M_6(R)}}\epsilon\right\},
 \qquad e\le\frac\epsilon{3K_S}.
 \end{split}
 \label{eq:oracle_posterior_budgets}
\end{equation}
These choices use the candidate, its scalar center and its derivative
bounds. The scalar center will range over a finite grid containing an
approximation to \(-\theta_\eta\).

\subsection{An effective finite family and a terminating constructor}

\begin{lemma}[Finite smooth approximation with a sound derivative test]
\label{lem:oracle_finite_family}
Let a function \(F^*\), supported in \(B_{3D}\), have known bounds
\(\|F^*\|_\infty\le M_0\) and
\(\|D^jF^*\|_\infty\le K_j'\), \(1\le j\le4\).
For every \(0<t\le1/4\), one can construct a finite family of known
smooth compactly supported functions containing an \(F\) whose every
coordinate derivative of orders zero through three differs from that
of \(F^*\) by at most \(t\), uniformly on \(\R^d\). There is a finite
sound test for the coordinate bounds
\(\|\partial_{i_1}\cdots\partial_{i_j}F\|_\infty\le K_j'+1\),
\(1\le j\le3\), which always accepts this approximant.
\end{lemma}
\begin{proof}
Fix a computable nonnegative smooth mollifier \(\phi\), supported in
the unit ball and of integral one. Let \(M_j^\phi\) be known bounds
on the \(L^1\) norms of its coordinate derivatives of order \(j\le4\),
and put \(M^\phi=\max_{0\le j\le3}(1,M_j^\phi)\). Choose positive
dyadic scales
\[
 \tau\le\min\{1,t/[2(1+\max_jK_j')]\},\quad
 h_0\le\frac{t\tau^3}{4M^\phi(1+K_1')\sqrt d},\quad
 \nu\le\frac{t\tau^3}{4M^\phi}.
\]
Partition a cube containing \(B_{3D+1}\) into finitely many cells of
side at most \(h_0\). Enumerate all arrays of cell values in
\(\nu\mathbb Z\cap[-M_0-1,M_0+1]\), extend each array by zero
outside the cube, and include its convolution with \(\phi_\tau\) in
the family. Its cardinality is bounded by the number of permitted
values raised to the cell count.

Choosing the nearest lattice value to \(F^*\) at each cell center
gives a step function whose global uniform error is at most
\(K_1'\sqrt d\,h_0/2+\nu/2\le t\tau^3/(4M^\phi)\).
The zero extension causes no boundary error because \(F^*\) vanishes
outside \(B_{3D}\). Differentiating the convolution gives error at most
\(t/4\) through coordinate order three. The separate mollification
error is at most \(\tau K_{j+1}'\le t/2\) at order \(j\le3\).

For every array, each coordinate derivative of order \(j\le4\) of
its convolution has the known bound
\((M_0+1)M_j^\phi\tau^{-j}\), and has support in a known finite cube.
Evaluate derivatives of orders one through three on a finite net,
with certified evaluation error at most \(1/8\) and between-node
variation at most \(1/8\). For the latter, use \(\sqrt d\) times the
bound for the next coordinate derivative as a Lipschitz constant.
Accept only when the resulting upper enclosures are at most \(K_j'+1\).
This test is sound and accepts the constructed approximant, whose
actual bounds are at most \(K_j'+t\le K_j'+1/4\). The finitely many cell
integrals and their derivatives are computable by finite quadrature
using the fixed mollifier's known derivative moduli. All comparisons use fixed-precision rational enclosures. We accept
only when an upper endpoint is below the threshold, using a rational
upper enclosure for each \(K_j'\) from the outset. The strict margin
for the approximant guarantees acceptance without a precision search.
\end{proof}

\begin{theorem}[Finite construction with unknown coefficients]
\label{thm:oracle_finite_constructor}
Assume \eqref{eq:oracle_VW_envelopes}, the known analytic hypotheses
of Assumption~\ref{ass:model}, and the reduced upper step bound of
Lemma~\ref{lem:oracle_sixth_moment}. For each \(0<\eta\le\eta_0\),
finite array \((x_k)_{k<m}\), \(0<\epsilon<1\), and \(0<p<1\), a
finite algorithm returns vectors \(v_k\) and a success flag such that
\begin{equation}
 \Prob_{\rm aux}\left\{
     \max_{k<m}|v_k-\nabla f_\eta(x_k)|>\epsilon
                \ \hbox{or an unsuccessful flag}\mid(x_k)_{k<m}
                         \right\}\le p.
 \label{eq:oracle_finite_gradient}
\end{equation}
Every loop has a finite prescribed bound on every transcript. With
the polynomial moment envelopes following
\eqref{eq:oracle_VW_envelopes}, the oracle-call count is polynomial in
\(1+\max_k|x_k|\), \(\epsilon^{-1}\), and \(\log(1/p)\), for fixed
dimension and priors, uniformly in \(0<\eta\le\eta_0\).
The deterministic enumeration is finite and can be extremely large;
no polynomial running-time assertion is made for it.
\end{theorem}
\begin{proof}
Set \(R=\max(1,\max_k|x_k|)\) and reserve half the target tolerance
for evaluating the final gradient vectors: write \(\xi=\epsilon/2\).
Lemma~\ref{lem:poisson_regular} supplies known operator bounds \(G_j\)
for \(D^jf_\eta\). Lemma~\ref{lem:cutoff} supplies constants \(K_j'\),
independent of \(D\ge1\), for
\(F^*=\chi_Df_\eta\), \(1\le j\le4\). Anchoring \(f_\eta(0)=0\)
gives \(\|F^*\|_\infty\le M_0=3DG_1\). The known invariant
second-moment bound gives
\[
 |\theta_\eta|\le\Theta:=|h(0)|+H_1\sqrt{M_*}.
\]
These are prior upper bounds, not evaluations of unknown solution
values or of the invariant mean.

For every candidate passing the derivative test, use the common caps
\[
 \Gamma_1=\sqrt d(K_1'+1),\qquad
 \Gamma_2=d(K_2'+1),\qquad
 \Gamma_3=d^{3/2}(K_3'+1),\qquad |c|\le\Theta+1.
\]
For the third cap, each of the \(d^2\) entries of \(D^3F[v]\) is
at most \(\sqrt d(K_3'+1)\) for a unit vector \(v\), by
Cauchy--Schwarz. This gives the stated Hilbert--Schmidt bound.
In \eqref{eq:oracle_residual_constants}, replace \(|c|\) by \(\Theta+1\)
to obtain a common constant \(M\). Choose \(S,D\) by
\eqref{eq:oracle_posterior_budgets} with target \(\xi\), and put
\(e_*=\xi/(3K_S)\). These choices precede the candidate family;
the \(\Gamma_j\) and \(M\) do not depend on \(D\). Choose
\[
 e_b=\frac{e_*}{16(1+\Gamma_1)},\qquad
 e_\Sigma=\frac{e_*}{8\eta(1+\Gamma_2)},\qquad
 a\le\frac{e_*}{8(1+\Lambda_{F,D})},
\]
and impose also the mesh constraints of
Theorem~\ref{thm:oracle_local_coefficients}. The common \(\Lambda_{F,D}\)
uses the displayed caps. Run that theorem once with budget \(p\).
Then \(\Gamma_1e_b+\eta\Gamma_2e_\Sigma/2\le e_*/8\) and
\(\Lambda_{F,D}a\le e_*/8\). Its single success event controls the
coefficients uniformly and validates every subsequently selected
candidate; it requires no union bound over the candidate family.

Put
\[
 C_D=\sqrt d(B_0+B_1D)
      +\frac d2\{\delta\sqrt d+\eta_0(S_0+S_1D)^2\}.
\]
Construct the family of Lemma~\ref{lem:oracle_finite_family} with
\(t\le\min\{1/4,e_*/[16(1+C_D)]\}\), and a finite scalar net in
\([-\Theta-1,\Theta+1]\) of mesh at most \(e_*/8\).
For each candidate passing the derivative test and each scalar center,
evaluate \eqref{eq:oracle_local_residual}, assigning total numerical
error \(e_*/16\). Accept a pair if its certified residual bound is
at most \(e_*\). Return its gradients evaluated within \(\epsilon/2\)
at the input states, together with the success flag. If the finite list
is exhausted, return zero vectors and an unsuccessful flag.

On the coefficient-success event, the family contains a candidate
approximating \(\chi_Df_\eta\) through order three within \(t\) and
passing the derivative test. Since \(\chi_D=1\) on \(B_D\),
\(\sup_{B_D}|L_\eta F-h+\theta_\eta|\le C_Dt\le e_*/16\).
A center within \(e_*/16\) of \(-\theta_\eta\) gives true residual
at most \(e_*/8\). The estimated node residual differs by at most
\(e_*/8\); adding the coefficient, spatial, and numerical allowances
gives a certificate bounded by
\(e_*/8+e_*/8+e_*/8+e_*/8+2e_*/16<e_*\),
where the last term allows both numerical overestimation and its
explicit enclosure allowance.
Hence a pair is accepted. Every accepted pair has gradient error
at most \(\xi\) throughout \(B_R\) by
Theorem~\ref{thm:oracle_residual_bridge}; the final evaluation allowance
proves \eqref{eq:oracle_finite_gradient}.

All deterministic lists and quadrature accuracies are prescribed.
Before the derivative test, family-wide convolution derivative bounds
control its evaluations; after that test the common caps apply. The
coefficient estimates are norm-capped on every transcript. Thus even
an incorrect sampling event cannot cause an unbounded precision search
or a nonterminating validation loop. Certified finite-precision
implementations may use the strict slack above, enlarging caps by a
known rounding allowance and reducing the corresponding error budgets.

Finally, \(S=O(1+\log\epsilon^{-1})\), \(K_S\) is bounded by a fixed
power of \(\epsilon^{-1}\), and one can choose
\(D\le\operatorname{poly}(1+R,\epsilon^{-1})\).
The common \(\Lambda_{F,D}\) grows at most quadratically in \(D\).
Choose the least integer radius above the required lower bound and a
dyadic mesh width within a factor two of the largest permitted width.
The tolerance and mesh reciprocals then have polynomial upper bounds.
In particular, \(e_\Sigma^{-1}=8\eta(1+\Gamma_2)/e_*\) is bounded
uniformly for \(0<\eta\le\eta_0\). Substitution into
\(NB(n_b+2n_\Sigma)\) proves the stated call bound. Its constants
are not uniform in dimension or as \(\delta\) tends to zero.
\end{proof}

\section{Computable bias correction and positive energy}
\label{sec:oracle_energy}
\label{sec:oracle_positive_energy}

To compute the first weak-bias correction and the positive energy, we
estimate higher derivatives of the Poisson solution by finite differences
of its certified gradient values. This uses the analytic hypotheses and
fourth-moment bounds of Section~\ref{sec:oracle}. The residual certificate
controls the gradient uniformly on each stencil.

\subsection{The first correction from gradient values}

Let \(G_j\) be the known operator-norm envelopes for \(D^jf_\eta\)
from Lemma~\ref{lem:poisson_regular}. For a finite input array in
\(B_R\), \(R\ge1\), put
\[
 b_R=B_0+B_1R,\qquad
 C_A=\frac d2(b_R+1)^2
        +\frac\delta2d^{3/2}(b_R+1)+\frac{\delta^2}{8}d^2,
 \qquad
 D_A=G_2(b_R+1)+\frac{\delta d}{2}G_3.
\]
We compute the correction
\begin{equation}
 a_\eta(x)=\mathcal A_2f_\eta(x)
       =\frac12D^2f_\eta(x)[b(x),b(x)]
          +\frac\delta2b(x)\cdot\nabla\Delta f_\eta(x)
          +\frac{\delta^2}{8}\Delta^2f_\eta(x).
 \label{eq:oracle_A2}
\end{equation}

\begin{corollary}[Finite oracle construction of the first correction]
\label{cor:oracle_first_correction}
For every \(0<e_a<1\) and \(0<p_a<1\), a finite algorithm returns
numbers \(\widehat a_k\) and a success flag with
\begin{equation}
 \Prob_{\rm aux}\left\{
       \max_{k<m}|\widehat a_k-a_\eta(x_k)|>e_a
        \ \hbox{or an unsuccessful flag}\mid(x_k)_{k<m}\right\}
       \le p_a.
 \label{eq:oracle_first_correction}
\end{equation}
Under the polynomial moment envelopes, its oracle-call count is
polynomial in the input radius, in \(e_a^{-1}\), and in
\(\log(1/p_a)\), for fixed dimension and priors and uniformly over
the fixed small-step interval.
\end{corollary}
\begin{proof}
Choose
\[
 \vartheta=\frac{e_a}{2(1+C_A)},\qquad
 u=\min\left\{1,
       \frac{\vartheta}{12(1+\max(G_3,G_4,G_5))}\right\},
 \qquad e_g=\frac{\vartheta u^3}{32}.
\]
For \(g=\nabla f_\eta\), form the forward difference
\[
 \mathcal D_{\mathbf i,u}g_j(x)
   =u^{-q}\!\sum_{\varepsilon\in\{0,1\}^q}
       (-1)^{q-|\varepsilon|}
       g_j\left(x+u\sum_{\ell=1}^q\varepsilon_\ell e_{i_\ell}\right),
       \qquad q=1,2,3.
\]
Use component \(g_i\) and direction lists \((j)\), \((j,j)\), and
\((i,j,j)\) to estimate respectively
\(D^2f_\eta[e_i,e_j]\), \(D^3f_\eta[e_i,e_j,e_j]\), and
\(D^4f_\eta[e_i,e_i,e_j,e_j]\).
There are at most \(14md^2\) gradient-value occurrences, all in
\(B_{R+3}\). Apply Theorem~\ref{thm:oracle_finite_constructor} once
to their joint array, with Euclidean accuracy \(e_g\) and budget
\(p_a/2\). Its simultaneous guarantee avoids a separate failure
allocation for each stencil.

Independently obtain simultaneous drift estimates at the input states
with error
\(e_b\le\min\{1,e_a/[4(1+D_A)]\}\) and failure budget \(p_a/2\),
using the mean part of Theorem~\ref{thm:oracle_local_coefficients}.
Use its norm-capped estimates. On an unsuccessful construction flag,
return zero correction values and an unsuccessful flag. Otherwise substitute the
drift estimates and the derivative stencils into \eqref{eq:oracle_A2}.

The integral formula for an order-\(q\) forward difference gives
coordinate derivative bias at most \(quG_{q+2}\). The gradient
evaluation errors contribute at most \(2^qe_g/u^q\). By construction,
each of these terms is at most \(\vartheta/4\); hence each required
coordinate derivative has error at most \(\vartheta/2\).
For drift vectors of norm at most \(b_R+1\), the sum of the absolute
coordinate coefficients in \eqref{eq:oracle_A2} is at most \(C_A\).
The derivative errors therefore contribute at most
\(C_A\vartheta/2\le e_a/4\). Using the exact derivatives but changing
the drift contributes at most
\[
 \frac{G_2}{2}e_b(2b_R+e_b)
                     +\frac{\delta dG_3}{2}e_b
 \le D_Ae_b\le e_a/4.
\]
Allocate another \(e_a/4\) to the finitely many deterministic stencil
and scalar operations. The strict total error bound is below \(e_a\).
A union bound proves \eqref{eq:oracle_first_correction}.
The inverse accuracies are polynomial in \(1+R,e_a^{-1}\), giving
the sample-count claim by the two constructors used above.
\end{proof}

\subsection{Stability of the positive energy}

Write
\[
 g=\nabla f_\eta,\qquad H=D^2f_\eta,\qquad
 t=\nabla\Delta f_\eta,\qquad
 v=g+\eta(Hb+\delta t/2).
\]
The completed energy used in the statistic is
\begin{equation}
 e_\eta^+(x)=\delta|v(x)|^2
      +\eta g(x)^\top\Sigma(x)g(x)
      +\frac{\eta\delta^2}{2}\|H(x)\|_{\rm HS}^2.
 \label{eq:oracle_positive_energy}
\end{equation}
For \(x\in B_R\), define the known caps
\[
 \begin{gathered}
 G=G_1,\qquad H_*=\sqrt d\,G_2,\qquad t_*=dG_3,\\
 b_R=B_0+B_1R,\qquad S_R=S_0+S_1R,\qquad
 V_R=G+\eta(H_*b_R+\delta t_*/2).
 \end{gathered}
\]
They bound \(|g|,\|H\|_{\rm HS},|t|,|b|,
\|\sigma_0\|_{\rm HS}\), and \(|v|\), respectively.

\begin{lemma}[Scalar positive-energy stability]
\label{lem:oracle_positive_stability}
Project estimates \(\widehat g,\widehat H,\widehat t,\widehat b\)
onto the displayed norm balls, making \(\widehat H\) symmetric, and
project \(\widehat\Sigma\) onto the positive-semidefinite Frobenius
ball of radius \(S_R^2\). If the resulting errors in the corresponding
norms are at most \(e_g,e_H,e_t,e_b,e_\Sigma\), then substitution in
\eqref{eq:oracle_positive_energy} gives \(\widetilde e_\eta^+\ge0\) and
\begin{equation}
 \begin{split}
 |\widetilde e_\eta^+-e_\eta^+|
 \le{}&2\delta V_R\{e_g+\eta(H_*e_b+b_Re_H+\delta e_t/2)\}\\
       &+\eta\{2S_R^2G e_g+G^2e_\Sigma\}
          +\eta\delta^2H_*e_H.
 \end{split}
 \label{eq:oracle_positive_stability}
\end{equation}
The projections do not increase the errors. In particular, if every
error is at most \(\omega\), the right side is bounded by
\(C_{\rm en}(R)\omega\), where
\begin{equation}
 C_{\rm en}(R)=2\delta V_R\{1+\eta(H_*+b_R+\delta/2)\}
                  +\eta(2S_R^2G+G^2)+\eta\delta^2H_*.
 \label{eq:oracle_energy_constant}
\end{equation}
\end{lemma}
\begin{proof}
The bounds \(\|H\|_{\rm HS}\le\sqrt d\|H\|_{\rm op}\) and
\(t=\sum_jD^3f_\eta[\,\cdot\,,e_j,e_j]\) place the true objects
inside the stated convex sets. Projection is therefore nonexpansive
relative to them. The caps imply \(|v|,|\widehat v|\le V_R\), and
\[
 |\widehat v-v|
  \le e_g+\eta(H_*e_b+b_Re_H+\delta e_t/2),
\]
by writing
\(\widehat H\widehat b-Hb
   =\widehat H(\widehat b-b)+(\widehat H-H)b\).
The first term of the energy changes by at most
\(2\delta V_R|\widehat v-v|\). For the covariance term, insert and
subtract \(g^\top\widehat\Sigma g\); its absolute error before the
factor \(\eta\) is at most \(2S_R^2G e_g+G^2e_\Sigma\).
The squared Hessian norm changes by at most \(2H_*e_H\).
These three estimates prove \eqref{eq:oracle_positive_stability}, and
the positive-semidefinite covariance estimate proves nonnegativity.
\end{proof}

\subsection{Absolute computation and a relative certificate}

\begin{theorem}[Finite oracle computation of positive energy]
\label{thm:oracle_positive_constructor}
For a finite array \((x_k)_{k<m}\), put
\(R=\max(1,\max_k|x_k|)\). Given \(0<\gamma<1\) and \(0<p_E<1\),
a finite algorithm using only oracle samples, evaluations of \(h\),
and the known priors returns \(\widehat E_m\ge0\) and a success flag.
Writing \(E_m^+=m^{-1}\sum_{k<m}e_\eta^+(x_k)\), it satisfies
\begin{equation}
 \Prob_{\rm aux}\left\{
       |\widehat E_m-E_m^+|>\gamma
          \ \hbox{or an unsuccessful flag}\mid(x_k)_{k<m}\right\}
             \le p_E.
 \label{eq:oracle_positive_absolute}
\end{equation}
Every search and sampling loop is finite on every transcript. Under
the polynomial fourth-moment envelopes, its oracle-call count is
polynomial in \(1+R,\gamma^{-1},\log(1/p_E)\), for fixed dimension
and priors, uniformly over \(0<\eta\le\eta_0\).
\end{theorem}
\begin{proof}
Choose
\begin{equation}
 \omega=\frac{\gamma}{2(1+C_{\rm en}(R))},\qquad
 u=\min\left\{1,\frac{\omega}{8d(1+\max(G_3,G_4))}\right\},
 \qquad e_0=\frac{\omega u^2}{16d}.
 \label{eq:oracle_positive_budgets}
\end{equation}
Apply Theorem~\ref{thm:oracle_finite_constructor} once to the joint
array
\[
 x_k,\quad x_k+ue_j,\quad x_k+2ue_j,
                   \qquad k<m,\ 1\le j\le d,
\]
with Euclidean gradient error \(e_0\) and failure budget \(p_E/2\).
There are at most \((1+2d)m\) gradient vectors, all in \(B_{R+2}\).
If this construction flags failure, return zero and an unsuccessful
flag. Otherwise form raw estimates
\[
 \widetilde H(x)e_j
       =\frac{\widehat g(x+ue_j)-\widehat g(x)}u,
 \qquad
 \widetilde t(x)=\sum_{j=1}^d
       \frac{\widehat g(x+2ue_j)-2\widehat g(x+ue_j)
                                      +\widehat g(x)}{u^2}.
\]
On the simultaneous gradient-success event, the vector integral
formulas for first and second forward differences yield
\begin{align*}
 \|\widetilde H-H\|_{\rm HS}
    &\le\sqrt d\,(uG_3+2e_0/u)\le\omega/4,\\
 |\widetilde t-t|
    &\le d(2uG_4+4e_0/u^2)\le\omega/2.
\end{align*}
The original gradient error is at most \(e_0\le\omega\).
Symmetrize \(\widetilde H\) and apply the three derivative norm caps.
The remaining slack accommodates certified stencil and projection
evaluation errors, leaving each final derivative error at most
\(\omega\). Independently use
Theorem~\ref{thm:oracle_local_coefficients} on \(B_R\) with
\(e_b=e_\Sigma=\omega\) and budget \(p_E/2\); its estimates already
have the required caps.

On the intersection of the two success events, all five errors are at
most \(\omega\). Lemma~\ref{lem:oracle_positive_stability} bounds
each scalar energy error by \(C_{\rm en}(R)\omega\le\gamma/2\).
Compute their mean, reserving \(\gamma/2\) for the remaining
deterministic scalar evaluations and averaging, and project its
numerical value onto \([0,\infty)\). The projection cannot increase
distance to the true nonnegative mean. A union bound proves
\eqref{eq:oracle_positive_absolute}.

The caps make all deterministic error budgets effective on every
transcript. Moreover, \(C_{\rm en}(R)\) is polynomial in \(R\), with
coefficients bounded on the fixed small-step interval. The reciprocals
of \(\omega,u,e_0\) are therefore polynomial in
\(1+R,\gamma^{-1}\), and the call-count assertion follows from the
preceding constructors.
\end{proof}

\begin{lemma}[Harmonic relative certificate]
\label{lem:oracle_harmonic}
If \(0<L\le U\), the minimax relative-error center of the interval
\([L,U]\) is \(H=2LU/(L+U)\), and
\[
 \sup_{E\in[L,U]}|H/E-1|=\frac{U-L}{U+L}.
\]
Consequently, for \(0<\beta<1/2\), run
Theorem~\ref{thm:oracle_positive_constructor} at accuracy
\(\gamma=\beta^2\), and set
\(L_m=(\widehat E_m-\gamma)_+\), \(U_m=\widehat E_m+\gamma\).
If its flag is successful, \(L_m>0\), and
\((U_m-L_m)/(U_m+L_m)\le\beta\), return
\(\widehat E_m^{\,H}=2L_mU_m/(L_m+U_m)\) with an acceptance flag.
Otherwise return \(\widehat E_m^{\,H}=1\) with a rejection flag.
The output is always strictly positive, and
\begin{equation}
 \Prob_{\rm aux}\left\{
       |\widehat E_m^{\,H}/E_m^+-1|>\beta
           \ \hbox{or rejection}\mid(x_k)_{k<m}\right\}
       \le p_E+\mathbf1_{\{E_m^+<2\beta\}}.
 \label{eq:oracle_positive_relative}
\end{equation}
At zero true energy the relative error is interpreted as infinite.
No positive lower bound on the invariant energy is an algorithmic input.
\end{lemma}
\begin{proof}
For any positive proposed center, the largest relative error over the
interval occurs at an endpoint. Equating the two endpoint errors gives
the harmonic center and the displayed value; moving the center in
either direction increases one of them. On the absolute-energy success
event, \(E_m^+\in[L_m,U_m]\). If \(E_m^+\ge2\beta\), then
\(\widehat E_m\ge2\beta-\beta^2>\gamma\), and
\[
 \frac{U_m-L_m}{U_m+L_m}
       =\frac{\gamma}{\widehat E_m}
       \le\frac{\beta}{2-\beta}<\beta.
\]
Hence the certificate accepts and its relative error is at most
\(\beta\). The complement has conditional probability at most
\(p_E\), proving \eqref{eq:oracle_positive_relative}.
\end{proof}

The two procedures give a joint conditional failure bound of
\(p_a+p_E+\mathbf1_{\{E_m^+<2\beta\}}\) by the union bound. We next
control the small-energy event along the main trajectory.

\subsection{Completion of the computed moderate-deviation theorem}
\label{sec:computed_proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For a realized finite trajectory, run
Corollary~\ref{cor:oracle_first_correction} with inputs
$e_a,p_a$. Run Theorem~\ref{thm:oracle_positive_constructor}
with absolute tolerance $\gamma=\beta^2$ and budget $p_E$,
then apply Lemma~\ref{lem:oracle_harmonic}. In the main theorem,
$\widehat E_m$ denotes this lemma's strictly positive harmonic
output $\widehat E_m^{\,H}$. Accept precisely when both numerical
flags are successful. A union bound combines the two conditional
failure probabilities. The directional sub-Gaussian proxy $M^2+\tau^2$ supplies the
fourth-moment envelopes in \eqref{eq:oracle_VW_envelopes}.

On $\mathcal G_J$ of Theorem~\ref{thm:trajectory},
$E_m^+\ge c_*/2$. Since $\beta\to0$, the small-energy exception
in \eqref{eq:oracle_positive_relative} is absent eventually.
Consequently, outside a set of probability at most
\begin{equation}
 p_E+p_a+C_J(T+e)^{-J}e^{-J(r+1)^2},
 \label{eq:combined_failure}
\end{equation}
both flags are successful and
\[
 \left|\frac{\widehat E_m}{E_m^+}-1\right|\le\beta,
 \qquad
 \left|\widehat H_m-
       \{\bar h_m+\eta\overline{\mathcal A_2f_\eta}_m\}\right|
                                                   \le2\eta e_a.
\]
The last bound includes the prescribed evaluation error of
$\widehat{\bar h}_m$. To apply Lemma~\ref{lem:transfer}, set the ideal denominator squared
equal to $E_m^+$ when $E_m^+>0$ and to $1$ otherwise. Use the same
ideal numerator on every path. This modification agrees with
\eqref{eq:ideal_statistic} on $\mathcal G_J$. Any discrepancy on its
complement has probability $o(\overline\Phi(r+1))$ by
\eqref{eq:trajectory_good_probability}. The modified statistic therefore
inherits the ideal tail bounds on $[0,r+1]$. On the joint success
event the normalized numerator error is at most $C\eta\sqrt T\,e_a$,
and the relative squared-denominator error is at most $\beta$.
By \eqref{eq:numerical_regime} the perturbation parameter in
Lemma~\ref{lem:transfer} tends to zero. Applying that lemma proves
\eqref{eq:main_CMD}.
The exceptional probability in \eqref{eq:combined_failure}
is $o(\overline\Phi(r))$. The same bound controls the probability
of an unsuccessful flag.

Every numerical call has a deterministic finite budget once the
finite input array and the tolerances are given. The constructor
bounds in Sections~\ref{sec:oracle} and
\ref{sec:oracle_positive_energy} give the asserted polynomial
oracle count for the joint-array construction. Candidate evaluation, enumeration
and arithmetic are separately finite. The target $\theta_\eta$
appears only in the theoretical studentization, and is not used
in either numerical output.
\end{proof}

\section{A Gaussian hierarchy and paired simulation}
\label{sec:hermite}

Suppose $Z=\sigma G'$ with $G'\sim N(0,I_d)$, and write
$\vartheta_\eta=\delta+\eta\sigma^2$. We retain strong dissipativity
with constant $\kappa$ and set $L=B_1$. To compute the normalizer and
the correction in this section we take $\sigma$ as known and evaluate
$b$ and $h$ along auxiliary Euler paths.
\subsection{Positive conditional Hermite energies}

At a fixed state, the conditional variance is the sum of the squared
Hermite coefficients of positive degree. Truncating this sum at degree
$p$ gives a nonnegative approximation at every state. We use the
Gaussian chaos and derivative identities of
\cite[Sections 5.1--5.2]{Hairer} with the following normalization.

\begin{proposition}[Conditional Hermite energy]
\label{prop:frontier_Hermite}
Suppose the conditional next step has the form
\[
 Y=\Psi_\eta(x)+\sqrt{\eta\vartheta_\eta}\,G,
 \qquad G\sim N(0,I_d),\qquad
 0<\vartheta_\eta\le\vartheta_*<\infty.
\]
Let \(p\ge1\) be an integer, and suppose that \(F\in C^{p+1}\)
has bounded positive-order derivatives through order \(p+1\).
For the probabilists' multi-index Hermite polynomials \(H_\alpha\),
normalized by \(\E H_\alpha(G)^2=\alpha!\), set
\[
 c_\alpha(x)
 =\frac{\E[F(Y)H_\alpha(G)]}{\sqrt{\alpha!}},\qquad
 E_{\eta,p}^F(x)
 =\eta^{-1}\sum_{1\le|\alpha|\le p}c_\alpha(x)^2.
\]
Then, globally in \(x\) and without a restriction on
\(\eta|x|^2\),
\begin{equation}
 0\le\eta^{-1}\operatorname{Var}F(Y)-E_{\eta,p}^F(x)
 \le\frac{\eta^p\vartheta_\eta^{p+1}}{(p+1)!}
           \E\|D^{p+1}F(Y)\|_{\mathrm{HS}}^2
 \le\frac{\eta^p\vartheta_*^{p+1}}{(p+1)!}
           \|D^{p+1}F\|_{\mathrm{HS},\infty}^2.
 \label{eq:frontier_Hermite_error}
\end{equation}
The Hilbert--Schmidt norm sums over all ordered derivative
indices. In particular,
\begin{equation}
 E_{\eta,2}^F(x)
 =\vartheta_\eta|\E\nabla F(Y)|^2
       +\frac{\eta\vartheta_\eta^2}{2}
                          \|\E D^2F(Y)\|_{\mathrm{HS}}^2.
 \label{eq:frontier_Hermite_second}
\end{equation}
This second energy needs only a third derivative bound for
its global \(O(\eta^2)\) variance-density remainder.
\end{proposition}

\begin{proof}
Write \(f(G)=F(\Psi_\eta(x)+\sqrt{\eta\vartheta_\eta}G)\).
Its Hermite expansion in Gaussian \(L^2\) is
\(f=\sum_\alpha c_\alpha H_\alpha/\sqrt{\alpha!}\).
Linear growth of \(F\) gives \(f\in L^2\), and the
derivative assumptions give the required Gaussian Sobolev norms.
Parseval gives
\[
 \operatorname{Var}f(G)=\sum_{|\alpha|\ge1}c_\alpha^2.
\]
For any integer \(k\le p+1\), the ordered tensor derivative
identity is
\begin{equation}
 \E\|D_G^kf(G)\|_{\mathrm{HS}}^2
       =\sum_{|\alpha|\ge k}(|\alpha|)_k c_\alpha^2,
 \qquad (n)_k=n(n-1)\cdots(n-k+1).
 \label{eq:frontier_Hermite_Sobolev}
\end{equation}
Indeed, for a multi-index \(\beta\) of length \(k\),
differentiation of a normalized Hermite polynomial multiplies
its coefficient by
\(\sqrt{\alpha!/(\alpha-\beta)!}\) when \(\beta\le\alpha\).
The ordered Hilbert--Schmidt sum weights this derivative by
\(k!/\beta!\). The multinomial falling-factorial identity
\[
 \sum_{\substack{\beta\le\alpha\\|\beta|=k}}
       \frac{k!}{\beta!}\frac{\alpha!}{(\alpha-\beta)!}
       =(|\alpha|)_k
\]
proves \eqref{eq:frontier_Hermite_Sobolev}, first for
polynomials and then by Gaussian Sobolev approximation.
On \(|\alpha|\ge p+1\), the multiplier is at least
\((p+1)!\). The chain rule contributes
\((\eta\vartheta_\eta)^{p+1}\) to the squared derivative
norm. Divide by \(\eta\) to obtain
\eqref{eq:frontier_Hermite_error}.

Gaussian integration by parts gives
\[
 c_{e_i}=\sqrt{\eta\vartheta_\eta}\,\E\partial_iF(Y),
 \quad
 c_{2e_i}=\frac{\eta\vartheta_\eta}{\sqrt2}
                                      \E\partial_{ii}F(Y),
 \quad
 c_{e_i+e_j}=\eta\vartheta_\eta\E\partial_{ij}F(Y)
       \quad(i<j).
\]
Summing their squares proves
\eqref{eq:frontier_Hermite_second}; the factor \(1/2\)
accounts correctly for the two ordered occurrences of every
off-diagonal Hessian entry.
\end{proof}

For the additive Gaussian SGLD subclass,
\(\Psi_\eta(x)=x+\eta b(x)\) and
\(\vartheta_\eta=\delta+\eta\sigma^2\).
If $F$ has bounded derivatives of orders one through five,
Proposition~\ref{prop:frontier_variance_weighted} and
\eqref{eq:frontier_Hermite_error} at $p=2$ give, uniformly on every
fixed compact set,
\[
 E_{\eta,2}^F(x)
       =\delta|\nabla F(x)|^2+\eta v_1^F(x)+O(\eta^2),
       \qquad \Sigma=\sigma^2I.
\]
Thus it shares the first correction of the explicit completed
energy, while the remainder in
\eqref{eq:frontier_Hermite_error} is global and independent
of the drifted location.

There is also a location-independent coefficient variance bound
useful for computation. For \(1\le|\alpha|\le p\), put
\[
 Z_\alpha^\circ=
 \frac{F(\Psi_\eta(x)+\sqrt{\eta\vartheta_\eta}G)
                  -F(\Psi_\eta(x))}{\sqrt\eta}
                  \frac{H_\alpha(G)}{\sqrt{\alpha!}}.
\]
Its mean is \(c_\alpha/\sqrt\eta\). If
\(\|\nabla F\|_\infty\le G_1\), then
\begin{equation}
 \E (Z_\alpha^\circ)^2
       \le G_1^2\vartheta_*\,(d+2|\alpha|).
 \label{eq:frontier_Hermite_sample_variance}
\end{equation}
To prove this, use the Lipschitz bound on the value difference
and the normalized Hermite recurrence
\[
 G_i\frac{H_\alpha}{\sqrt{\alpha!}}
 =\sqrt{\alpha_i+1}\frac{H_{\alpha+e_i}}{\sqrt{(\alpha+e_i)!}}
  +\sqrt{\alpha_i}\frac{H_{\alpha-e_i}}{\sqrt{(\alpha-e_i)!}}.
\]
Orthogonality gives
\(\E[G_i^2H_\alpha^2/\alpha!]=2\alpha_i+1\);
sum over \(i\). The subtraction of \(F(\Psi_\eta(x))\)
does not change the mean because \(\E H_\alpha=0\).
For \(F=f_\eta\), the difference of the two Poisson values is an
integral of differences of transition expectations, by \eqref{eq:poisson}.

The same Hermite argument extends to a conditional Gaussian
covariance \(\eta A_\eta(x)\). The last bound in
\eqref{eq:frontier_Hermite_error} becomes
\[
 \frac{\eta^p}{(p+1)!}\|A_\eta(x)\|^{p+1}
                  \|D^{p+1}F\|_{\mathrm{HS},\infty}^2,
\]
using the square-root representation and the operator norm.
It is uniform when \(A_\eta\) is uniformly bounded. The
conditional Gaussian hypothesis is essential to this particular
orthogonal decomposition; bounded covariance alone does not
supply it.

Let $1\le p\le5$ and
\[
 \mathcal I_p=\{\alpha\in\mathbb N_0^d:1\le|\alpha|\le p\},
 \qquad N_p=\binom{d+p}{p}-1,
 \qquad d_\alpha(x)=c_\alpha(x)/\sqrt\eta.
\]
For $F=f_\eta$ we have $E_{\eta,p}^{f_\eta}(x)=|d(x)|^2$.
One pair of paths estimates all $N_p$ entries of $d(x)$.

\subsection{A paired Euler estimator}

Fix $x$ and put $a=x+\eta b(x)$. Draw a standard Gaussian
$G$, set $y=a+\sqrt{\eta\vartheta_\eta}G$, and independently
draw the Gaussian increments for two Euler paths of the
modified diffusion,
\[
 Y_{j+1}^z=Y_j^z+\tau b(Y_j^z)
                    +\sqrt{\tau\vartheta_\eta}\,G_{j+1},
 \qquad Y_0^z=z,\qquad \tau=S/K.
\]
Use exactly the same $G_{j+1}$ in the paths from $y$ and $a$.
One paired simulation supplies every coordinate of
\begin{equation}
 Z_\alpha(x)=-\frac{\tau}{\sqrt{\eta\alpha!}}
       \sum_{j=0}^{K-1}[h(Y_j^y)-h(Y_j^a)]H_\alpha(G),
       \qquad\alpha\in\mathcal I_p.
 \label{eq:hermite_direct_sample}
\end{equation}
No invariant mean is present in this expression.

Here are fully specified constants for its bias. Put
$\vartheta_*=\delta+\eta_0\sigma^2$, $s_0^2=d\vartheta_*$, and
\begin{align*}
 k_0&=1+4L^2,\quad c_0=4B_0^2+2s_0^2,\quad
 M_1(S)=(1+c_0S)e^{k_0S},\\
 D_1(S)&=2\{B_0^2+s_0^2+L^2M_1(S)\},\quad
 E_1(S)=\sqrt{D_1(S)}\{1+\sqrt{LS}e^{3LS/2}\}.
\end{align*}
For $|x|\le R$, set
\begin{equation}
 A_R=(1+\eta L)R+\eta B_0,\qquad
 B_E(S,R)=H_1SE_1(S)
      [2+2A_R+\sqrt{\eta\vartheta_*}\sqrt d].
 \label{eq:hermite_euler_bias_constant}
\end{equation}

\begin{lemma}[Bias and variance of the direct sample]
\label{lem:hermite_direct_bounds}
Let $S\ge1$, $\tau\le1$ and $1\le|\alpha|\le p$.
The sample in \eqref{eq:hermite_direct_sample} satisfies
\begin{equation}
 |\E Z_\alpha(x)-d_\alpha(x)|
 \le\frac{H_1}{\kappa}e^{-\kappa S}\sqrt{\vartheta_*d}
          +B_E(S,R)\sqrt{\tau/\eta},\qquad |x|\le R.
 \label{eq:hermite_direct_bias}
\end{equation}
If also $\tau\le\tau_*:=\min(1,\kappa/L^2)$, then
\begin{equation}
 \E Z_\alpha(x)^2
       \le V_p:=\frac{4H_1^2\vartheta_*}{\kappa^2}(d+2p)
       \quad\hbox{for every }x.
 \label{eq:hermite_direct_variance}
\end{equation}
Strong dissipativity implies $L\ge\kappa>0$, so $\tau_*$
is well-defined. These estimates are uniform in the small
step size of the main SGLD trajectory.
\end{lemma}

\begin{proof}
The anchored representation gives
\[
 f_\eta(y)-f_\eta(a)
 =-\int_0^\infty[
          \mathcal P_t^\eta h(y)-\mathcal P_t^\eta h(a)]dt.
\]
Its part after $S$ has absolute value at most
$H_1e^{-\kappa S}|y-a|/\kappa$, by synchronous diffusion
contraction. Multiply by $|H_\alpha(G)|/\sqrt{\eta\alpha!}$
and use Cauchy--Schwarz with
$\E H_\alpha^2/\alpha!=1$ and $\E|G|^2=d$.
This gives the first term of \eqref{eq:hermite_direct_bias}.

For any deterministic initial point $z$, the elementary coupled
Euler estimate is
\begin{equation}
 \sup_{0\le t\le S}
 \E|\mathsf X_t^z-Y_{\lfloor t/\tau\rfloor}^z|
              \le E_1(S)(1+|z|)\sqrt\tau.
 \label{eq:hermite_Euler_linear_initial}
\end{equation}
If $|z|\le Q$, the Euler second-moment recursion
is bounded by $(1+k_0\tau)\E|Y_j|^2+c_0\tau$.
For $j\tau\le t\le(j+1)\tau$, couple the diffusion to the interpolation
\[
 \overline Y_t=Y_j+(t-j\tau)b(Y_j)
           +\sqrt{\vartheta_\eta}\,(W_t-W_{j\tau}).
\]
The displacement $z_t=\overline Y_t-Y_{\lfloor t/\tau\rfloor}$
has second moment at most
$2[B_0^2+s_0^2+L^2(Q^2+c_0S)e^{k_0S}]\tau$.
For $e_t=\mathsf X_t^z-\overline Y_t$, Young's inequality gives
$(\E|e_t|^2)'\le3L\E|e_t|^2+L\E|z_t|^2$.
Integration and the triangle inequality prove
\eqref{eq:hermite_Euler_linear_initial}, since the square root of
the displacement bound at $Q=\max(1,|z|)$ is at most $Q$ times
its value at $Q=1$.

Use \eqref{eq:hermite_Euler_linear_initial} for $z=y,a$ inside
the resolvent integral over $[0,S]$. The initial $G$ is independent
of all simulation increments. Since $|a|\le A_R$ and
$|y|\le A_R+\sqrt{\eta\vartheta_*}|G|$, the coefficient error
is bounded by
\[
 H_1SE_1(S)\sqrt{\tau/\eta}
 \E\big[(2+|y|+|a|)|H_\alpha(G)|/\sqrt{\alpha!}\big].
\]
Use $\E|H_\alpha|/\sqrt{\alpha!}\le1$ and
$\E|G||H_\alpha|/\sqrt{\alpha!}\le\sqrt d$ to obtain
the second term of \eqref{eq:hermite_direct_bias}. This estimate
also includes time discretization of the resolvent integral.

For the variance, the common Euler noise cancels pathwise in
the difference. Strong dissipativity gives
\[
 |Y_{j+1}^y-Y_{j+1}^a|^2
 \le(1-2\kappa\tau+L^2\tau^2)|Y_j^y-Y_j^a|^2
 \le(1-\kappa\tau/2)^2|Y_j^y-Y_j^a|^2.
\]
Consequently
$\tau\sum_{j<K}|Y_j^y-Y_j^a|\le2|y-a|/\kappa$.
Square \eqref{eq:hermite_direct_sample} and use
$\E[|G|^2H_\alpha^2/\alpha!]=d+2|\alpha|$, proved after
Proposition~\ref{prop:frontier_Hermite}. This proves
\eqref{eq:hermite_direct_variance}.
\end{proof}

\subsection{A finite confidence budget for all features}

\begin{theorem}[Computed Hermite feature vectors]
\label{thm:hermite_direct_constructor}
Let $x_0,\ldots,x_{m-1}$ be an arbitrary finite input array,
$R=\max(1,\max_k|x_k|)$, $0<\epsilon\le1$ and $0<p_f<1$.
Write $N=N_p$ and $\log_+u=\max(0,\log u)$. Choose
\begin{align}
 S&=\max\left\{1,\frac1\kappa\log_+
        \frac{3\sqrt N H_1\sqrt{\vartheta_*d}}
                          {\kappa\epsilon}\right\},\notag\\
 K&=\left\lceil S\max\left\{\tau_*^{-1},
                  \frac{9NB_E(S,R)^2}{\eta\epsilon^2}\right\}
                                                  \right\rceil,
 \qquad \tau=S/K,\notag\\
 n&=\left\lceil\max\{1,144NV_p/\epsilon^2\}\right\rceil.
 \label{eq:hermite_direct_budget}
\end{align}
Let $B$ be the smallest positive odd integer with
$2^{-B}\le p_f/(mN)$. At every state generate $Bn$ independent
paired simulations \eqref{eq:hermite_direct_sample}, arrange
them into $B$ groups of size $n$, and take a coordinatewise
median of group means. The resulting vectors $\widehat d_k$
satisfy, conditionally on the input array,
\begin{equation}
 \Prob_{\rm aux}\{\max_{k<m}|\widehat d_k-d(x_k)|>\epsilon\}
 \le p_f.
 \label{eq:hermite_direct_success}
\end{equation}
The number of Euler updates is $2mnBK$. Each replicate yields all
$N$ coefficients. For fixed $d,p$, evaluating the Hermite weights and
accumulating the coefficients takes $O(N)$ additional operations per
replicate. The medians can be found in linear time per group array.
All budgets are finite on every finite input array.
\end{theorem}

\begin{proof}
The horizon and Euler choices bound each of the two deterministic
coordinate biases by $\epsilon/(3\sqrt N)$. For each group,
Chebyshev's inequality and \eqref{eq:hermite_direct_variance}
give failure at most $1/16$ at radius
$\epsilon/(3\sqrt N)$ about the sample expectation.
The probability that at least half the independent groups fail
is at most $2^B(1/16)^{B/2}=2^{-B}$. A union bound over
$mN$ coordinates proves that all coordinate errors are at most
$\epsilon/\sqrt N$; hence the vector errors are at most
$\epsilon$. The pairing cost has no extra factor $N$ because
the path integral in \eqref{eq:hermite_direct_sample} is shared
by all its Hermite coefficients.
\end{proof}

For fixed model constants, dimension and $p$, the Euler-update
count is bounded by
\[
 C m\eta^{-1}\{1+\log(mN/p_f)\}
       P(1+R,\epsilon^{-1})
\]
for a fixed polynomial $P$. Both the degree of this polynomial and
the number $N_p$ of coefficients depend on the fixed model or dimension.

The operation count uses exact real arithmetic. If $b$ and $h$ are
evaluated with certified absolute errors, run the construction with
tolerance $\epsilon/2$. After drawing $G$, put
\[
 H_*(G)=\max_{\alpha\in\mathcal I_p}|H_\alpha(G)|/\sqrt{\alpha!}.
\]
Let $a_b,a_h$ bound, respectively, the Euclidean drift error and the
scalar observable error in this replicate. The drift evaluation at $x$
perturbs both initial points by at most $\eta a_b$. Iterating the Euler
recursion then bounds either path error by
$e^{LS}(\eta+S)a_b$. Hence the absolute error in each sample
\eqref{eq:hermite_direct_sample} is at most
\[
 \frac{2S H_*(G)}{\sqrt\eta}
        \{H_1e^{LS}(\eta+S)a_b+a_h\}.
\]
Choose the evaluation tolerances after observing $G$ to make this
at most $\epsilon/(2\sqrt N)$. The bound passes to group means
and coordinatewise medians, so the Euclidean error allowance is
$\epsilon/2$. This argument counts evaluations and Euler steps for
ideal Gaussian draws.

\subsection{Paired Euler estimates of the gradient and weak-bias correction}
\label{sec:gaussian_gradient}

The numerator correction $\mathcal A_2f_\eta$ involves derivatives of
orders two through four. We first estimate $\nabla f_\eta$ by forward
differences along coupled paths, then difference those estimates to
obtain the required higher derivatives. We keep the same known
$\sigma$ and evaluable coefficients $b,h$ as in the preceding construction.

Retain \(\vartheta_\eta=\delta+\eta\sigma^2\), \(L=B_1\), and
\(\tau_* =\min(1,\kappa/L^2)\). Let \(E_1(S)\) be the explicit
Euler constant in \eqref{eq:hermite_Euler_linear_initial}.
For a finite array \((x_k)_{k<m}\), set
\(R=\max(1,\max_k|x_k|)\). Given \(u>0\), one simulation at a
state \(x\) runs the \(d+1\) Euler paths starting at
\(x,x+ue_1,\ldots,x+ue_d\), using the same noise increments in
all paths. For coordinate \(j\), its output is
\begin{equation}
 A_j(x)=-\frac\tau u\sum_{\ell=0}^{K-1}
          \{h(Y_\ell^{x+ue_j})-h(Y_\ell^x)\},
 \qquad \tau=S/K.
 \label{eq:gaussian_gradient_sample}
\end{equation}
The shared base path reduces the cost from \(2d\) to \(d+1\)
Euler paths per vector sample.

\begin{lemma}[Gradient estimates from coupled Euler paths]
\label{lem:gaussian_gradient}
For \(S\ge1\) and \(\tau\le\tau_*\), the coordinate sample satisfies
\begin{align}
 |\E A_j(x)-\partial_jf_\eta(x)|
 &\le \frac{G_2u}{2}
       +\frac{H_1}{\kappa}e^{-\kappa S}
       +C_g(S,R,u)\sqrt\tau,\qquad |x|\le R,\notag\\
 C_g(S,R,u)&=\frac{H_1SE_1(S)}u(2+2R+u),\qquad
 |A_j(x)|\le\frac{2H_1}{\kappa}.
 \label{eq:gaussian_gradient_bounds}
\end{align}
In particular its variance is at most \(V_g=4H_1^2/\kappa^2\),
uniformly in the initial state and the small main-trajectory step size.

For \(0<\epsilon\le1\), \(0<p<1\), choose
\begin{align}
 u&=\min\left\{1,\frac{\epsilon}{2\sqrt d(1+G_2)}\right\},
 \qquad
 S=\max\left\{1,\frac1\kappa\log_+
                   \frac{4\sqrt dH_1}{\kappa\epsilon}\right\},
 \notag\\
 K&=\left\lceil S\max\left\{\tau_*^{-1},
                \frac{16dC_g(S,R,u)^2}{\epsilon^2}\right\}
                                                     \right\rceil,
 \qquad \tau=S/K,\notag\\
 n&=\left\lceil\max\{1,256dV_g/\epsilon^2\}\right\rceil.
 \label{eq:gaussian_gradient_budgets}
\end{align}
Let \(B\) be the smallest positive odd integer for which
\(2^{-B}\le p/(md)\). At each state generate \(Bn\) independent
vector samples \eqref{eq:gaussian_gradient_sample}, divide them into
\(B\) groups of size \(n\), and take coordinatewise medians of group
means. The resulting vectors \(\widehat g_k\) satisfy
\begin{equation}
 \Prob_{\rm aux}\{\max_{k<m}|\widehat g_k-\nabla f_\eta(x_k)|
                    >\epsilon\mid(x_k)_{k<m}\}\le p.
 \label{eq:gaussian_gradient_confidence}
\end{equation}
The number of Euler updates is \((d+1)mnBK\). For fixed dimension
and model bounds it is at most
\begin{equation}
 C m\{1+\log(md/p)\}\,P_g(1+R,\epsilon^{-1})
 \label{eq:gaussian_gradient_cost}
\end{equation}
for a fixed polynomial \(P_g\), uniformly in
\(0<\eta\le\eta_0\). Coefficient evaluations, Gaussian draws,
and the remaining arithmetic have polynomial bounds as well.
\end{lemma}
\begin{proof}
The anchored resolvent representation gives
\[
 \frac{f_\eta(x+ue_j)-f_\eta(x)}u
   =-\frac1u\int_0^\infty
          [\mathcal P_t^\eta h(x+ue_j)-\mathcal P_t^\eta h(x)]\,dt.
\]
The forward difference on the left differs from
\(\partial_jf_\eta(x)\) by at most \(G_2u/2\).
Synchronous contraction of the strongly dissipative additive diffusion
bounds the part of the integral after \(S\) by
\(H_1e^{-\kappa S}/\kappa\). On \([0,S]\), apply
\eqref{eq:hermite_Euler_linear_initial} to the two starting points.
Integrating the Lipschitz observable error, and dividing by \(u\),
gives at most
\(H_1SE_1(S)(2+2R+u)\sqrt\tau/u\).
This includes the left-endpoint time discretization of the integral.

For the pathwise bound, the common Euler noise cancels. Strong
dissipativity and the Lipschitz drift imply
\[
 |Y_{\ell+1}^{x+ue_j}-Y_{\ell+1}^x|^2
 \le(1-2\kappa\tau+L^2\tau^2)
                    |Y_\ell^{x+ue_j}-Y_\ell^x|^2
 \le(1-\kappa\tau/2)^2
                    |Y_\ell^{x+ue_j}-Y_\ell^x|^2.
\]
Here \(L\ge\kappa>0\) and \(\kappa\tau\le1\), so the geometric
factor is nonnegative. Consequently
\(\tau\sum_{\ell<K}|Y_\ell^{x+ue_j}-Y_\ell^x|\le2u/\kappa\).
The Lipschitz bound for \(h\) proves the almost sure sample bound in
\eqref{eq:gaussian_gradient_bounds}, and hence the variance bound.

The choices of \(u,S,K\) allocate at most
\(\epsilon/(4\sqrt d)\) to each of the three deterministic biases.
At this same tolerance around the sample expectation, the probability
that one group mean fails is at most
\(16dV_g/(n\epsilon^2)\le1/16\), by Chebyshev's inequality.
For a given coordinate its median fails with probability at most
\(2^B(1/16)^{B/2}=2^{-B}\). Union over the \(md\) coordinates,
followed by the Euclidean norm bound, proves
\eqref{eq:gaussian_gradient_confidence}. Independence between the
coordinates of one vector sample is unnecessary.

Each replicate uses \(K\) common Gaussian increments and \(d+1\)
Euler paths, giving the displayed update count and the same order
of coefficient evaluations. Group sums and deterministic linear-time median selection
use \(O(mdnB)\) further operations. For fixed priors,
\(S=O(1+\log\epsilon^{-1})\), while \(E_1(S)\) grows at most
exponentially times a polynomial in \(S\). Since \(u^{-1}\) is
polynomial in \(\epsilon^{-1}\), \(K\) and \(n\) are bounded by
fixed polynomials in \(1+R,\epsilon^{-1}\).
Also \(B\le C\{1+\log(md/p)\}\), proving
\eqref{eq:gaussian_gradient_cost}. All bounds use the fixed upper
diffusion variance \(\vartheta_*\), so they are uniform in \(\eta\).
\end{proof}

For coefficient evaluations with Euclidean drift error at most $a_b$
and scalar observable error at most $a_h$, the additional error in
each coordinate sample is at most
\[
 \frac{2S}{u}\{H_1 a_b S e^{LS}+a_h\},
\]
by the deterministic Euler error recursion. Running the lemma at
\(\epsilon/2\) and choosing this bound at most
\(\epsilon/(2\sqrt d)\) leaves the same final guarantee.
Group means and coordinatewise medians preserve the bound. The
number of Euler updates and coefficient evaluations is unchanged.

\begin{corollary}[Estimating the first weak-bias correction]
\label{cor:gaussian_correction}
In the known-coefficient pure Gaussian model, for every finite array
in \(B_R\), \(0<e_a<1\), and \(0<p_a<1\), one can compute
\(\widehat a_k\) such that
\[
 \Prob_{\rm aux}\left\{
   \max_{k<m}|\widehat a_k-\mathcal A_2f_\eta(x_k)|>e_a
                          \mid(x_k)_{k<m}\right\}\le p_a.
\]
The number of Euler updates, coefficient evaluations, and arithmetic
operations is at most
\(C m\{1+\log(m/p_a)\}P_a(1+R,e_a^{-1})\), for fixed dimension
and priors, with a fixed polynomial \(P_a\). No candidate search is
used, and the bound is uniform over the fixed small-step interval.
\end{corollary}
\begin{proof}
Use the finite-difference stencil construction in
Corollary~\ref{cor:oracle_first_correction}, with its known constants
\(C_A\) and \(G_j\). More explicitly, put
\[
 \vartheta=\frac{e_a}{2(1+C_A)},\qquad
 s=\min\left\{1,
        \frac{\vartheta}{12(1+\max(G_3,G_4,G_5))}\right\},\qquad
 \epsilon_g=\frac{\vartheta s^3}{32}.
\]
Apply Lemma~\ref{lem:gaussian_gradient} once to all the gradient
arguments needed for the order-one, order-two, and order-three forward
differences, at tolerance \(\epsilon_g\) and failure budget \(p_a\).
There are at most \(14md^2\) arguments, all in \(B_{R+3}\).
For an order-\(q\) stencil, its bias is at most \(qsG_{q+2}\le
\vartheta/4\), and its gradient-value error is at most
\(2^q\epsilon_g/s^q\le\vartheta/4\). Thus all the required
coordinate derivative errors are at most \(\vartheta/2\).
Insert them and the known drift values into \(\mathcal A_2f_\eta\).
The sum of the absolute coordinate coefficients is at most \(C_A\),
so the resulting error is at most
\(C_A\vartheta/2\le e_a/4\). The remaining strict slack accommodates
certified scalar evaluations: if needed, use the drift tolerance
\(\min\{1,e_a/[4(1+D_A)]\}\) from that corollary and a final
arithmetic allowance \(e_a/4\). Their total with the derivative error
is at most \(3e_a/4\). This proves the confidence statement.

The reciprocals of \(s\) and \(\epsilon_g\) are bounded by fixed
polynomials in \(1+R,e_a^{-1}\). Substitution into
\eqref{eq:gaussian_gradient_cost}, with the joint stencil array of size
at most \(14md^2\), gives the claimed bound.
\end{proof}

\subsection{Relative certification and the Hermite trajectory statistic}

\begin{lemma}[Relative accuracy of the estimated energy]
\label{lem:hermite_certificate}
Let $E=m^{-1}\sum_k|d(x_k)|^2$. Assume that, with conditional probability
at least $1-p_f$, $|\widehat d_k-d(x_k)|\le\epsilon$ for every $k$. Define
\[
 L_m=\frac1m\sum_k(|\widehat d_k|-\epsilon)_+^2,
 \qquad U_m=\frac1m\sum_k(|\widehat d_k|+\epsilon)^2.
\]
For $0<\beta<1/2$, use $\epsilon=\beta^2$ and accept the
harmonic value $\widehat E=2L_mU_m/(L_m+U_m)$ exactly when
$L_m>0$ and $(U_m-L_m)/(U_m+L_m)\le\beta$.
Otherwise return $1$ and a rejection flag. Then
\begin{equation}
 \Prob_{\rm aux}\{ |\widehat E/E-1|>\beta
          \ \hbox{or rejection}\mid(x_k)_{k<m}\}
       \le p_f+\mathbf1_{\{E<16\beta^2\}}.
 \label{eq:hermite_harmonic_certificate}
\end{equation}
As before, relative error at zero true energy is infinite.
\end{lemma}
\begin{proof}
On the feature-success event, $E\in[L_m,U_m]$.
The triangle and reverse triangle inequalities in the normalized
Euclidean norm on $\R^m$ give
\[
 \sqrt{U_m}\le\sqrt E+2\epsilon,
 \qquad \sqrt{L_m}\ge(\sqrt E-2\epsilon)_+.
\]
If $E\ge16\beta^2$ and $\epsilon=\beta^2$, then $L_m>0$ and
\[
 \frac{U_m-L_m}{U_m+L_m}
 \le\frac{4\epsilon\sqrt E}{E+4\epsilon^2}
 \le\frac{4\beta^2}{\sqrt E}\le\beta.
\]
The relative-error identity in Lemma~\ref{lem:oracle_harmonic}
proves the claim.
\end{proof}

\begin{theorem}[Moderate deviations with a Hermite normalizer]
\label{thm:hermite_CMD}
In the pure additive Gaussian subclass of Assumption~\ref{ass:cmd},
let $2\le p\le5$ and
$E_{p,m}=m^{-1}\sum_{k<m}E_{\eta,p}^{f_\eta}(X_k)$.
The statistic
\[
 W_{p,m}=\frac{\sqrt T\{\bar h_m+
          \eta\overline{\mathcal A_2f_\eta}_m-\theta_\eta\}}
                            {\sqrt{E_{p,m}}}
\]
has all four strict and non-strict relative normal-tail
approximations uniformly on $[0,r]$ if
\begin{equation}
 \frac{r^4\log(T+e)}T\to0,\qquad
 \frac{\eta r^3}{\sqrt T}\to0,\qquad
 r^2\eta^p\to0,\qquad r\eta^2\sqrt T\to0,
 \label{eq:hermite_CMD_regime}
\end{equation}
with $\eta\to0$, $T=m\eta\to\infty$ and $r\to\infty$.
A fixed convention may be used at zero energy.

If $\sigma$ is known and $b$ and $h$ are evaluable in the arithmetic model, compute the
features by Theorem~\ref{thm:hermite_direct_constructor}, with
accuracy $\epsilon=\beta^2$ and budget $p_E$, and apply
Lemma~\ref{lem:hermite_certificate}. Compute the correction by
Corollary~\ref{cor:gaussian_correction} with inputs $e_a,p_a$.
The statistic \eqref{eq:computed_statistic} with this Hermite
normalizer has the same conclusion under
\eqref{eq:numerical_regime}. For fixed $d,p$ and model bounds,
the total number of auxiliary Euler updates and arithmetic
operations is at most
\begin{equation}
 C m\{1+\log(m/(p_Ep_a))\}
       P(1+R,\eta^{-1},\beta^{-1},e_a^{-1})
 \label{eq:hermite_polynomial_cost}
\end{equation}
for a fixed polynomial $P$. Function evaluations and ideal
Gaussian draws are counted as operations. This construction uses
no candidate enumeration or invariant mean. All budgets are finite
on every finite main trajectory.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:frontier_Hermite} gives the deterministic,
pathwise estimate
\[
 0\le V_m-TE_{p,m}\le C\eta^pT.
\]
The clock condition implies $s^2/T\to0$ for the value of $s$ in
Theorem~\ref{thm:trajectory}. Its occupation and zero-tilt clock
estimates therefore give $V_m/T\ge c_*$ and
\eqref{eq:trajectory_decomposition} outside an event of probability
$o(\overline\Phi(r))$. In particular $E_{p,m}>0$ on this event for
small $\eta$. The choice of a fixed value on the zero-energy event
has no effect at this tail scale. Applying Lemma~\ref{lem:transfer}
to Corollary~\ref{cor:sgld_martingale}
with normalized numerator error
$C(R/\sqrt T+\eta^2\sqrt T)$ and relative variance error
$C\eta^p$ gives the asserted relative tails under \eqref{eq:hermite_CMD_regime}.

On this event $E_{p,m}$ is bounded below by a fixed positive
constant, so the exception in
\eqref{eq:hermite_harmonic_certificate} disappears eventually.
The proof of Theorem~\ref{thm:main} now applies verbatim to the
numerical errors. The feature and gradient constructions have
explicit horizons of order the logarithm of inverse accuracy;
their Euler bias constants grow at most exponentially in those
horizons. The stated budgets are therefore polynomial in inverse
accuracy and the input radius. Substituting the finite-difference
budgets of Corollary~\ref{cor:gaussian_correction}, which are
polynomial as well, proves \eqref{eq:hermite_polynomial_cost}.
The only dependence on the confidence budgets is through the
number of median groups. Every replicate uses finitely many
Euler steps and fixed-dimensional arithmetic.
\end{proof}

Taking $p=2$ gives the schedule in Corollary~\ref{cor:schedule}.
Larger $p$ reduces the variance-density remainder from $O(\eta^2)$
to $O(\eta^p)$. For each $p\ge2$, the clock and weak-bias conditions
already imply
\[
 r^2\eta^p=(r\eta^2\sqrt T)(r/\sqrt T)\eta^{p-2}\longrightarrow0 .
\]
Thus every order $2\le p\le5$ gives the same sufficient deviation
range for this first-corrected numerator.

\section{Examples and scope}
\label{sec:discussion}

\subsection{A nonlinear model with asymmetric unbounded innovation}

In dimension one take
\[
 b(x)=-a x+c\tanh x,\qquad 0<c<a,
 \qquad h(x)=x+\tanh x+\cos x.
\]
Then $b'(x)\le-(a-c)$, and all positive-order derivatives
required in Assumption~\ref{ass:model} are bounded. Let $B$
equal $2$ with probability $1/3$ and $-1$ with probability $2/3$,
independently of $G'\sim N(0,1)$, and set $Z=B+\tau G'$.
This law is centered and asymmetric, with variance $2+\tau^2$;
for $\tau>0$ it is non-Gaussian and has unbounded support.
With the stated parameter bounds, Theorem~\ref{thm:main} therefore
gives confidence intervals from samples of $b(x)+Z$ and evaluations
of $h$, without an explicit solution of the Poisson equation.

For comparison, let $b(x)=-a x$, $a>0$, and $h(x)=x$.
Then $f_\eta(x)=-x/a$, $\theta_\eta=0$ and
$\mathcal A_2f_\eta=0$. For an additive innovation of variance
$\Sigma$, the completed energy is exactly
\[
 e_\eta^+=(\delta+\eta\Sigma)/a^2
           =\eta^{-1}\Var_xf_\eta(X_1).
\]
This checks both the covariance correction and its scaling.
In the pure Gaussian case, the Hermite expansion has only a
first-order term and every $E_{\eta,p}^{f_\eta}$ is exact.
The paired-gradient estimator is also explicit: with inner step
$\tau$ and $K$ steps, its value is
$-\{1-(1-a\tau)^K\}/a$ on every auxiliary noise realization.
The deterministic paired-gradient formula provides an exact test of the sign of the estimator.

\subsection{A weakly dissipative oracle with no exponential moment}

Keep $b(x)=-ax+c\tanh x$ but now let $c>a>0$, and set
$\sigma_0(x)=s_0\sqrt{1+x^2}$, with $s_0>0$.
For $z=x-y$, boundedness of $\tanh$ gives
\[
 (b(x)-b(y))z\le-az^2+2c|z|
             \le-\tfrac a2 z^2+2c^2/a.
\]
Thus the drift is weakly dissipative, while $b'(0)=c-a>0$
precludes global strong dissipativity. The covariance factor has
linear growth and known derivative bounds: one may take
$S_0=S_1=S_2=s_0$, $S_3=3s_0$, $S_4=15s_0$,
$S_5=105s_0$, and $S_6=945s_0$.
These follow by differentiating
$P_j(x)/(1+x^2)^{j-1/2}$, starting with $P_1(x)=x$,
and summing the absolute polynomial coefficients.

Let $R$ have density $5t^{-6}\mathbf1_{\{t\ge1\}}$, and let
$\varepsilon$ be an independent symmetric sign. Put
$\zeta=\sqrt{3/5}\,\varepsilon R$ and
$Z(x)=s_0\sqrt{1+x^2}\,\zeta$.
Direct integration gives
$\E\zeta=0$, $\E\zeta^2=1$ and $\E\zeta^4=9/5$,
whereas $\E|\zeta|^6=\infty$ and there is no nontrivial
exponential moment. On $B_D$, the local moment inputs can be
chosen as
\[
 V_D=s_0^2(1+D^2),\qquad
 W_D=\tfrac{18}{5}s_0^4(1+D^2)^2.
\]
With any nonconstant admissible $h$, the oracle gradient, correction,
and positive-energy certificates apply to this model. Its heavy-tailed,
state-dependent main chain is outside the trajectory conclusion of
Theorem~\ref{thm:main}. In particular, this example separates the
sixth moment of the modified Brownian diffusion in
Lemma~\ref{lem:oracle_sixth_moment} from the fourth-moment requirement
on the actual oracle samples.

\subsection{What the numerical certificate establishes}

In \eqref{eq:oracle_gradient_posterior}, truncating the semigroup integral at time $S$ accounts for the first error. The other two terms come from the residual on $B_D$ and the diffusion outside $B_D$. A sixth-moment estimate and a global growth bound control the exterior contribution. This permits a whole-space gradient estimate from local residual evaluations. The unknown invariant mean enters through a scalar that disappears on differentiation.

The finite construction searches over smooth candidate functions. A
Galerkin, finite-element or regression method can supply a candidate
instead, provided that its global derivative envelopes are certified.
The same local coefficient and residual verifier then gives a valid
gradient certificate. The coefficient event holds simultaneously for every admissible candidate. The same estimates can therefore be used to select and validate a candidate at the stated confidence level.

In the pure Gaussian model with evaluable coefficients, the paired
Euler constructions in Section~\ref{sec:hermite} additionally give
a polynomial bound for the total auxiliary simulation and arithmetic
count, for fixed dimension and model envelopes. In both access models the sampling cost grows only logarithmically in the inverse failure probability. This matters when the required probability decays exponentially in $r^2$.

Known structural and moment envelopes remain part of the problem
specification. Proposition~\ref{prop:oracle_obstructions} gives
finite-sample obstructions to learning unrestricted moment bounds or
certifying exterior dissipativity from finitely many queries. 

\subsection{The target and the limits of the theorem}

The confidence intervals following Theorem~\ref{thm:main} concern
$\theta_\eta=\pi_\eta h$, the modified diffusion mean. The discrete
chain's invariant mean is a different object. The joint limit in
\eqref{eq:main_regime} is essential: a remaining deterministic weak
bias can accumulate if $\eta$ is held fixed while $T$ tends to
infinity. An interval for $\pi_0h$ would additionally require a
quantitative comparison of those invariant means at the desired
relative-tail scale.

For a weakly dissipative drift, the deterministic Euler map need not
contract at every state. For a state-dependent unbounded innovation
factor, the exact transition need not be a location family with the
global curvature bound \eqref{eq:mixture_curvature}. The broader
residual certificate and weighted variance expansion remain valid,
while the enlarged CMD proof requires these additional tilted-chain
properties. They cannot be deduced from the computational certificate
alone.

Two estimates determine the radius in Corollary~\ref{cor:schedule}.
The finite martingale comparison requires $r^4\log(T+e)/T\to0$.
The weak bias left after the first correction requires $r\eta^2\sqrt T\to0$.
Higher Hermite orders improve the variance estimate alone, so the second condition persists.

Lower primitive regularity, general superlinear coefficients,
heavier-tailed main-trajectory innovations, and joint limits
$d\to\infty$ or $\delta\to0$ require additional estimates.
For example, the residual certificate explicitly contains
$\delta^{-1/2}$ and the contraction constants; the covering numbers
and tensor norms depend on dimension. Their finiteness for a fixed
model is insufficient for either joint limit. The finite-fourth-moment
oracle result is a numerical theorem and does not assert a heavy-tail
CMD for the main chain.

\subsection{Reproducible algebraic checks}

Two supplementary scripts evaluate the completed-square identity,
the Gaussian Hermite residual, and the paired-gradient formula for the
linear model above using 80-decimal-digit arithmetic.
For $F(x)=\cos x$ and $Y=a+sG$, the Hermite coefficients and
variance are
\[
 c_n=\frac{s^n}{\sqrt{n!}}e^{-s^2/2}\cos(a+n\pi/2),\qquad
 \Var(\cos Y)=\tfrac12\{1+e^{-2s^2}\cos(2a)\}
                              -e^{-s^2}\cos^2a.
\]
The variance checks use truncation orders $p=1,\ldots,4$ and
include locations of the form $x=\eta^{-3/4}$, for which $\eta x^2$
grows as $\eta$ decreases. At the tested points the observed residuals
satisfy the factorial upper bound in \eqref{eq:frontier_Hermite_error}.
The paired-gradient checks compare with the exact finite-step formula
above.

\appendix
\section{Effective contraction and global Poisson estimates}
\label{sec:analytic}

The following estimates also underlie the leading-order normalization in \cite{SunPoisson}.
For the modified diffusion, we bound the contraction rate, invariant
second moment, and derivatives of the Poisson solution in terms of
the stated envelopes, dimensions, and temperature \(\delta\).
The diffusion factor may depend on the state and grow linearly.
The lower bound on the limiting energy also depends on the choice
of observable.

Write
\[
 B_0\ge |b(0)|,\qquad S_0\ge\|\sigma_0(0)\|_{\mathrm{HS}},\qquad
 \|D^jb\|_\infty\le B_j,\quad
 \|D^j\sigma_0\|_\infty\le S_j .
\]
For derivatives of \(\sigma_0:\R^d\to\R^{d\times\ell}\),
the last norm is the multilinear operator norm with
Hilbert--Schmidt output. Decrease a fixed \(\eta_0>0\), if
necessary, so that \(\eta_0S_1^2\le K_1\), where \(K_1,K_2\)
are the weak-dissipativity constants of Assumption~\ref{ass:model}.
Throughout this section the weak-dissipativity condition means
\[
 \langle b(x)-b(y),x-y\rangle
 \le -K_1|x-y|^2+K_2,\qquad x,y\in\R^d,
 \quad K_1>0,\quad K_2\ge0.
\]
The diffusion associated with \eqref{eq:generator} can be represented
as
\begin{equation}
 dX_t^\eta=b(X_t^\eta)\,dt+\sqrt\delta\,dB_t
             +\sqrt\eta\,\sigma_0(X_t^\eta)\,dW_t,
 \qquad 0\le\eta\le\eta_0 ,
 \label{eq:analytic_sde}
\end{equation}
with independent Brownian motions of dimensions \(d\) and \(\ell\).
Global Lipschitz continuity gives a unique nonexplosive strong solution
and a Markov semigroup \(\mathcal P_t^\eta\).

\subsection{A common effective contraction rate}

\begin{lemma}[Contraction and invariant moments]
\label{lem:contraction}
Put
\[
 \overline K=K_1-\frac{\eta_0S_1^2}{2},\qquad
 \overline L=B_1+\frac{\eta_0S_1^2}{2}.
\]
If \(K_2>0\), choose \(0<k<\overline K\) and define
\[
 R_c^2=\frac{K_2}{\overline K-k},\qquad
 a_c=\frac{\overline L+k}{4\delta},\qquad
 A_c=a_cR_c^2,\qquad
 C_c=e^{A_c},\qquad \rho=ke^{-A_c}.
\]
If \(K_2=0\), take \(C_c=1\) and \(\rho=\overline K\).
For every \(0\le\eta\le\eta_0\), the diffusion has a unique
invariant probability \(\pi_\eta\) in the space of probabilities
with finite first moment. For all such probabilities \(\nu,\nu'\),
\begin{equation}
 W_1(\nu \mathcal P_t^\eta,\nu'\mathcal P_t^\eta)
 \le C_ce^{-\rho t}W_1(\nu,\nu'),\qquad
 \Lip(\mathcal P_t^\eta\varphi)\le C_ce^{-\rho t}\Lip(\varphi).
 \label{eq:analytic_contraction}
\end{equation}
There is also the explicit common bound
\begin{equation}
 \begin{split}
 D_*&=2K_2+\frac{4B_0^2}{K_1}+\delta d+5\eta_0S_0^2,
 \qquad M_*=\frac{2D_*}{K_1},\\
 \E_x|X_t^\eta|^2&\le e^{-K_1t/2}|x|^2+M_*,
 \qquad \pi_\eta|x|^2\le M_* .
 \end{split}
 \label{eq:analytic_moments}
\end{equation}
\end{lemma}

\begin{proof}
Reflect the additive Brownian motion in the direction joining two
solutions and couple their multiplicative Brownian motions
synchronously. After the solutions meet, use the same noises for
both. Away from the diagonal this construction is defined by locally
Lipschitz coefficients and localization; continuity permits the switch
at the meeting time. The reflected driving process is Brownian by
L\'evy's characterization: its quadratic variation is \(tI_d\),
and its cross-variation with \(W\) is zero. Thus both marginals
have the required independent additive and multiplicative drivers.
Before meeting, set
\[
 r=|X-Y|,\qquad e=(X-Y)/r,\qquad
 \Delta\sigma=\sigma_0(X)-\sigma_0(Y).
\]
For an increasing concave radial function \(F\), It\^o's formula gives
\[
 \begin{split}
 \mathcal AF(r)
 ={}&2\delta F''(r)
 +F'(r)\left[
   \langle e,b(X)-b(Y)\rangle
   +\frac{\eta}{2r}
     \{\|\Delta\sigma\|_{\mathrm{HS}}^2
                      -|\Delta\sigma^\top e|^2\}\right]\\
 &+\frac{\eta}{2}F''(r)|\Delta\sigma^\top e|^2 .
 \end{split}
\]
The last term is nonpositive. The expression in square brackets
is bounded above by both
\(\overline Lr\) and \(-\overline Kr+K_2/r\).
Eberle \cite{Eberle} uses a concave distance with reflection coupling
for constant diffusion matrices. Here the two terms involving
\(\Delta\sigma\) account for the state-dependent noise coupled
synchronously.

For \(K_2>0\), choose \(F(0)=0\) and
\[
 F'(r)=\exp\{-a_c\min(r,R_c)^2\}.
\]
Then \(e^{-A_c}r\le F(r)\le r\). For \(r<R_c\),
\[
 \mathcal AF(r)\le(-4\delta a_c+\overline L)rF'(r)
                 =-krF'(r)\le-ke^{-A_c}F(r).
\]
For \(r>R_c\), the second drift bound is at most \(-kr\),
so the same conclusion holds. The first derivative of \(F\)
is continuous at \(R_c\), and hence the piecewise second derivative
creates no local-time term. Stopping and then removing the stopping
times proves exponential contraction for the transportation cost
\(F(|x-y|)\). Its comparison with Euclidean distance proves
\eqref{eq:analytic_contraction}. If \(K_2=0\), use \(F(r)=r\)
directly.

The semigroup maps probabilities with finite first moment into
themselves. At a sufficiently large fixed time its \(W_1\)
contraction factor is less than one. The contraction mapping theorem
on the complete \(W_1\) space gives its unique invariant law.
Commutation of the semigroup implies invariance at every time.

For the second moment, weak dissipativity and Young's inequality give
\[
 2\langle x,b(x)\rangle
 \le-\frac74K_1|x|^2+2K_2+\frac{4B_0^2}{K_1},
 \qquad
 \|\sigma_0(x)\|_{\mathrm{HS}}^2
 \le\frac54S_1^2|x|^2+5S_0^2.
\]
Thus \(L_\eta|x|^2\le-K_1|x|^2/2+D_*\).
Stopped It\^o and Gronwall prove the finite-time bound in
\eqref{eq:analytic_moments}. Time averages started at zero converge
weakly to the invariant law, by \eqref{eq:analytic_contraction}.
Truncation and the uniform second-moment bound give the invariant
bound.
\end{proof}

\subsection{An integrable semigroup smoothing estimate}

We record a finite recursion because the numerical certificates need
effective derivative bounds. The construction uses stochastic
integration by parts in the additive Brownian motion; the underlying
first-derivative formula is the Bismut--Elworthy--Li formula
\cite{ElworthyLi}. We give the higher-order cancellation explicitly.
Only positive-order derivatives of \(\sigma_0\), rather than a
uniform bound on its values or derivatives of a matrix square root,
enter this argument.

Fix an integer \(N\ge2\), and suppose for this subsection that
\(b,\sigma_0\in C^N\), with the positive-order envelopes
\(B_j,S_j\) finite through order \(N\).
Set \(s_j=\sqrt{\eta_0}S_j\). For \(p\ge2\), define
\[
 a_p=pB_1+\frac{p(p-1)}2s_1^2,\qquad
 b_p=pB_1+(p-1)^2+p(p-1)s_1^2 .
\]
The distinction between these constants is that \(a_p\) treats a
homogeneous linear variation equation, whereas \(b_p\) also permits
forcing. Indeed, if
\[
 dY=(A_tY+F_t)\,dt+(\mathcal B_tY+G_t)\,dW_t,\quad
 \|A_t\|\le B_1,\quad
 \|\mathcal B_tv\|_{\mathrm{HS}}\le s_1|v|,
\]
then It\^o and Young give
\begin{equation}
 \frac{d}{dt}\E|Y_t|^p
 \le b_p\E|Y_t|^p+\E|F_t|^p
                      +2(p-1)\E\|G_t\|_{\mathrm{HS}}^p .
 \label{eq:analytic_linear_moment}
\end{equation}
For \(F_t=G_t=0\), the coefficient \(b_p\) can be replaced
by \(a_p\). These inequalities follow first after stopping, so they
do not presume moment estimates for the variations.

Let \(\mathcal P_n\) be the partitions of \(\{1,\ldots,n\}\).
Define recursively
\begin{align}
 V_{1,p}&=e^{a_p/p},\notag\\
 F_{n,p}&=
 \sum_{\substack{\pi\in\mathcal P_n\\|\pi|\ge2}}
 B_{|\pi|}\prod_{A\in\pi}V_{|A|,p|\pi|},\notag\\
 H_{n,p}&=
 \sum_{\substack{\pi\in\mathcal P_n\\|\pi|\ge2}}
 s_{|\pi|}\prod_{A\in\pi}V_{|A|,p|\pi|},\notag\\
 V_{n,p}&=
 e^{b_p/p}\{F_{n,p}^p+2(p-1)H_{n,p}^p\}^{1/p},
 \qquad 2\le n\le N .
 \label{eq:analytic_flow_constants}
\end{align}
This is a finite recursion: every block on the right has size less
than \(n\), although larger moment orders are used.

For initial unit directions, let \(J_A(t)\) be the spatial variation
indexed by a nonempty set \(A\). Differentiating the SDE gives the
homogeneous coefficients \(Db,\sqrt\eta D\sigma_0\).
For \(|A|\ge2\), the drift forcing is
\[
 \sum_{\substack{\pi\in\mathcal P(A)\\|\pi|\ge2}}
 D^{|\pi|}b(X_t)[J_B(t):B\in\pi],
\]
and the stochastic forcing has the analogous derivatives of
\(\sqrt\eta\sigma_0\). H\"older and
\eqref{eq:analytic_linear_moment} prove
\begin{equation}
 \sup_{x,\,0\le\eta\le\eta_0,\,0<t\le1}
 \|J_A(t)\|_{L^p}\le V_{|A|,p}.
 \label{eq:analytic_flow_moments}
\end{equation}
For \(|A|\ge2\), their \(p\)-th moments are in fact at most
\(tV_{|A|,p}^p\), because these variations start at zero.
Localization, difference quotients and the same bounds justify the
spatial differentiations and their finite-time \(L^p\) continuity.
Neither the recursion nor the bound uses a uniform bound on the
coefficient values.

For \(2\le n\le N\) and \(0<t\le1\), use the adapted
additive-noise control
\[
 q_s=\frac{J_{\{n\}}(s)}{t\sqrt\delta},\qquad
 W_n=\int_0^t\langle q_s,dB_s\rangle .
\]
Writing \(D_q^B\) for the Malliavin directional derivative, the
variation equation gives
\begin{equation}
 D_q^BX_s=(s/t)J_{\{n\}}(s),\qquad
 \E W_n^2\le\frac{e^{a_2}}{\delta t}.
 \label{eq:analytic_control}
\end{equation}
The first identity holds for \(0\le s\le t\). It follows by
differentiating \((s/t)J_{\{n\}}(s)\): its additional drift is
\(J_{\{n\}}(s)/t\), exactly the forcing
\(\sqrt\delta\,q_s\) in the Malliavin variation equation.
The random control itself is not differentiated
in the directional derivative \(\langle D^B(\cdot),q\rangle\).
As \(q\) is adapted and square integrable, duality reads
\(\E D_q^BH=\E(HW_n)\); no exponential moment of its quadratic
energy is needed.

For \(i<n\), put
\[
 R_{in}=J_{\{i,n\}}-D_q^BJ_{\{i\}}.
\]
For compactness write \(J_i=J_{\{i\}}\) in the following equation.
Direct subtraction of the two variation equations gives
\begin{align*}
 dR_{in}(s)={}&Db(X_s)R_{in}(s)\,ds
     +\sqrt\eta D\sigma_0(X_s)[R_{in}(s)]\,dW_s\\
 &+(1-s/t)D^2b(X_s)[J_i(s),J_n(s)]\,ds\\
 &+\sqrt\eta(1-s/t)D^2\sigma_0(X_s)[J_i(s),J_n(s)]\,dW_s,
 \qquad R_{in}(0)=0 .
\end{align*}
Thus the homogeneous terms agree with those of the second spatial
variation, and each forcing term has the extra factor \(1-s/t\).
Equation \eqref{eq:analytic_linear_moment} implies
\(\|R_{in}(t)\|_{L^p}\le V_{2,p}\).
The stochastic forcing remains present although integration by parts
is performed only in \(B\).

In the Fa\`a di Bruno formula for \(D^n\mathcal P_t^\eta\varphi\),
apply duality to its all-singleton term. Each derivative
\(D_q^BJ_{\{i\}}\) then combines with the partition whose
only nonsingleton block is \(\{i,n\}\).
If \(\mathcal P_n^\circ\) excludes these \(n-1\) partitions
and the all-singleton partition, the resulting exact identity is
\begin{align}
 D^n\mathcal P_t^\eta\varphi
 ={}&
 \E\{D^{n-1}\varphi(X_t)
       [J_{\{1\}},\ldots,J_{\{n-1\}}]W_n\}\notag\\
 &+\sum_{i<n}\E D^{n-1}\varphi(X_t)
       [J_{\{1\}},\ldots,R_{in},\ldots,J_{\{n-1\}}]\notag\\
 &+\sum_{\pi\in\mathcal P_n^\circ}
       \E D^{|\pi|}\varphi(X_t)[J_A:A\in\pi].
 \label{eq:analytic_ibp}
\end{align}
Only Malliavin derivatives of first spatial variations are needed
in this identity, for every \(n\).

Set \(P=2N\), and define
\[
 K_n=
 \delta^{-1/2}e^{a_2/2}V_{1,P}^{\,n-1}
 +(n-1)V_{2,P}V_{1,P}^{\,n-2}
 +\sum_{\pi\in\mathcal P_n^\circ}
                  \prod_{A\in\pi}V_{|A|,P}.
\]
Cauchy--Schwarz for \(W_n\), followed by H\"older for the
variations, gives the integrable short-time estimate
\begin{equation}
 \|D^n\mathcal P_t^\eta\varphi\|_\infty
 \le K_nt^{-1/2}\sum_{j=1}^{n-1}\|D^j\varphi\|_\infty,
 \qquad 0<t\le1 .
 \label{eq:analytic_smoothing}
\end{equation}
The identity is first proved for smooth inputs by the adapted
Malliavin duality just described. For a \(C^{n-1}\) input, convolution
with a smooth approximate identity preserves every positive-order
derivative bound and converges, with those derivatives, uniformly on
compact sets. In \eqref{eq:analytic_ibp}, all input derivatives have
order at most \(n-1\). The variation bounds at larger moment orders,
together with finite-time moments of \(X_t\), make the products
uniformly integrable locally uniformly in the initial state.
Truncating to a large state ball, then removing this truncation,
therefore gives a locally uniform limit of the right-hand side.
Its continuity follows from the \(L^p\) continuity of the variations.
The elementary theorem on locally uniform limits of derivatives then
identifies this limit as the \(n\)-th derivative of
\(\mathcal P_t^\eta\varphi\). This proves
\eqref{eq:analytic_smoothing} for the stated \(C^{n-1}\) inputs.
Only linear growth of their values is needed.

We also need smoothing from merely Lipschitz inputs. There is a
separate first gain of regularity. For a unit vector \(v\), set
\(q_s^v=J_v(s)/(t\sqrt\delta)\), and let \(W_v\) be its
It\^o integral against \(B\). The same duality gives
\[
 D\mathcal P_t^\eta\varphi(x)v
       =\E_x\{\varphi(X_t)W_v\}.
\]
To justify this formula for globally Lipschitz \(\varphi\), use its
smooth convolutions \(\varphi_\epsilon\). Their value errors are
uniformly \(O(\epsilon\Lip(\varphi))\); hence the corresponding
right-hand sides converge uniformly by the \(L^2\) bound on
\(W_v\). The derivative-limit argument gives
\(\mathcal P_t^\eta\varphi\in C^1\), and the ordinary first
variation estimate yields
\[
 \|D\mathcal P_t^\eta\varphi\|_\infty
 \le V_{1,P}\Lip(\varphi),\qquad 0<t\le1.
\]
No derivative of the original Lipschitz input is assumed.

Write
\[
 \|\varphi\|_{[r]}=\sum_{j=1}^r\|D^j\varphi\|_\infty,
 \qquad
 A_r=\sum_{j=1}^r\sum_{\pi\in\mathcal P_j}
                       \prod_{B\in\pi}V_{|B|,P},
\]
and define the finite, deliberately conservative constant
\[
 \mathsf S_N=V_{1,P}\prod_{r=1}^{N-1}
                    \{A_r+\sqrt N\,K_{r+1}\}.
\]
The ordinary spatial variation formula gives
\(\|\mathcal P_t^\eta\varphi\|_{[r]}
\le A_r\|\varphi\|_{[r]}\) for \(t\le1\).
Split time one into \(N\) intervals of length \(1/N\).
The first interval gives the \(C^1\) estimate above, and each of
the remaining intervals gains one derivative using
\eqref{eq:analytic_smoothing}. Thus
\begin{equation}
 \|\mathcal P_1^\eta\varphi\|_{[N]}\le\mathsf S_N\Lip(\varphi).
 \label{eq:analytic_time_one}
\end{equation}

\subsection{Canonical Poisson solutions and explicit derivative bounds}

\begin{lemma}[Global Poisson bounds]
\label{lem:poisson_regular}
Suppose the weak-dissipativity and ellipticity conditions above hold.
For a fixed \(N\ge2\), assume
\(b,\sigma_0\in C^N\) with bounded positive-order derivatives
through order \(N\). Let \(\varphi\in C^{N-1}\), and write
\(D_j^\varphi=\|D^j\varphi\|_\infty<\infty\),
\(1\le j\le N-1\). Its value may grow linearly.
There is a unique globally Lipschitz \(C^N\) solution, anchored
at zero, of
\[
 L_\eta F_\eta^\varphi=\varphi-\pi_\eta\varphi .
\]
Its absolutely convergent representation is
\begin{equation}
 F_\eta^\varphi(x)
 =-\int_0^\infty
        \{\mathcal P_t^\eta\varphi(x)-\mathcal P_t^\eta\varphi(0)\}\,dt .
 \label{eq:analytic_anchored_resolvent}
\end{equation}
The following computable bounds hold uniformly for
\(0\le\eta\le\eta_0\):
\begin{align}
 \|DF_\eta^\varphi\|_\infty
 &\le \mathcal G_1(D^\varphi)
       :=(C_c/\rho)D_1^\varphi,\notag\\
 \|D^nF_\eta^\varphi\|_\infty
 &\le \mathcal G_n(D^\varphi)
       :=2K_n\sum_{j=1}^{n-1}D_j^\varphi
           +(C_c/\rho)\mathsf S_ND_1^\varphi,
       \qquad 2\le n\le N .
 \label{eq:analytic_G}
\end{align}

In particular, under Assumption~\ref{ass:model}, take \(N=6\)
and the known upper bounds \(\|D^jh\|_\infty\le H_j\),
\(1\le j\le5\).
Then \(f_\eta:=F_\eta^h\) has bounds
\(G_j=\mathcal G_j(H)\), \(1\le j\le6\).
Set
\[
 \theta_\eta=\pi_\eta h,\qquad
 w_\eta=|\nabla f_\eta|^2,\qquad \mu_\eta=\pi_\eta w_\eta.
\]
The second anchored Poisson solution \(u_\eta\), defined by
\[
 L_\eta u_\eta=w_\eta-\mu_\eta,
\]
also has bounded global derivatives through order six. Explicitly,
put
\[
 W_j=\sum_{a=0}^j\binom ja G_{a+1}G_{j-a+1},
 \qquad 1\le j\le5 .
\]
Then \(\|D^ju_\eta\|_\infty\le U_j:=\mathcal G_j(W)\),
\(1\le j\le6\), using the same coefficient constants.
\end{lemma}

\begin{proof}
Contraction and the invariant first moment imply absolute convergence
of
\[
 F_\eta^\circ(x)
 =-\int_0^\infty(\mathcal P_t^\eta\varphi(x)-\pi_\eta\varphi)\,dt .
\]
Subtracting its value at zero gives
\eqref{eq:analytic_anchored_resolvent}. Integrating
\eqref{eq:analytic_contraction} proves the gradient bound.
For derivatives of order \(2,\ldots,N\), integrate
\eqref{eq:analytic_smoothing} over \((0,1)\); the singular
factor has integral two. On \([1,\infty)\), apply
\eqref{eq:analytic_time_one} to \(\mathcal P_{t-1}^\eta\varphi\)
and then use its exponentially decreasing Lipschitz constant.
This gives exactly \eqref{eq:analytic_G} and justifies
differentiating the resolvent.

Fubini's theorem and the semigroup property give
\[
 \mathcal P_s^\eta F_\eta^\circ-F_\eta^\circ
    =\int_0^s(\mathcal P_t^\eta\varphi-\pi_\eta\varphi)\,dt.
\]
After division by \(s\) and passage to zero, the right-hand side
converges to \(\varphi-\pi_\eta\varphi\). Localized It\^o's
formula for the established \(C^2\) function identifies the left
limit as \(L_\eta F_\eta^\circ\). Its first two derivatives are
bounded, the coefficients grow at most linearly, and finite-time
second moments justify removal of the localization. This proves the
Poisson equation pointwise. If two globally Lipschitz
classical solutions have the same forcing, their difference \(v\)
satisfies \(L_\eta v=0\).
Localized It\^o's formula gives \(\mathcal P_t^\eta v=v\).
To remove the localization, use boundedness of \(\nabla v\),
linear growth of the diffusion factor, and finite-time second
moments; the stochastic integral is a true martingale, and the
terminal values are uniformly integrable. Therefore
\[
 |v(x)-v(y)|
 \le C_ce^{-\rho t}\Lip(v)|x-y|\longrightarrow0 .
\]
Anchoring removes the constant.

The preceding proof applied to \(\varphi=h\) gives \(f_\eta\).
Leibniz's rule gives \(\|w_\eta\|_\infty\le G_1^2\) and
\(\|D^jw_\eta\|_\infty\le W_j\), \(1\le j\le5\).
Apply the same construction to \(\varphi=w_\eta\) to obtain
the second equation and the \(U_j\) bounds.
\end{proof}

In particular, \(C^4\) coefficients with the stated bounded
positive-order derivatives and a \(C^3\) forcing give four bounded
global Poisson derivatives. Uniform ellipticity, common dissipativity
constants and common derivative envelopes make these bounds uniform
across a coefficient family. The integrable singularity in \eqref{eq:analytic_smoothing} gives
the fourth derivative from three derivatives of the forcing.

\subsection{Energy nondegeneracy and global cutoffs}

\begin{lemma}[Positive limiting energy]
\label{lem:energy_positive}
For the nonconstant observable in Assumption~\ref{ass:model},
\[
 W_1(\pi_\eta,\pi_0)=O(\sqrt\eta),\qquad
 f_\eta\longrightarrow f_0\ \text{in }C^2_{\mathrm{loc}},
 \qquad \mu_\eta\longrightarrow\mu_0>0 .
\]
Consequently there is a fixed-model constant \(\mu_*>0\)
such that \(\mu_\eta\ge\mu_*\) for all sufficiently small
\(\eta\). Rescaling a fixed nonconstant observable by a factor in \((0,1)\)
preserves its upper derivative envelopes and scales the energy by
the square of that factor.
\end{lemma}

\begin{proof}
Couple \(X^\eta\) and \(X^0\) from the same initial state
using the same additive Brownian motion. For their difference,
\[
 \frac d{dt}\E|X_t^\eta-X_t^0|^2
 \le2B_1\E|X_t^\eta-X_t^0|^2
       +2\eta\{S_0^2+S_1^2\E|X_t^\eta|^2\}.
\]
Choose the initial law \(\pi_\eta\). The moment estimate gives
\[
 W_1(\pi_\eta,\pi_\eta \mathcal P_t^0)\le\sqrt\eta\,C_t,\qquad
 C_t^2=2(S_0^2+S_1^2M_*)\,t e^{2B_1t}.
\]
Fix \(t_*\) with \(C_ce^{-\rho t_*}\le1/2\).
The triangle inequality and contraction of \(\mathcal P_{t_*}^0\)
then give
\(W_1(\pi_\eta,\pi_0)\le2C_{t_*}\sqrt\eta\).
In particular, \(\theta_\eta\to\theta_0\).

The anchored functions and their first three derivatives have
uniform local bounds. Every sequence \(\eta\downarrow0\)
therefore has a subsequence converging in \(C^2\) on compact
sets to a globally Lipschitz function \(\bar f\), anchored
at zero. The coefficients of \(L_\eta\) converge locally to
those of \(L_0\); hence \(L_0\bar f=h-\theta_0\).
The uniqueness argument in Lemma~\ref{lem:poisson_regular}
identifies \(\bar f=f_0\), proving convergence of the whole
family. Since \(w_\eta\le G_1^2\), local gradient convergence
and uniform tightness of \(\pi_\eta\) imply
\(\mu_\eta\to\pi_0|\nabla f_0|^2=\mu_0\).

The additive-noise diffusion at \(\eta=0\) has full support
at every positive time. Indeed, a smooth controlled path can
join the initial point to any nonempty open ball, the additive
solution map is continuous in the driving path, and Brownian
motion assigns positive probability to every such path
neighborhood. Invariance implies that \(\pi_0\) has full
support as well. If \(\mu_0=0\), continuity forces
\(\nabla f_0\equiv0\), and its Poisson equation makes \(h\)
constant, contrary to the assumption.
\end{proof}

\begin{lemma}[Cutoffs retaining all derivative bounds]
\label{lem:cutoff}
Let \(F(0)=0\) and
\(\|D^jF\|_\infty\le C_j\), \(1\le j\le N\).
Choose a fixed smooth \(\chi\), equal to one on \(B_2\),
zero outside \(B_3\), and taking values in \([0,1]\).
For \(R\ge1\), set \(\chi_R(x)=\chi(x/R)\) and
\(F_R=\chi_RF\). Then \(F_R=F\) on \(B_{2R}\), and
all derivatives of orders \(1,\ldots,N\) are bounded
uniformly in \(R\). More precisely, if
\(c_{\chi,j}=\|D^j\chi\|_\infty\), then
\begin{equation}
 \|D^jF_R\|_\infty
 \le C_j+
 \sum_{a=1}^{j-1}\binom ja c_{\chi,a}C_{j-a}
 +3c_{\chi,j}C_1,\qquad 1\le j\le N .
 \label{eq:analytic_cutoff}
\end{equation}
This applies with \(N=6\) to \(f_\eta,u_\eta\), and with
the corresponding derivative order to other anchored solutions.
\end{lemma}

\begin{proof}
Anchoring and the gradient bound give \(|F(x)|\le C_1|x|\).
Leibniz's formula bounds the terms with a positive derivative
on \(F\) by the displayed derivative envelopes, using
\(R^{-a}\le1\). The term with all \(j\) derivatives on
the cutoff is supported in \(B_{3R}\) and is at most
\(3c_{\chi,j}C_1R^{1-j}\). This is bounded for \(j\ge1\).
\end{proof}

These are global cutoff estimates. Conditional expectations of
\(F_R(X_{k+1})\) can consequently be expanded over the entire
one-step innovation law, including jumps outside the localization
ball. No one-step overshoot is removed from the transition kernel.

\section{Limits of finite oracle sampling}
\label{sec:oracle_limits}

The moment and analytic upper envelopes used by the numerical
constructors cannot themselves be certified uniformly from an
unrestricted finite sampling interface. The following elementary
obstructions make this information requirement precise.

\begin{proposition}[Finite-sample information obstructions]
\label{prop:oracle_obstructions}
Consider an adaptive algorithm that stops after finitely many calls
almost surely under an identically zero, state-independent scalar
oracle.
\begin{enumerate}
\item Suppose the procedure reports an interval for the oracle mean and
the interval is bounded almost surely under the zero oracle. For every
\(0<p<1\), some finite-support oracle law gives this interval coverage
less than \(1-p\).
\item Even with known mean zero and known variance upper bound
\(S^2>0\), no such procedure can estimate variance to accuracy
\(e<S^2/2\) with uniform success probability \(1-p>1/2\).
\end{enumerate}
In addition, without a supplied exterior condition, no procedure using
finitely many adaptive drift evaluations can both certify \(b(x)=-x\)
as globally dissipative with probability at least \(1-p\) and have
false-certification probability at most \(p<1/2\) uniformly over smooth
drifts. This assertion still holds under a common finite Lipschitz
upper bound permitting contracting and expanding linear exterior drifts.
\end{proposition}
\begin{proof}
For the first assertion, fix \(q>0\). Under the zero oracle, choose
finite \(N_0,A\) so that the algorithm stops by \(N_0\) and reports
an interval in \([-A,A]\) with probability at least \(1-q\), including
its internal randomness. For \(\theta>A\), replace the oracle by
\((1-\varepsilon)\delta_0+\varepsilon\delta_{\theta/\varepsilon}\).
Couple the internal randomness and successive observations. With
probability at least \(1-N_0\varepsilon\), the first \(N_0\) answers
are identical, irrespective of the adaptive query locations. The new
mean is \(\theta\), so its coverage failure is at least
\(1-q-N_0\varepsilon\), which can exceed any prescribed \(p<1\).
Each chosen contamination law has finite support.

For the variance assertion, choose \(2e<v\le S^2\) and put mass
\(1-\varepsilon\) at zero and mass \(\varepsilon/2\) at each of
\(\pm\sqrt{v/\varepsilon}\). Its variance is \(v\), whereas that of
the zero oracle is zero; the two accuracy intervals of radius \(e\)
are disjoint. Choose \(N_0\) so that the zero-oracle stopping tail is
at most \(q\). If baseline accuracy has probability at least \(1-p\),
accuracy under contamination is at most \(p+q+N_0\varepsilon\),
contradicting the same guarantee when
\(q+N_0\varepsilon<1-2p\).

For the exterior assertion, finitely many query locations under
\(b_0(x)=-x\) lie in a deterministic ball \(B_R\) with probability
at least \(1-q\), for sufficiently large \(R\). Choose a fixed
smooth scalar cutoff \(\chi\), zero on \([0,1]\) and one on
\([2,\infty)\), and define
\(b_R(x)=\{-1+2\chi(|x|/R)\}x\).
This agrees with \(-x\) on \(B_R\), equals \(+x\) outside
\(B_{2R}\), and has a Lipschitz bound independent of \(R\).
Coupled adaptive transcripts agree on the bounded-query event.
A baseline certification probability of at least \(1-p\) therefore
forces false certification for \(b_R\) with probability at least
\(1-p-q>p\) when \(q<1-2p\).
\end{proof}

\printbibliography

@article{DFL,
  author = {Dai, Hongsheng and Fan, Xiequan and Lu, Jianya},
  title = {Self-normalized {Cram\'er}-type moderate deviation of stochastic gradient {Langevin} dynamics},
  journaltitle = {Journal of Applied Probability},
  year = {2026},
  volume = {63},
  number = {3},
  pages = {1034--1061},
  doi = {10.1017/jpr.2025.10065},
  eprinttype = {arxiv},
  eprint = {2410.22047}
}

@article{FGL2013,
  author = {Fan, Xiequan and Grama, Ion and Liu, Quansheng},
  title = {{Cram\'er} large deviation expansions for martingales under {Bernstein}'s condition},
  journaltitle = {Stochastic Processes and their Applications},
  year = {2013},
  volume = {123},
  number = {11},
  pages = {3919--3942},
  doi = {10.1016/j.spa.2013.06.010},
  eprinttype = {arxiv},
  eprint = {1210.2198}
}

@article{Eberle,
  author = {Eberle, Andreas},
  title = {Reflection couplings and contraction rates for diffusions},
  journaltitle = {Probability Theory and Related Fields},
  year = {2016},
  volume = {166},
  number = {3--4},
  pages = {851--886},
  doi = {10.1007/s00440-015-0673-1},
  eprinttype = {arxiv},
  eprint = {1305.1233}
}

@article{ElworthyLi,
  author = {Elworthy, K. D. and Li, Xue-Mei},
  title = {Formulae for the derivatives of heat semigroups},
  journaltitle = {Journal of Functional Analysis},
  year = {1994},
  volume = {125},
  number = {1},
  pages = {252--286},
  doi = {10.1006/jfan.1994.1124}
}

@article{FHX2024,
  author = {Fan, Xiequan and Hu, Haijuan and Xu, Lihu},
  title = {Normalized and self-normalized {Cram\'er}-type moderate deviations for the {Euler--Maruyama} scheme for the {SDE}},
  journaltitle = {Science China Mathematics},
  year = {2024},
  volume = {67},
  number = {8},
  pages = {1865--1880},
  doi = {10.1007/s11425-022-2161-4},
  eprinttype = {arxiv},
  eprint = {2209.06475}
}

@article{LTX2022,
  author = {Lu, Jianya and Tan, Yuzhen and Xu, Lihu},
  title = {Central limit theorem and self-normalized {Cram\'er}-type moderate deviation for {Euler--Maruyama} scheme},
  journaltitle = {Bernoulli},
  year = {2022},
  volume = {28},
  number = {2},
  pages = {937--964},
  doi = {10.3150/21-bej1372},
  eprinttype = {arxiv},
  eprint = {2012.04328}
}

@online{Hairer,
  author = {Hairer, Martin},
  title = {Advanced Stochastic Analysis},
  date = {2026-05-19},
  note = {Lecture notes, Sections 5.1--5.2},
  url = {https://www.hairer.org/notes/StochasticAnalysisCourse.pdf}
}

@unpublished{SunPoisson,
  author = {Sun, Zhenyu},
  title = {Moderate deviations for stochastic gradient {Langevin} averages with a computed {Poisson} normalizer},
  year = {2026},
  note = {Manuscript, Hexagon identifier 2611.01077}
}
\end{document}